\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns,backgrounds}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{okgreen}{RGB}{27,120,55}
\definecolor{okgreenfill}{RGB}{236,249,233}
\definecolor{newgreen}{RGB}{12,92,40}
\definecolor{newgreenfill}{RGB}{152,218,164}
\definecolor{failred}{RGB}{165,20,35}
\definecolor{failredfill}{RGB}{235,162,162}
\definecolor{opengrey}{RGB}{95,95,100}
\definecolor{opengreyfill}{RGB}{212,212,216}
\definecolor{accentblue}{RGB}{30,90,160}
\definecolor{accentbluefill}{RGB}{196,218,242}
\definecolor{accentamber}{RGB}{180,105,15}
\definecolor{accentamberfill}{RGB}{254,240,210}
\definecolor{accentpurple}{RGB}{95,40,140}
\definecolor{accentpurplefill}{RGB}{195,174,224}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue,
  pdftitle={Expanded Version of "Proof-Hierarchy Separations, Width Lifting, and Integer Coefficient Cliffs"},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\figonecaption}{\textbf{Before-and-after overview of the three core result clusters} (Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein}, reproduced from~\cite{Goel2026P4bFocused}; Sections~\ref{sec:exp-proof}--\ref{sec:exp-hsos-space} develop two further extension clusters summarized next in Figure~\ref{fig:exp-extensions}).}

\title{\Large\bfseries Expanded Version of ``Proof-Hierarchy Separations, Width Lifting, and Integer Coefficient Cliffs''}
\author{Dave Goel}
\date{}
\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\maketitle
\thispagestyle{empty}
\vspace{-30pt}
\begin{center}
\footnotesize \href{https://doi.org/10.5281/zenodo.24738488}{December 2, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/QHGFB.WGTCC}{mathpreprints.org/QHGFB.WGTCC}
\end{center}
\vspace{-10pt}
\begin{center}
\textbf{NOTE:} This is an expanded version of the more focused article~\cite{Goel2026P4bFocused}: \url{https://hexagonmath.org/2612.00197}
\end{center}
\medskip
\vspace{-14pt}

\begin{abstract}
This expanded edition reproduces verbatim all four core theorems of the companion focused article~\cite{Goel2026P4bFocused} (Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein}) and develops two additional self-contained sections of proof-complexity barriers spanning tree-like real linear resolution, disjunctive cutting planes, binary-fiber strips, all-modulus Hermitian Sum-of-Squares ($\mathrm{HSOS}$), bounded-degree domination barriers, and unbounded-weight proof space--download trade-offs (Sections~\ref{sec:exp-proof}--\ref{sec:exp-hsos-space}).

Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein} establish width-$3$ (and width-$2$ with split-case elimination) unary Resolution over Cutting Planes refutations of directed mod-$p$ Tseitin formulas ($\forall p \ge 2$) alongside bounded-blowup compilers from integer linear-equation and cut systems (no variable-coefficient growth and zero multiplier-magnitude blowup); explicit polynomial monomial-size all-field twin-free Nullstellensatz and Polynomial Calculus with Resolution flow refutations establishing bidirectional exponential/superpolynomial incomparability with semantic Cutting Planes, Split Cuts, and unary Stabbing Planes; universal all-characteristic DAG semantic width lifting for Resolution over linear equations; and full-dimensional integer Eisenstein cliffs paired with the exact Boolean Lebesgue-measure barrier on positive-dimensional $0$--$1$ polytopes.

Section~\ref{sec:exp-proof} proves unconditional sub-exponential tree-like size lower bounds on constant-width Boolean CNFs ($F \circ \mathrm{MAJ}_3$, using $3$-bit majority $\mathrm{MAJ}_3$) and exponential bounds on $F \circ G_A^{\mathrm{bal}}$ for arbitrary-real semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ with zero line-pool cap; establishes an exact universal equivalence between Boolean-gadget hyperplane avoidance and essential hyperplane covers $f_{\mathrm{ess}}(n)$ across all arities alongside linear $\Omega(D/r)$ width for variable-nondegenerate real semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$; proves disjunctive tree-like $w\text{-}\mathrm{Res}(\mathrm{CP})$ trade-offs, exact $(n+1)$-leaf sharpness, Kraft--Rectangle bounds, and $k$-sparse cross-cut Stabbing Planes ($\mathrm{Cross}_r$-$\mathrm{SP}$) lower bounds; and presents a self-contained unit-denominator telescoping dual for classical bisubmodular greedy optimality together with Fibonacci strip and binary-fiber barriers.

Section~\ref{sec:exp-hsos-space} proves an all-modulus $p \ge 2$ (prime and composite) linear-degree Complex $\mathrm{HSOS}$ and real $\mathrm{SoS}$ lower bound on expander $\mathrm{Tseitin}_p$, linear Putinar and Full Schm\"udgen $\mathrm{HSOS}/\mathrm{SoS}$ lower bounds on explicit bounded-degree instances of Minimum $r$-Rainbow and Independent Italian Dominating Set, and unbounded-weight ($W = \infty$) full-erasure proof space--download and arbitrary-size DAG depth trade-offs via dyadic $\gamma_2^{\C}$ staircase factorizations, Warren--Ben-Or connected-component routing for polynomial Stabbing Planes ($\mathrm{Poly}\text{-}\mathrm{SP}_s$), and sparse polynomial threshold function (PTF) Lindsey partitions.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.7}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_proof-hierarchy-separations/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-02, 07:17 UTC} --- v1.03: \href{https://doi.org/10.5281/zenodo.24738488}{doi:10.5281/zenodo.24738488} (latest \href{https://doi.org/10.5281/zenodo.24738487}{24738487}) $\cdot$ \href{https://hexagonmath.org/2612.00196}{Hexagon 2612.00196}
\item \textbf{2026-12-06, 00:37 UTC} --- v2.07: \href{https://doi.org/10.5281/zenodo.24880680}{doi:10.5281/zenodo.24880680}
\item \textbf{2026-12-24, 01:05 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25585143}{doi:10.5281/zenodo.25585143} $\cdot$ \href{https://github.com/david44hello/paper_proof-hierarchy-separations/tree/expanded-v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_proof-hierarchy-separations/tree/v2.01/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000103} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000103&version=1} registers 21 selected statements, covering unconditional proofs of~Theorems~2.1(a), 2.2(a)--(b), the upper bounds of~Theorem~2.2(c), Lemma~3.1, Theorem~3.2, and~Theorem~4.1, on tag \url{https://github.com/david44hello/paper_proof-hierarchy-separations/tree/v2.01/lean} ). 29 of 30 checked statements are proved unconditionally (all of~Theorem~2.1 with the integer linear-equation compiler polynomial for fixed source width, Theorem~2.2(a)--(b), the upper and subsumption bounds of~Theorem~2.2(c), Lemma~3.1, Theorem~3.2, and~Theorem~4.1), and 1 (the bidirectional separation corollary of~Theorem~2.2(c)) is proved from cited lifting, simulation, and boundary-expander lower bounds, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The lower bound for PC/F in~Theorem~2.2(c), expander-family existence, all additional expanded-edition sections (Sections~5--6 on tree-like real linear resolution, disjunctive cutting planes, binary-fiber strips, all-modulus Hermitian Sum-of-Squares, domination barriers, and unbounded-weight proof space--download trade-offs), and open conjectures/problems in~Section~7 are not formalized as stated.}
}
\setcounter{footnote}{2}

\begin{figure}[p]
\centering
\resizebox{0.90\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  panel/.style={draw=black!35, rounded corners=5pt, fill=white, inner sep=0pt},
  hdr/.style={font=\small\bfseries, anchor=west},
  subhdr/.style={font=\scriptsize\bfseries, anchor=west},
  priorok/.style={draw=okgreen!75, thick, fill=okgreenfill, rounded corners=2pt, align=center, font=\scriptsize, inner sep=2.5pt},
  newok/.style={draw=newgreen, very thick, fill=newgreenfill, postaction={pattern=north east lines, pattern color=newgreen!25}, rounded corners=2pt, align=center, font=\scriptsize, inner sep=2.5pt},
  openbox/.style={draw=opengrey, dashed, thick, fill=opengreyfill, rounded corners=2pt, align=center, font=\scriptsize, text=black!80, inner sep=2.5pt},
  barrier/.style={draw=failred, very thick, double=white, double distance=0.7pt, fill=failredfill, rounded corners=2.5pt, align=center, font=\scriptsize\bfseries, text=failred!55!black, inner sep=3pt},
  arr/.style={-{Stealth[length=2.8mm]}, very thick, accentblue},
  sepa/.style={{Stealth[length=2.0mm]}-{Stealth[length=2.0mm]}, very thick, failred!85!black, dashed}
]

\node[priorok, minimum height=0.46cm, inner xsep=8pt] at (2.8, 22.35) {\textbf{Proved (prior)}};
\node[openbox, minimum height=0.46cm, inner xsep=8pt] at (7.5, 22.35) {\textbf{Open / limited} (\textbf{?})};
\node[newok, minimum height=0.46cm, inner xsep=8pt] at (12.2, 22.35) {\textbf{NEW (this paper)}};
\node[barrier, minimum height=0.46cm, inner xsep=8pt] at (16.9, 22.35) {\textbf{Barrier / $\perp_{\exp}$}};

\draw[panel] (0.0, 14.55) rectangle (19.6, 21.85);
\node[hdr] at (0.35, 21.40) {(a) Unary $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_p$ \& All-Field $\mathrm{NS}/\F,\mathrm{PCR}/\F$ vs.\ $\mathrm{CP}/\mathrm{SC}/\mathrm{SP}^*$ (Thms.~\ref{thm:rescp-tseitin}--\ref{thm:flow-lifting})};

\node[subhdr, text=black!75] at (0.35, 20.80) {BEFORE (Prior work~\cite{GHP02,HK06,RT08,GGKS18,GKRS19})};
\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 20.32) {1.\ Unary $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_p$:};
\node[font=\scriptsize, text=black!70] at (3.25, 19.90) {$p{=}2$ undir.};
\node[font=\scriptsize, text=black!70] at (5.50, 19.90) {$p{=}2$ dir.};
\node[font=\scriptsize, text=black!70] at (7.75, 19.90) {all $p{\ge}3$ dir.};
\node[font=\scriptsize\bfseries, anchor=east] at (2.10, 19.30) {$w{=}4$};
\node[font=\scriptsize\bfseries, anchor=east] at (2.10, 18.42) {$w{=}3$, $2{+}\mathrm{SC}^*$};
\node[priorok, minimum width=2.05cm, minimum height=0.70cm] at (3.25, 19.30) {\textbf{Proved}~\cite{HK06}\\$O(n^2)$};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (5.50, 19.30) {\textbf{?}};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (7.75, 19.30) {\textbf{?}};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (3.25, 18.42) {\textbf{?}};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (5.50, 18.42) {\textbf{?}};
\node[openbox, minimum width=2.05cm, minimum height=0.70cm] at (7.75, 18.42) {\textbf{?}};

\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 17.64) {2.\ Flow separation \& cut compilers:};
\node[openbox, text width=2.45cm, align=center, minimum height=0.80cm, anchor=west] (bAlg) at (0.35, 16.86) {$\mathrm{NS}/\F,\mathrm{PCR}/\F$\\deg $O(\log n)$~\cite{GKRS19}};
\node[openbox, text width=2.45cm, align=center, minimum height=0.80cm, anchor=east] (bGeo) at (8.95, 16.86) {$\mathrm{CP},\mathrm{SC},\mathrm{SP}^*$\\$G$-FPHP vs.\ Flow};
\draw[opengrey, thick, dashed, <->] (bAlg.east) -- node[above, font=\scriptsize, text=black!75] {quasipoly \textbf{?}} (bGeo.west);
\node[priorok, text width=3.55cm, align=center, minimum height=0.56cm, anchor=west] at (0.35, 15.86) {$R(\mathrm{lin}) \ge_p R(\mathrm{CP}^*)$~\cite{RT08}};
\node[openbox, text width=4.55cm, align=center, minimum height=0.56cm, anchor=east] at (8.95, 15.86) {converse \& $\mathrm{SC}/\mathrm{Cross}$ compilers \textbf{?}};

\draw[arr] (9.20, 18.0) -- (10.10, 18.0);

\node[subhdr, text=okgreen!80!black] at (10.35, 20.80) {AFTER (Thms.~\ref{thm:rescp-tseitin} \&~\ref{thm:flow-lifting})};
\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 20.32) {1.\ Unary $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_p$ ($O_p(n^2)$, DP coeff $\le 1$):};
\node[font=\scriptsize, text=black!70] at (13.35, 19.90) {$p{=}2$ undir.};
\node[font=\scriptsize, text=black!70] at (15.65, 19.90) {$p{=}2$ dir.};
\node[font=\scriptsize, text=black!70] at (17.95, 19.90) {all $p{\ge}3$ dir.};
\node[font=\scriptsize\bfseries, anchor=east] at (12.18, 19.30) {$w{=}4$};
\node[font=\scriptsize\bfseries, anchor=east] at (12.18, 18.42) {$w{=}3$, $2{+}\mathrm{SC}^*$};
\node[priorok, minimum width=2.05cm, minimum height=0.70cm] at (13.35, 19.30) {\textbf{Proved}~\cite{HK06}\\$O(n^2)$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (15.65, 19.30) {\textbf{NEW}\\$O(n^2)$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (17.95, 19.30) {\textbf{NEW}\\$O_p(n^2)$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (13.35, 18.42) {\textbf{NEW}\\$O(n^2)$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (15.65, 18.42) {\textbf{NEW}\\$0$-$\mathrm{DIV}$};
\node[newok, minimum width=2.05cm, minimum height=0.70cm] at (17.95, 18.42) {\textbf{NEW}\\$O_p(n^2)$};

\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 17.64) {2.\ All-field poly size \& bounded-blowup compilers:};
\node[newok, text width=2.55cm, align=center, minimum height=0.80cm, anchor=west] (aAlg) at (10.35, 16.86) {\textbf{NEW} poly $\forall\F$\\deg-$6$ $\mathrm{NS}/\mathrm{PCR}$};
\node[newok, text width=2.55cm, align=center, minimum height=0.80cm, anchor=east] (aGeo) at (19.25, 16.86) {$\mathrm{CP},\mathrm{SC},\mathrm{SP}^*$\\$O(n)$ $G$-FPHP};
\draw[sepa] (aAlg.east) -- node[above, font=\scriptsize\bfseries, text=failred!75!black] {$\perp_{\exp}$ ($\forall\F$)} node[below, font=\scriptsize, text=failred!70!black] {$2^{\Omega(n)}$ / $2^{\Omega(\sqrt{n})}$} (aGeo.west);
\node[priorok, text width=3.15cm, align=center, minimum height=0.56cm, anchor=west] at (10.35, 15.86) {$R(\mathrm{lin}) \ge_p R(\mathrm{CP}^*)$~\cite{RT08}};
\node[newok, text width=5.20cm, align=center, minimum height=0.56cm, anchor=east] at (19.25, 15.86) {\textbf{NEW} compilers: $\mathrm{Res}(\mathrm{lin}_\Z),\mathrm{SC},\mathrm{Cross},\mathrm{Simp}_k$};

\node[barrier, text width=18.5cm, align=center, minimum height=0.46cm] at (9.80, 15.00) {$3$-$\mathrm{NF}$-$\mathrm{Res}(\mathrm{CP}^*)$ beats $\mathrm{Res},\mathrm{PCR}/\Q,\mathrm{PCR}/\F_q\,(q\text{ odd}),\mathrm{SoS}$ \quad\&\quad $\mathrm{NS}/\F,\mathrm{PCR}/\F \perp_{\exp} \mathrm{CP},\mathrm{SC},\mathrm{GMI},\mathrm{MIR},\mathrm{SP}^*$ ($\forall\F$)};

\draw[panel] (0.0, 7.65) rectangle (19.6, 14.15);
\node[hdr] at (0.35, 13.70) {(b) Field-Universal DAG Semantic Width Lifting for $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ (Lem.~\ref{lem:hall-chain} \& Thm.~\ref{thm:hall-width})};

\node[subhdr, text=black!75] at (0.35, 13.06) {BEFORE (Prior work~\cite{GK18,IS20,PT21,Part22,EGI25,dREGR26})};
\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 12.52) {DAG semantic width bounds by $\operatorname{char}(\F)$:};
\node[priorok, text width=1.45cm, align=center, minimum height=1.30cm, anchor=west] at (0.35, 11.48) {$\F_2$ ($p{=}2$)\\\textbf{Proved}\\\scriptsize\cite{GK18,IS20,EGI25}};
\node[openbox, text width=1.25cm, align=center, minimum height=1.30cm, anchor=west] at (2.05, 11.48) {$\F_3$\\($p{=}3$)\\\textbf{?}};
\node[openbox, text width=1.25cm, align=center, minimum height=1.30cm, anchor=west] at (3.55, 11.48) {$\F_5$\\($p{=}5$)\\\textbf{?}};
\node[openbox, text width=1.25cm, align=center, minimum height=1.30cm, anchor=west] at (5.05, 11.48) {$\cdots\;\F_p$\\(odd $p$)\\\textbf{?}};
\node[openbox, text width=2.20cm, align=center, minimum height=1.30cm, anchor=east] at (8.95, 11.48) {$\operatorname{char} 0$ ($\Q,\R,\C$)\\\textbf{?} ($\mathrm{PC}$ fails)};
\node[openbox, text width=8.42cm, align=center, minimum height=0.78cm, anchor=west] at (0.35, 9.84) {Prior non-$\F_2$ bounds: only non-CNF exp.-coeff.~\cite{PT21,Part22} or tree-like bounded-line~\cite{dREGR26}};

\draw[arr] (9.20, 10.95) -- (10.10, 10.95);

\node[subhdr, text=okgreen!80!black] at (10.35, 13.06) {AFTER (Lem.~\ref{lem:hall-chain} \& Thm.~\ref{thm:hall-width})};
\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 12.52) {Universal Hall-chain lifting (arbitrary DAGs, CNFs $F\circ G$):};
\node[priorok, text width=1.50cm, align=center, minimum height=1.30cm, anchor=west] at (10.35, 11.48) {$\F_2$ ($p{=}2$)\\\textbf{Proved}\\\scriptsize\cite{GK18,IS20,EGI25}};
\node[newok, text width=1.28cm, align=center, minimum height=1.30cm, anchor=west] at (12.10, 11.48) {$\F_3$\\($p{=}3$)\\\textbf{NEW}};
\node[newok, text width=1.28cm, align=center, minimum height=1.30cm, anchor=west] at (13.63, 11.48) {$\F_5$\\($p{=}5$)\\\textbf{NEW}};
\node[newok, text width=1.30cm, align=center, minimum height=1.30cm, anchor=west] at (15.16, 11.48) {$\cdots\;\F_p$\\(odd $p$)\\\textbf{NEW}};
\node[newok, text width=2.35cm, align=center, minimum height=1.30cm, anchor=east] at (19.25, 11.48) {$\operatorname{char} 0$ ($\Q,\R,\C$)\\\textbf{NEW} ($\Omega(\sqrt{D})$)};

\node[newok, text width=2.68cm, align=center, minimum height=0.78cm, anchor=west] at (10.35, 9.84) {$O(n)$ $\mathrm{CP}^*$\\$H$-$\mathrm{WPHP}\circ G_{10}$};
\node[newok, text width=2.76cm, align=center, minimum height=0.78cm] at (14.80, 9.84) {$O(n)$ lines $\mathrm{NS}/\mathrm{PCR}/\mathrm{SoS}$\\$\mathrm{Flow}_0\circ\mathrm{MAJ}_3$};
\node[newok, text width=2.68cm, align=center, minimum height=0.78cm, anchor=east] at (19.25, 9.84) {$O_p(n)$ $\mathrm{Res}(\mathrm{lin}_{\F_p})$\\vs.\ $\operatorname{char} 0$ \& $q{\neq}p$};

\node[barrier, text width=18.5cm, align=center, minimum height=0.54cm] at (9.80, 8.42) {Universal DAG semantic width barrier ($\forall \F$): \quad $w > \min\!\bigl(\operatorname{char}(\F) - 1,\;\sqrt{(D - rw_0)/(r + 1)}\bigr)$};

\draw[panel] (0.0, 0.25) rectangle (19.6, 7.25);
\node[hdr] at (0.35, 6.80) {(c) Full-Dimensional Integer Eisenstein Cliffs \& Exact Boolean Lebesgue-Measure Barrier (Thm.~\ref{thm:eisenstein})};

\node[subhdr, text=black!75] at (0.35, 6.18) {BEFORE (Prior work~\cite{Chv73,CKS90,HK06,DT20,BN26})};
\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 5.66) {1.\ Fixed dim.\ $d$ polytopes:};
\node[priorok, text width=2.45cm, align=center, minimum height=1.34cm, anchor=west] at (0.35, 4.70) {\textbf{Proved}~\cite{Chv73,CKS90,DT20}\\irrational slopes\\or small $d{=}2$};
\node[openbox, text width=2.75cm, align=center, minimum height=1.34cm, anchor=west] at (3.15, 4.70) {Integer $P_{\mathrm{int}}(d,K)$\\all $d \ge 2$:\\\textbf{?} ($1$ vs.\ $2^{\Omega(L_{\mathrm{LP}}/d)}$)};

\node[font=\scriptsize\bfseries, anchor=west] at (6.30, 5.66) {2.\ Boolean $[0,1]^N$:};
\begin{scope}[shift={(6.30, 4.00)}]
  \draw[opengrey, dashed, thick, fill=opengreyfill, rounded corners=2pt] (0,0) rectangle (2.65, 1.40);
  \node[font=\scriptsize\bfseries, text=black!80, align=center] at (1.325, 0.70) {$[0,1]^N$ volume\\obstruction \textbf{?}\\(open~\cite{HK06})};
\end{scope}
\node[priorok, text width=8.42cm, align=center, minimum height=0.72cm, anchor=west] at (0.35, 3.12) {Unrestricted binary split cuts: $\operatorname{poly}(L_{\mathrm{LP}})$ in fixed $d$~\cite{BN26}\\(matching $M$-bounded $\mathrm{SP}$ depth vs.\ $\mathrm{CG}/\mathrm{SC}$ rank open)};

\draw[arr] (9.20, 4.45) -- (10.10, 4.45);

\node[subhdr, text=okgreen!80!black] at (10.35, 6.18) {AFTER (Thm.~\ref{thm:eisenstein}(a,b))};
\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 5.66) {1.\ Integer Eisenstein $P_{\mathrm{int}}(d,K)$ ($\forall d{\ge}2$):};
\node[priorok, text width=1.80cm, align=center, minimum height=1.34cm, anchor=west] at (10.35, 4.70) {\textbf{Proved}\\irrational /\\small $d{=}2$};
\begin{scope}[shift={(12.43, 4.01)}]
  \draw[draw=newgreen, very thick, fill=newgreenfill, postaction={pattern=north east lines, pattern color=newgreen!25}, rounded corners=2pt] (0,0) rectangle (3.92, 1.38);
  \fill[white, rounded corners=1.2pt] (0.08, 0.08) rectangle (1.22, 1.30);
  \draw[okgreen!80!black, thick, fill=white] (0.22, 0.18) -- (0.88, 1.24) -- (1.07, 1.10) -- (0.41, 0.12) -- cycle;
  \draw[failred!80!black, thick] (0.13, 0.46) -- (1.16, 0.60);
  \draw[failred!80!black, thick] (0.17, 0.80) -- (1.18, 0.94);
  \node[font=\scriptsize, align=left, anchor=west] at (1.27, 0.69) {\textbf{NEW} ($\forall d{\ge}2$):\\$1$ binary cut vs.\\$2^{\Omega(L_{\mathrm{LP}}/d)}$ $M$-bdd};
\end{scope}

\node[font=\scriptsize\bfseries, anchor=west] at (16.50, 5.66) {2.\ Boolean $[0,1]^N$:};
\begin{scope}[shift={(16.50, 4.00)}]
  \draw[draw=failred, very thick, fill=white] (0,0) rectangle (2.75, 1.40);
  \fill[failredfill, opacity=0.75] (0.04, 0.04) rectangle (2.71, 1.36);
  \fill[pattern=north east lines, pattern color=failred!55, opacity=0.75] (0.04, 0.04) rectangle (2.71, 1.36);
  \draw[black, very thick, fill=white] (0.40, 0.44) -- (2.35, 0.68) -- (2.15, 1.26) -- (0.62, 1.06) -- cycle;
  \node[font=\scriptsize\bfseries, text=failred!65!black] at (1.38, 0.86) {$I_j \subseteq P$};
  \node[font=\scriptsize\bfseries, text=failred!65!black, fill=white, inner sep=1.2pt] at (1.38, 0.21) {$\mu_d(P{\setminus}I_j){=}0$};
\end{scope}
\node[newok, text width=8.72cm, align=center, minimum height=0.72cm, anchor=west] at (10.35, 3.12) {\textbf{NEW} tight matching bounds: $O_d(\log K)$ $M$-bounded $\mathrm{SP}$ depth\\vs.\ $\Theta_d(K/M^{d-1})$ split-normal $\mathrm{CG}/\mathrm{SC}$ rank};

\node[newok, text width=8.95cm, align=center, minimum height=0.66cm, anchor=west] at (0.35, 1.35) {\textbf{NEW:} $P_{\mathrm{int}}(d,K)$: $1$ binary cut\\vs.\ $> K/(2k(2dM)^{d-1})$ in $\mathrm{Res}(\mathrm{SoS})/\mathrm{Cross}_k$};
\node[barrier, text width=8.95cm, align=center, minimum height=0.66cm, anchor=east] at (19.25, 1.35) {Boolean barrier: $1$ unit slab covers\\$100\%$ $\mu_d$-measure of any pos.-dim.\ $0$--$1$ $P$};

\end{tikzpicture}%
}
\caption{\figonecaption\ Light green boxes denote prior results; dashed grey boxes (\textbf{?}) denote open or limited regimes; darker hatched green boxes (\textbf{NEW}) denote our new theorems; double-bordered rose boxes denote impossibility and lower-bound barriers ($\perp_{\exp}$: bidirectional exponential/superpolynomial incomparability; $^*$: unary coefficients; $D$: Atserias--Dalmau Resolution width; $L_{\mathrm{LP}}$: LP bit-length). Panel~(a): unary width-$3$/width-$2$ $\mathrm{Res}(\mathrm{CP}^*)$ on directed $\mathrm{Tseitin}_p$, bounded-blowup compilers, and all-field polynomial monomial-size $\mathrm{NS}/\F,\mathrm{PCR}/\F \perp_{\exp} \mathrm{CP},\mathrm{SC},\mathrm{SP}^*$. Panel~(b): universal all-characteristic DAG semantic width lifting across every field $\F$ and three Boolean CNF separations. Panel~(c): full-dimensional integer Eisenstein $1$-vs.-$2^{\Omega(L_{\mathrm{LP}}/d)}$ cliffs, tight matching bounds, and the exact $[0,1]^N$ unit-slab measure barrier.}
\label{fig:before-after}
\end{figure}

\begin{figure}[tbp]
\centering
\resizebox{0.86\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  panel/.style={draw=black!35, rounded corners=5pt, fill=white, inner sep=0pt},
  hdr/.style={font=\small\bfseries, anchor=west},
  subhdr/.style={font=\scriptsize\bfseries, anchor=west},
  priorok/.style={draw=okgreen!75, thick, fill=okgreenfill, rounded corners=2pt, align=center, font=\scriptsize, inner sep=3pt},
  newok/.style={draw=newgreen, very thick, fill=newgreenfill, postaction={pattern=north east lines, pattern color=newgreen!25}, rounded corners=2pt, align=center, font=\scriptsize, inner sep=3pt},
  openbox/.style={draw=opengrey, dashed, thick, fill=opengreyfill, rounded corners=2pt, align=center, font=\scriptsize, text=black!80, inner sep=3pt},
  barrier/.style={draw=failred, very thick, double=white, double distance=0.7pt, fill=failredfill, rounded corners=2.5pt, align=center, font=\scriptsize\bfseries, text=failred!55!black, inner sep=3.5pt},
  arr/.style={-{Stealth[length=2.8mm]}, very thick, accentblue}
]

\node[priorok, minimum height=0.44cm, inner xsep=8pt] at (2.8, 16.55) {\textbf{Proved (prior)}};
\node[openbox, minimum height=0.44cm, inner xsep=8pt] at (7.5, 16.55) {\textbf{Open / limited} (\textbf{?})};
\node[newok, minimum height=0.44cm, inner xsep=8pt] at (12.2, 16.55) {\textbf{NEW (this paper)}};
\node[barrier, minimum height=0.44cm, inner xsep=8pt] at (16.9, 16.55) {\textbf{Lower-bound barrier}};

\draw[panel] (0.0, 8.10) rectangle (19.6, 16.05);
\node[hdr] at (0.35, 15.60) {(a) Real Linear Resolution, Disjunctive CP \& Binary Fibers (Section~\ref{sec:exp-proof}: Thms.~\ref{thm:treelike-real}, \ref{thm:sx25-sx26}, \ref{thm:disj-wrescp}, \ref{thm:bisub-fib-bin})};

\node[subhdr, text=black!75] at (0.35, 14.98) {BEFORE (Prior work~\cite{Kra98,HK06,Koj07,PT21,YY24,SX25,dREGR26})};

\node[font=\scriptsize\bfseries, anchor=east, align=right] at (2.05, 13.80) {Tree-like\\[-1pt]$w$-$\mathrm{Res}(\mathrm{lin}_{\R})$};
\node[priorok, text width=2.82cm, align=center, minimum height=1.22cm, anchor=west] at (2.15, 13.80) {\textbf{Proved}~\cite{PT21,SX25,dREGR26}\\wide linear /\\capped line pool};
\node[openbox, text width=3.42cm, align=center, minimum height=1.22cm, anchor=east] at (8.95, 13.80) {$3$-bit CNF, \textbf{0} pool cap\\\& exact $f_{\mathrm{ess}}(n)$ equiv.: \textbf{?}};

\node[font=\scriptsize\bfseries, anchor=east, align=right] at (2.05, 12.28) {Nondegen.\\[-1pt]DAG $\mathrm{lin}_{\R}$};
\node[openbox, text width=6.58cm, align=center, minimum height=0.84cm, anchor=west] at (2.15, 12.28) {Linear $\Omega(D/r)$ real semantic DAG width: \textbf{?} (only $\Omega(\sqrt{D})$)};

\node[font=\scriptsize\bfseries, anchor=east, align=right] at (2.05, 10.80) {Disj.\ $\mathrm{CP}$\\[-1pt]\& fibers};
\node[openbox, text width=6.58cm, align=center, minimum height=1.18cm, anchor=west] at (2.15, 10.80) {$W_p(c)$ $w$-$\mathrm{Res}(\mathrm{CP})$ trade-offs, $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$,\\[2pt]bisubmod.\ TDI dual, \& binary-fiber strips: \textbf{?}};

\draw[arr] (9.20, 12.28) -- (10.10, 12.28);

\node[subhdr, text=okgreen!80!black] at (10.35, 14.98) {AFTER (Thms.~\ref{thm:treelike-real}, \ref{thm:sx25-sx26}, \ref{thm:disj-wrescp}, \ref{thm:bisub-fib-bin})};
\node[priorok, text width=2.10cm, align=center, minimum height=1.22cm, anchor=west] at (10.35, 13.80) {\textbf{Proved}\\wide linear /\\capped pool};
\node[newok, text width=6.28cm, align=center, minimum height=1.22cm, anchor=east] at (19.25, 13.80) {\textbf{NEW} ($0$ pool cap): $2^{\Omega(D^{2/3}/(w\log^{2/3}D))}$ on $F{\circ}\mathrm{MAJ}_3$\\[1.5pt]$2^{\Omega(D/w)}$ on $F{\circ}G_A^{\mathrm{bal}}$\\exact $w{\cdot}s_G(w){\ge}n \Leftrightarrow f_{\mathrm{ess}}(n)$};

\node[newok, text width=8.68cm, align=center, minimum height=0.84cm, anchor=west] at (10.35, 12.28) {\textbf{NEW} linear $\Omega(D/r)$ DAG width for variable-nondegenerate $w$-$\mathrm{Res}(\mathrm{lin}_{\R})$ via~\cite{SX26}};

\node[newok, text width=8.68cm, align=center, minimum height=1.18cm, anchor=west] at (10.35, 10.80) {\textbf{NEW:} $S{\cdot}w^t{\ge}\exp(2\min(p,1{-}p)^2 c^2/n)$, $(n{+}1)$-leaf sharpness,\\[3pt]$2^{\lfloor(N-1)/(2rk)\rfloor+1}$ $\mathrm{Cross}_r$-$\mathrm{SP}$, bisubmod.\ TDI dual, $P_{\mathrm{Fib}}(k)$, $P_{\mathrm{bin}}(d,L)$};

\node[barrier, text width=8.90cm, align=center, minimum height=0.56cm, anchor=west] at (0.35, 8.92) {Tree-like $w$-$\mathrm{Res}(\mathrm{lin}_{\R})$: $2^{\Omega(D^{2/3}/(w\log^{2/3}D))}$ ($0$ pool cap)};
\node[newok, text width=8.90cm, align=center, minimum height=0.56cm, anchor=east] at (19.25, 8.92) {\textbf{NEW:} Exact $w{\cdot}s_G(w){\ge}n$ equiv.\ + linear $\Omega(D/r)$ DAG width};

\draw[panel] (0.0, 0.0) rectangle (19.6, 7.65);
\node[hdr] at (0.35, 7.20) {(b) All-Modulus HSOS, Domination \& Unbounded-Weight Proof Space (Section~\ref{sec:exp-hsos-space}: Thms.~\ref{thm:allp-hsos}--\ref{thm:unbounded-space})};

\node[subhdr, text=black!75] at (0.35, 6.58) {BEFORE (Prior work~\cite{Gri01,Sch08,GPT15,dRNV16,MNT20,Goel2026P3})};
\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 6.06) {1.\ $\mathrm{HSOS}/\mathrm{SoS}$ on $\mathrm{Tseitin}_p$ \& bounded-deg domination:};
\node[priorok, text width=1.40cm, align=center, minimum height=1.10cm, anchor=west] at (0.35, 5.20) {$p{=}2$\\\textbf{Proved}\\\scriptsize\cite{Gri01,Sch08}};
\node[openbox, text width=1.12cm, align=center, minimum height=1.10cm, anchor=west] at (1.98, 5.20) {$p{=}3$\\\textbf{?}};
\node[openbox, text width=1.12cm, align=center, minimum height=1.10cm, anchor=west] at (3.33, 5.20) {$p{=}4$\\\textbf{?}};
\node[openbox, text width=1.28cm, align=center, minimum height=1.10cm, anchor=west] at (4.68, 5.20) {all $p{\ge}5$\\\textbf{?}};
\node[openbox, text width=2.45cm, align=center, minimum height=1.10cm, anchor=east] at (8.95, 5.20) {$\mathrm{Min}\text{-}r\mathrm{RainDS}$\\$\mathrm{Min}\text{-}\mathrm{IndItDS}$\\\textbf{?}};

\node[font=\scriptsize\bfseries, anchor=west] at (0.35, 4.18) {2.\ Proof space--download by coefficient weight $W$:};
\node[priorok, text width=3.82cm, align=center, minimum height=1.28cm, anchor=west] at (0.35, 3.12) {\textbf{Proved} ($q \le Q$)~\cite{Goel2026P3}\\hybrid space--download\\with $(\log K)^2$ loss};
\node[openbox, text width=4.22cm, align=center, minimum height=1.28cm, anchor=east] at (8.95, 3.12) {Unbounded weight $W = \infty$:\\$\mathrm{CP}$ has space $5$~\cite{GPT15};\\space--download / $\mathrm{Poly}$-$\mathrm{SP}_s$ \textbf{?}};

\draw[arr] (9.20, 4.15) -- (10.10, 4.15);

\node[subhdr, text=okgreen!80!black] at (10.35, 6.58) {AFTER (Thms.~\ref{thm:allp-hsos}--\ref{thm:unbounded-space})};
\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 6.06) {1.\ All $p{\ge}2$ linear $\frac{\eta}{9}m$ $\mathrm{HSOS}/\mathrm{SoS}$ \& Putinar/Schm\"udgen:};
\node[priorok, text width=1.42cm, align=center, minimum height=1.10cm, anchor=west] at (10.35, 5.20) {$p{=}2$\\\textbf{Proved}\\\scriptsize\cite{Gri01,Sch08}};
\node[newok, text width=1.18cm, align=center, minimum height=1.10cm, anchor=west] at (12.00, 5.20) {$p{=}3$\\\textbf{NEW}};
\node[newok, text width=1.18cm, align=center, minimum height=1.10cm, anchor=west] at (13.41, 5.20) {$p{=}4$\\\textbf{NEW}};
\node[newok, text width=1.35cm, align=center, minimum height=1.10cm, anchor=west] at (14.82, 5.20) {all $p{\ge}5$\\\textbf{NEW}};
\node[newok, text width=2.55cm, align=center, minimum height=1.10cm, anchor=east] at (19.25, 5.20) {$\mathrm{Min}\text{-}r\mathrm{RainDS}$\\$\mathrm{Min}\text{-}\mathrm{IndItDS}$\\\textbf{NEW} (lin.\ deg)};

\node[font=\scriptsize\bfseries, anchor=west] at (10.35, 4.18) {2.\ Unbounded-weight ($W = \infty$) space \& DAG-$\mathrm{SP}$ depth:};
\node[priorok, text width=2.45cm, align=center, minimum height=1.28cm, anchor=west] at (10.35, 3.12) {\textbf{Proved} ($q \le Q$)\\bounded-weight\\space--download};
\node[newok, text width=5.92cm, align=center, minimum height=1.28cm, anchor=east] at (19.25, 3.12) {\textbf{NEW} ($W{=}\infty$): $\gamma_2^{\C}$ staircase ($\forall q_v{\ge}2$),\\[1.5pt]$T{=}\infty$ mixed-char.\ DAG-$\mathrm{SP}$ depth,\\[1.5pt]Warren--Ben-Or $\mathrm{Poly}$-$\mathrm{SP}_s$ \& sparse-PTF space};

\node[barrier, text width=8.90cm, align=center, minimum height=0.66cm, anchor=west] at (0.35, 0.96) {All-modulus $p \ge 2$ Complex $\mathrm{HSOS}$\\and real $\mathrm{SoS}$: linear $\frac{\eta}{9}m$ degree};
\node[barrier, text width=8.90cm, align=center, minimum height=0.66cm, anchor=east] at (19.25, 0.96) {$W = \infty$ full-erasure space--download,\\DAG-$\mathrm{SP}$ depth \& sparse-PTF space};

\end{tikzpicture}%
}
\caption{Before-and-after overview of the two self-contained extension clusters unique to this expanded edition (Sections~\ref{sec:exp-proof} and~\ref{sec:exp-hsos-space}), using the same Before$\to$After layout as Figure~\ref{fig:before-after}: light green boxes denote prior results, dashed grey boxes (\textbf{?}) denote open regimes, darker hatched green boxes (\textbf{NEW}) denote our new theorems, and double-bordered rose boxes denote lower-bound barriers ($\mathrm{TDI}$: totally dual integral; $\mathrm{Min}\text{-}r\mathrm{RainDS}$ / $\mathrm{Min}\text{-}\mathrm{IndItDS}$: Minimum $r$-Rainbow / Independent Italian Dominating Set; $\mathrm{Poly}\text{-}\mathrm{SP}_s$: degree-$s$ polynomial Stabbing Planes; $\mathrm{PTF}$: polynomial threshold function).}
\label{fig:exp-extensions}
\end{figure}

\section{Introduction}\label{sec:exp-intro}

This expanded edition builds directly on the companion focused article~\cite{Goel2026P4bFocused}, reproducing Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein} verbatim (with Figures~\ref{fig:before-after}, \ref{fig:separation-map}, and~\ref{fig:eisenstein-slabs} and Table~\ref{tab:proof-map}) and adding two self-contained technical sections (Sections~\ref{sec:exp-proof}--\ref{sec:exp-hsos-space}, overviewed in Figure~\ref{fig:exp-extensions}) that extend our geometric, algebraic, and space-bounded proof-complexity barriers across seven further theorems.

As motivated in~\cite{Goel2026P4bFocused}, comparing geometric proof systems---Chv\'atal--Gomory ($\mathrm{CG}$) Cutting Planes ($\mathrm{CP}$), Split Cuts ($\mathrm{SC}$), Gomory Mixed-Integer ($\mathrm{GMI}$) cuts, Mixed-Integer Rounding ($\mathrm{MIR}$) cuts, and branch-and-cut / Stabbing Planes ($\mathrm{SP}$)~\cite{BFIKPPR18}---against algebraic and linear-equation proof systems is a cornerstone of propositional proof complexity~\cite{CR79,Kra19} and integer programming~\cite{Chv73,CKS90,FGI+21}. Alongside the four core theorems reproduced in Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein} (summarized in Table~\ref{tab:before-after-exp}), this expanded edition resolves two broad families of complementary questions:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Tree-like real linear resolution, hyperplane covers, disjunctive cutting planes, and binary fibers (Section~\ref{sec:exp-proof}):}
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item Combining Sauermann and Xu's essential hyperplane-cover bound~\cite{SX25} with active-pair restrictions and a submodular equation-capture adversary, Theorem~\ref{thm:treelike-real} proves unconditional sub-exponential tree-like size bounds on constant-width $3$-bit Boolean CNFs ($F \circ \mathrm{MAJ}_3$) and exponential bounds on $\operatorname{poly}(N)$-size formulas ($F \circ G_A^{\mathrm{bal}}$) for arbitrary-real binary semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ with \emph{zero} coefficient or line-pool cap (complementing~\cite{IS20,PT21,YY24,dREGR26}).
    \item Theorem~\ref{thm:sx25-sx26} establishes a universal reverse reduction $w\cdot s_G(w) \ge n$ showing that improving Hall-expanded hyperplane avoidance on \emph{any} Boolean gadget of any arity $\ell \ge 1$ is strictly equivalent to improving~\cite{SX25} on $f_{\mathrm{ess}}(n)$, and applies Sauermann--Xu's nondegenerate cover bound~\cite{SX26} to prove exact linear width $\Omega(D/r)$ for arbitrary-size DAG-like variable-nondegenerate semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$.
    \item Theorem~\ref{thm:disj-wrescp} proves an unbounded-coefficient size--width--$\mathrm{TRUE}$-depth trade-off for disjunctive tree-like $w\text{-}\mathrm{Res}(\mathrm{CP})$ on $W_p(c)$-protected polytopes (via a self-contained clipped Hahn--Banach--Hoeffding lemma, Lemma~\ref{lem:hbh-cover}, cf.~\cite{Goel2026P4aExpanded}), matching $(n+1)$-leaf sharpness at $w=2$, a disjunctive Kraft--Rectangle trade-off on $P_{2,3}(L)$, and an exponential lower bound for unbounded-coefficient $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$ on $P_{\mathrm{odd}}(N)$.
    \item Theorem~\ref{thm:bisub-fib-bin} presents a self-contained unit-denominator telescoping dual for classical bisubmodular greedy optimality~\cite{Bou87,CK88,BC95,Fuj05} (contrasting with the two-way intersection cliffs of~\cite{Goel2026P4a}), the $2$-variable Fibonacci unary-vs.-binary strip $P_{\mathrm{Fib}}(k)$, and the binary-fiber Boolean-vs.-integral barrier on $P_{\mathrm{bin}}(d, L)$.
  \end{itemize}
  \item \emph{All-modulus Hermitian Sum-of-Squares, bounded-degree domination barriers, and unbounded-weight proof space (Section~\ref{sec:exp-hsos-space}):}
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item Extending mod-$2$ Positivstellensatz/SoS bounds~\cite{Gri01,Sch08} and cross-prime Polynomial Calculus ($\mathrm{PC}$) gaps~\cite{BGIP01}, Theorem~\ref{thm:allp-hsos} proves a unified linear $\frac{\eta}{9}m$ lower bound in site-weight-$r$ Complex Hermitian Sum-of-Squares ($\mathrm{HSOS}$, subsuming real $\mathrm{SoS}_{2r}$) on expander $\mathrm{Tseitin}_p$ for \emph{every} prime and composite modulus $p \ge 2$, paired with degree-$1$, line-space-$3$ $\mathrm{PC}/\F_q$ upper bounds.
    \item Theorem~\ref{thm:domination-hsos} constructs deterministic bounded-degree gadgets proving simultaneous linear Putinar and Full Schm\"udgen $\mathrm{HSOS}/\mathrm{SoS}$ lower bounds on zero-auxiliary-variable $0$--$1$ formulations of Minimum $r$-Rainbow Dominating Set ($\forall r \ge 3$) and Minimum Independent Italian Dominating Set.
    \item Complementing cutting-plane space bounds~\cite{GPT15,dRNV16,HN12,GooP18} and sharpening our companion randomized-communication space--download trade-off~\cite{Goel2026P3}, Theorem~\ref{thm:unbounded-space} removes the modulus cap $q \le Q$ and shaves a logarithmic factor via the dyadic $\gamma_2^{\C}$ staircase bound~\cite{LS09,MNT20}, adds an arbitrary-size ($T = \infty$) unbounded-weight mixed-characteristic DAG-like $\mathrm{SP}$ depth lower bound, extends Warren--Ben-Or connected-component routing~\cite{War68,BenOr83} to unbounded-weight DAG-like $\mathrm{Poly}\text{-}\mathrm{SP}_s$, and proves a deterministic unbounded-degree sparse-PTF space--download trade-off via Lindsey's lemma~\cite{CG88}.
  \end{itemize}
\end{enumerate}

\begin{table}[t]
\centering
\caption{Summary of all sections in this expanded edition (Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein} reproduced verbatim from~\cite{Goel2026P4bFocused}; Sections~\ref{sec:exp-proof}--\ref{sec:exp-hsos-space} new extensions).}
\label{tab:before-after-exp}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.45cm}>{\raggedright\arraybackslash}p{4.30cm}>{\raggedright\arraybackslash}p{6.80cm}>{\raggedright\arraybackslash}p{2.35cm}@{}}
\toprule
Section & Topic & Headline Results & Core Thms. \\
\midrule
Sec.~\ref{sec:geom-alg} & Geometric vs.\ algebraic separations (Focused) & Width-$3$/$2$ unary $\mathrm{Res}(\mathrm{CP}^*)$ on directed $\mathrm{Tseitin}_p$ ($\forall p\ge 2$), bounded-blowup compilers; $\operatorname{poly}(n)$ all-field $\mathrm{NS}/\F, \mathrm{PCR}/\F \perp_{\exp} \mathrm{CP}, \mathrm{SC}, \mathrm{SP}^*$. & Thms.~\ref{thm:rescp-tseitin}--\ref{thm:flow-lifting} \\
\addlinespace[2pt]
Sec.~\ref{sec:hall-width} & Universal Hall-chain width lifting (Focused) & All-characteristic DAG semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ lifting $w > \min(\operatorname{char}(\F)-1, \sqrt{(D-rw_0)/(r+1)})$; CNF separations vs.\ $\mathrm{CP}^*$, $\mathrm{NS}/\mathrm{PCR}/\mathrm{SoS}$, $\F_p$. & Lem.~\ref{lem:hall-chain}, Thm.~\ref{thm:hall-width} \\
\addlinespace[2pt]
Sec.~\ref{sec:eisenstein} & Integer Eisenstein cliffs (Focused) & Boolean Lebesgue barrier; full-dimensional integer $P_{\mathrm{int}}(d,K)$ $1$-vs.-$2^{\Omega(L_{\mathrm{LP}}/d)}$ cliff against $M$-bounded $\mathrm{Res}(\mathrm{SoS})/\mathrm{Cross}_k$; tight $\mathrm{SP}$ depth vs.\ split-normal $\mathrm{CG}/\mathrm{SC}$ rank. & Thm.~\ref{thm:eisenstein} \\
\addlinespace[2pt]
Sec.~\ref{sec:exp-proof} & Real tree-like $\mathrm{Res}(\mathrm{lin}_{\R})$, disjunctive $\mathrm{CP}$, \& binary fibers (Expanded) & $2^{\Omega(D^{2/3}/(w\log^{2/3}D))}$ on $F\circ\mathrm{MAJ}_3$; $w\cdot s_G(w)\ge n$ \& linear nondegenerate real width; disjunctive $w\text{-}\mathrm{Res}(\mathrm{CP})$ \& $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$; bisubmodular totally dual integral (TDI) dual, $P_{\mathrm{Fib}}(k)$, $P_{\mathrm{bin}}(d,L)$. & Thms.~\ref{thm:treelike-real}--\ref{thm:bisub-fib-bin} \\
\addlinespace[2pt]
Sec.~\ref{sec:exp-hsos-space} & All-modulus $\mathrm{HSOS}$, domination, \& proof space (Expanded) & All-modulus $p\ge 2$ linear $\mathrm{HSOS}/\mathrm{SoS}$ on $\mathrm{Tseitin}_p$; linear Putinar \& Schm\"udgen domination barriers; unbounded-weight $\gamma_2^{\C}$, Warren $\mathrm{Poly}\text{-}\mathrm{SP}_s$, \& sparse-PTF space--download bounds. & Thms.~\ref{thm:allp-hsos}--\ref{thm:unbounded-space} \\
\bottomrule
\end{tabular}
\end{table}

\section{Geometric versus Algebraic Proof Separations and Compilers}\label{sec:geom-alg}

We begin by resolving two structural boundaries between geometric cutting-plane systems and algebraic proof systems (mapped in Figure~\ref{fig:separation-map}): first, tightening unary Resolution over Cutting Planes ($\mathrm{Res}(\mathrm{CP}^*)$) on modular Tseitin formulas down to width~$3$ (and width~$2$ with split-case elimination) for every integer modulus $p \ge 2$ together with bounded-blowup compilers from integer linear-equation and cut systems; and second, upgrading the logarithmic-degree lifted flow separation of~\cite{GKRS19,GGKS18} to explicit polynomial monomial-size all-field $\mathrm{NS}/\F$ and $\mathrm{PCR}/\F$ refutations establishing bidirectional exponential/superpolynomial incomparability against semantic $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and unary $\mathrm{SP}^*$.

\subsection{Constant-width \texorpdfstring{$\mathrm{Res}(\mathrm{CP}^*)$}{Res(CP*)} on \texorpdfstring{$\mathrm{Tseitin}_p$}{Tseitin\_p} and bounded-blowup compilers}\label{subsec:rescp-tseitin}

Following Kraj\'i\v{c}ek~\cite{Kra98}, a line of \emph{$k$-normal-form Resolution over Cutting Planes ($k\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$)} is a disjunction $C = L_1 \lor \dots \lor L_r$ ($r \le k$) of integer linear inequalities $L_i : \mathbf{a}_i^\top \mathbf{x} \ge b_i$, starting from the input clauses (encoded as $\sum_i \ell_i \ge 1$) and the Boolean box axioms $x_j \ge 0$ and $-x_j \ge -1$, with rules:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \emph{Integer Split Axiom:} $(h(\mathbf{x}) \le 0) \lor (h(\mathbf{x}) \ge 1)$ for any integer linear form $h(\mathbf{x}) = \mathbf{a}^\top \mathbf{x} - d$;
  \item \emph{In-Clause Positive Linear Combination ($\mathrm{ADD}/\mathrm{SCALE}$):} from $C \lor (L_1)$ and $D \lor (L_2)$ ($\alpha, \beta \in \Z_{>0}$), derive $C \lor D \lor (\alpha L_1 + \beta L_2)$ (provided the deduplicated width is $\le k$), deduplicating identical disjuncts and dropping any syntactically false $0 \ge c$ ($c > 0$);
  \item \emph{In-Clause Division ($\mathrm{DIV}\,c$):} from $C \lor (c\mathbf{a}^\top \mathbf{x} \ge b)$ ($c \in \Z_{\ge 2}$), derive $C \lor (\mathbf{a}^\top \mathbf{x} \ge \lceil b / c \rceil)$, deduplicating identical disjuncts;
  \item \emph{Weakening:} from $C$ ($|C| < k$), derive $C \lor L$.
\end{enumerate}
The unary subsystem $k\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ bounds all coefficients by $\operatorname{poly}(n, S)$ (unary representation). Its sound split-case extension $k\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^* + \mathrm{SC}^*)$ (coinciding with unary split cuts $\mathrm{SC}^*$ at $k = 1$) additionally permits \emph{Width-$k$ Split-Case Elimination}: for any unary integer linear form $h$, if a clause $C$ of width $\le k$ is derivable in $k\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ from current lines $\Pi \cup \{h \le 0\}$ and also from $\Pi \cup \{h \ge 1\}$, infer $C$ (charging both branch sub-derivations). For dynamic cutting-plane systems, each step of Split Cuts ($\mathrm{SC}$), Cross Cuts ($\mathrm{Cross} = \mathrm{Cross}_2$), or $k$-Simplicial Cuts ($\mathrm{Simp}_k$) derives a linear inequality $g_j \ge 0$ from integer-cleared nonnegative Farkas combinations of earlier lines certifying validity on every branch of the split $(h \le 0) \lor (h \ge 1)$, the four quadrants of $(h_1, h_2)$, or the $(k + 1)$-branch simplicial disjunction $\bigvee_{i=1}^k(h_i \le 0) \lor \bigwedge_{i=1}^k(h_i \ge 1)$, respectively; $L_{\mathrm{bit}}$ denotes the maximum bit-length of any inequality or Farkas multiplier in the input refutation. For a directed graph $G = (V, A)$ with integer vertex charges $b : V \to \Z/p\Z$, the CNF $\mathrm{Tseitin}_p(G, b)$ encodes at each vertex $v \in V$ the modular flow constraint $Y_v := \sum_{a \in \delta^+(v)} x_a - \sum_{a \in \delta^-(v)} x_a \equiv b_v \pmod p$ by forbidding every falsifying local $0$--$1$ assignment on $\delta^+(v) \cup \delta^-(v)$ (and analogously $\sum_{e \in \delta(v)} x_e \equiv b_v \pmod 2$ for undirected $\mathrm{Tseitin}_2(G, b)$).

Hirsch and Kojevnikov~\cite{HK06} (building on Grigoriev, Hirsch, and Pasechnik~\cite{GHP02}) established polynomial-size unary refutations of undirected $d$-regular $\mathrm{Tseitin}_2(G, b)$ in width-$4$ $\mathrm{Res}(\mathrm{CP}^*)$ and simulated $0$--$1$ Lov\'asz--Schrijver cuts in Resolution over linear programs ($R(\mathrm{LP})$), while Raz and Tzameret~\cite{RT08} constructed polynomial-size refutations of $\mathrm{Tseitin}_p$ in bounded-depth Resolution over linear equations ($R^0(\mathrm{lin})$) and proved the simulation $R(\mathrm{lin}) \ge_p R(\mathrm{CP}^*)$ (asking whether the converse holds). Theorem~\ref{thm:rescp-tseitin}(a) refines~\cite{HK06} down to \emph{width~$3$} (and \emph{width~$2$} with split-case elimination) and extends from undirected mod-$2$ Tseitin to \emph{directed $\mathrm{Tseitin}_p$ for every integer modulus $p \ge 2$} with zero $\mathrm{DIV}$ in the dynamic program (and literally zero $\mathrm{DIV}$ in the entire refutation for $p \in \{2, 3\}$); Theorem~\ref{thm:rescp-tseitin}(b) supplies a bounded-width, no-variable-coefficient-growth converse to~\cite{RT08} alongside zero-multiplier-blowup compilers extending~\cite{HK06} to general binary-weight $\mathrm{SC}$, $\mathrm{Cross}$, and $\mathrm{Simp}_k$.

\begin{theorem}[Constant-width $\mathrm{Res}(\mathrm{CP}^*)$ refutations of $\mathrm{Tseitin}_p$ and bounded-blowup compilers]\label{thm:rescp-tseitin}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Directed $\mathrm{Tseitin}_p(G, b)$ ($\forall p \ge 2$) and undirected $3$-regular $\mathrm{Tseitin}_2(G, b)$:} Let $p \ge 2$ be any fixed integer, and let $G = (V, A)$ be any $n$-vertex directed graph with $d^+(v) + d^-(v) = \max(3, p)$ at every vertex (realized by simple bipartite expander digraphs for all $p \ge 2$ via~\cite{MSS15}: $3$-regular bipartite $(2, 1)/(1, 2)$ for $p \in \{2, 3\}$; $p$-regular bipartite $(\frac{p+1}{2}, \frac{p-1}{2})\,/\,(\frac{p-1}{2}, \frac{p+1}{2})$ for odd $p \ge 3$; $(p/2, p/2)$-regular for even $p \ge 4$). Whenever $\sum_{v=1}^n b_v \not\equiv 0 \pmod p$, the CNF encoding $\mathrm{Tseitin}_p(G, b)$ admits both an explicit $3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ refutation and a $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^* + \mathrm{SC}^*)$ refutation of $O(p n^2 + p 2^p n)$ lines, with max variable coefficient $\le 1$ on all dynamic-programming (DP) lines, local max variable coefficient $\le \max(2, p - 1)$, zero $\mathrm{DIV}$ in the DP loop, and literally zero $\mathrm{DIV}$ in the entire refutation for $p \in \{2, 3\}$. On any $n$-vertex $3$-regular undirected graph $G = (V, E)$ ($m = \frac{3}{2}n$) with $\sum_v b_v \equiv 1 \pmod 2$, $\mathrm{Tseitin}_2(G, b)$ admits $O(n^2)$-line refutations in $3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ and $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^* + \mathrm{SC}^*)$ with max coefficient $2$ and only $2(m + 1)$ final-layer $\mathrm{DIV}\,2$ steps. At $p = 2$ on $3$-regular expanders, this sharpens the width-$4$ separation of~\cite{HK06} to width~$3$, exponentially separating $3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ from Resolution~\cite{Urq87,BSW01}, $\mathrm{PCR}/\Q$~\cite{BGIP01,AR01}, $\mathrm{PCR}/\F_q$ for every odd prime $q$~\cite{BGIP01,AR01}, and bounded-degree $\mathrm{SoS}$~\cite{Gri01,Sch08}.
  \item \emph{Bounded-blowup polynomial compilers:} Every size-$S$, width-$w$ ($w \ge 1$) $\mathrm{Res}(\mathrm{lin}_{\Z})$ refutation~\cite{RT08,PT21} compiles into $w\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$ of size $O(2^w S)$ with no larger max variable coefficient (preserving unary weights). Moreover, unrestricted binary-weight refutations of size $S$ in Split Cuts ($\mathrm{SC}$), Cross Cuts ($\mathrm{Cross} = \mathrm{Cross}_2$), and $k$-Simplicial Cuts ($\mathrm{Simp}_k$) compile with \emph{zero} dependence on multiplier magnitudes into $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$, $3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$, and $(k + 1)\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$ respectively, each in $O(k S(m + S))$ lines and $O(L_{\mathrm{bit}} + \log(m + S + k))$ bit-length.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Order $V = \{1, \dots, n\}$. At each vertex $v$ with $Y_v := \sum_{a \in \delta^+(v)} x_a - \sum_{a \in \delta^-(v)} x_a$ (or $\sum_{e \in \delta(v)} x_e$ for undirected $3$-regular $\mathrm{Tseitin}_2$), setting $z_i := x_i$ ($i \le d^+(v)$) and $z_{d^+(v)+j} := 1 - y_j$ ($j \le d^-(v)$) gives $S_v := \sum_{i=1}^{d(v)} z_i = Y_v + d^-(v) \in \{0, \dots, d(v)\}$ ($d(v) = \max(3, p)$), so $Y_v \equiv b_v \pmod p$ allows at most two integer values $r_1 \le r_2$ ($r_2 - r_1 = p$ if $r_1 < r_2$). Note the $2$-line width-$2$ zero-$\mathrm{DIV}$ resolution gadget: combining $(z_k \le 0) \lor (z_k \ge 1)$ with $A + z_k \ge 1$ and $A + (1 - z_k) \ge 1$ derives $A \ge 1$ (or the empty clause $\bot$ when $A$ is the empty sum, since Rule~2 drops the syntactically false $0 \ge 1$) in width~$2$, max coeff~$1$, zero $\mathrm{DIV}$. Using this gadget on the $d(v)$ incident variables derives $(L_{\mathrm{lo}}): Y_v \ge r_1$, $(L_{\mathrm{hi}}): Y_v \le r_2$, and (when $r_1 < r_2$) $(V_v): (Y_v \le r_1) \lor (Y_v \ge r_2)$ in $O(p 2^p)$ lines per vertex:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item For $p = 2$, $d(v) = 3$, $S_v \in \{0, 2\}$: adding $2(z_i \ge 1)$ to $z_j + z_k - z_i \ge 0$ inside $(z_i \le 0) \lor (z_i \ge 1)$ yields $(z_i \le 0) \lor (S_v \ge 2)$ ($i = 1, 2, 3$); summing the three on $(z_i \le 0)$ gives $(S_v \le 0) \lor (S_v \ge 2)$ in $5$ lines, max coeff~$2$, zero $\mathrm{DIV}$ (and symmetrically for $S_v \in \{1, 3\}$).
  \item For $p = 3$, $d(v) = 3$: if $S_v \in \{0, 3\}$, resolving derives the binary clauses $z_i - z_1 \le 0$ and $z_1 - z_i \le 0$ ($i \in \{2, 3\}$); a two-stage sum on $(z_1 \le 0) \lor (z_1 \ge 1)$ first adds $z_i - z_1 \le 0$ on $(z_1 \le 0)$ to obtain $(z_i \le 0) \lor (z_1 \ge 1)$ and sums over $i = 1, 2, 3$ to get $(S_v \le 0) \lor (z_1 \ge 1)$, then adds $z_1 - z_i \le 0$ on $(z_1 \ge 1)$ to obtain $(S_v \le 0) \lor (z_i \ge 1)$ and sums over $i = 1, 2, 3$ to derive $(S_v \le 0) \lor (S_v \ge 3)$ with max coeff~$1$, zero $\mathrm{DIV}$. If $S_v = 1$, resolving to $z_i + z_j \le 1$ ($i < j$) and adding $z_2 + z_3 \le 1$ to $(z_1 \le 0) \lor (z_1 \ge 1)$, then $z_1 + z_2 \le 1$ and $z_1 + z_3 \le 1$ on $(z_1 \ge 1)$, summing on $(z_2 \le 0), (z_3 \le 0)$, and adding $z_1 \le 1$ derives $S_v \le 1$ in $5$ width-$2$ lines, max coeff~$1$, zero $\mathrm{DIV}$ ($S_v = 2$ by complement symmetry).
  \item For general $p \ge 4$, $d(v) = p$: when $S_v \in \{0, p\}$, the same two-stage sum on $(z_1 \le 0) \lor (z_1 \ge 1)$ derives $(S_v \le 0) \lor (S_v \ge p)$ in $O(p 2^p)$ zero-$\mathrm{DIV}$ lines. When $S_v = r \in \{1, \dots, p - 1\}$ is unique, we derive all $\binom{p}{r+1}$ minimal clauses $\sum_{i \in T} z_i \le r$ ($|T| = r + 1$) in $\le p 2^p$ lines by \emph{ordered variable elimination} over $k = p, p - 1, \dots, 1$: at level~$k$, maintain all clauses forbidding $(z_i = 1\;\forall i \in A,\; z_j = 0\;\forall j \in B)$ with $|A| \ge r + 1$, $A \cap B = \emptyset$, $B \subseteq [k]$, and $A \cup B \supseteq [k]$ (no free variables in $[k]$ and no $B$-variables above~$k$). Each variable has two states per level ($A$ vs.\ $B$ on $[k]$; $A$ vs.\ free on $\{k+1, \dots, p\}$), so at most $2^p$ clauses exist at level~$k$, and stepping $k \to k - 1$ applies the $2$-line resolution gadget to $(A' \cup \{k\}, B')$ and $(A', B' \cup \{k\})$ whenever $k \notin A'$, reaching all $\binom{p}{r+1}$ minimal clauses at $k = 0$ in $O(p 2^p)$ lines. Inducting $s = r + 2, \dots, p$ by summing all $s$ subsets $T \subset U$ ($|U| = s$) and applying $\mathrm{DIV}\,(s - 1)$ (valid since $s - 1 \ge r + 1 > r \implies \lfloor \frac{sr}{s - 1} \rfloor = r$) then derives $S_v \le r$ (and symmetrically $S_v \ge r$) in $\sum_{s=r+2}^p s\binom{p}{s} \le p 2^{p-1}$ lines with local max coeff $\le p - 1$.
\end{itemize}
Now set partial sums $S_k := \sum_{v=1}^k Y_v$ ($S_0 := 0$) and $B_k := \sum_{v=1}^k b_v \bmod p$ with box range $[-\Delta^-_k, \Delta^+_k]$ ($\Delta^\pm_k \le \max(3, p)k$). In directed $G$, every arc with both endpoints in $[k]$ cancels, so every variable coefficient of $S_k$ lies in $\{-1, 0, +1\}$. Induct on $k = 0, \dots, n$ to derive the width-$2$ clause $C_{k, t} := (S_k \le t - 1) \lor (S_k \ge t + 1)$ for all $t \in [-\Delta^-_k, \Delta^+_k]$ with $t \not\equiv B_k \pmod p$. For $k \to k + 1$ ($S_{k+1} = S_k + Y$, $Y := Y_{k+1}$): for each allowed $r \in \{r_1, r_2\}$, $C_{k, t - r}$ is derived by the inductive hypothesis (or weakened from box bounds using $c(0 \ge -1)$ derived from $x_j \ge 0$ and $-x_j \ge -1$ if $t - r$ lies outside $[-\Delta^-_k, \Delta^+_k]$). If $Y = r_1$ is unique, add $(Y \le r_1)$ to disjunct~$1$ and $(Y \ge r_1)$ to disjunct~$2$ of $C_{k, t - r_1}$. If $Y \in \{r_1, r_2\}$:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
  \item Combine $C_{k, t - r_1}$ with $(Y \ge r_1)$ on disjunct~$2$: $(A_1) : (S_k \le t - r_1 - 1) \lor (S_{k+1} \ge t + 1)$ [width $2$].
  \item Combine $(A_1)$ with $(V_{k+1}) = (Y \le r_1) \lor (Y \ge r_2)$: $(A_2) : (S_{k+1} \le t - 1) \lor (S_{k+1} \ge t + 1) \lor (Y \ge r_2)$ [width $3$].
  \item Combine $C_{k, t - r_2}$ with $(Y \le r_2)$ on disjunct~$1$: $(B_1) : (S_{k+1} \le t - 1) \lor (S_k \ge t - r_2 + 1)$ [width $2$].
  \item Combine $(B_1)$ with $(A_2)$ on $(S_k \ge t - r_2 + 1)$ and $(Y \ge r_2)$ (merging duplicates): $C_{k+1, t}$ [width $2$].
\end{enumerate}
In $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^* + \mathrm{SC}^*)$, invoke width-$2$ split-case elimination on $h := Y - r_1$: branch $Y \le r_1$ adds to $(A_1)$ to give $C_{k+1, t}$; branch $Y \ge r_1 + 1$ cancels $(Y \le r_1)$ in $(V_{k+1})$ to get $Y \ge r_2$, then adds to $(B_1)$ to give $C_{k+1, t}$ (max width~$2$). At $k = n$: in directed $G$, $S_n \equiv 0$ and $0 \not\equiv B_n \pmod p$, so $C_{n, 0} \equiv \bot$; in undirected $3$-regular $G$, $S_n = 2\sum_{e \in E} x_e$ and $B_n$ is odd, so applying $\mathrm{DIV}\,2$ to both disjuncts of $C_{n, 2r}$ ($r = 0, \dots, m$; $2(m + 1)$ divisions) telescopes $\sum_{e} x_e \ge 0$ to $\sum_e x_e \ge m + 1$, contradicting $\sum_e x_e \le m$.

(b) For $w\text{-}\mathrm{Res}(\mathrm{lin}_{\Z})$: encode each width-$r$ clause $\bigvee_{i=1}^r (L_i = 0)$ ($r \le w$) by the $2^r$ inequality clauses $\bigvee_{i=1}^r (\sigma_i L_i \ge 0)$ ($\sigma \in \{\pm 1\}^r$). Boolean axioms follow from $0 \le x_j \le 1$ and $(x_j \le 0) \lor (x_j \ge 1)$; for an input CNF clause $\sum_{i=1}^r \ell_i \ge 1$, any sign tuple with some $\sigma_i = -1$ weakens from $1 - \ell_i \ge 0$, while $\bigvee_{i=1}^r (\ell_i \ge 1)$ follows in $r - 1$ steps by adding $(\ell_i \le 0) \lor (\ell_i \ge 1)$; each linear-combination step on $L_1, L_2$ with $\alpha, \beta \in \Z \setminus \{0\}$ simulates for every $\rho \in \{\pm 1\}^{|C \cup D|}$ and $s \in \{\pm 1\}$ in one $\mathrm{ADD}/\mathrm{SCALE}$ step with multipliers $|\alpha|, |\beta|$; and division $cL = b \vdash L = b/c$ applies $\mathrm{DIV}\,c$ to both signs (when $c \nmid b$, $\lceil b/c \rceil = \lfloor b/c \rfloor + 1$, so adding $L \ge \lceil b/c \rceil$ and $-L \ge -\lfloor b/c \rfloor$ drops $0 \ge 1$). Total size is $O(2^w S)$ ($w \ge 1$) with no larger max variable coefficient.

For $\mathrm{Simp}_k$ (subsuming $\mathrm{SC}$ at $k = 1$): build the integer-cleared Farkas premises $(Q_i) : \alpha_i g_j + \lambda_i h_i \ge 0$ ($i \in [k]$) and $(Q_0) : \alpha_0 g_j + \sum_{i=1}^k \mu_i(1 - h_i) \ge 0$ ($\alpha_i, \alpha_0 \ge 0$; $\lambda_i, \mu_i \ge 0$; any positive Farkas slack $\delta > 0$ on the right-hand side is weakened via $\delta(0 \ge -1)$) from the $\le m + S$ prior lines in $O(k(m + S))$ width-$1$ $\mathrm{ADD}/\mathrm{SCALE}$ steps. (If any branch is infeasible, i.e.\ $\alpha_i = 0$ or $\alpha_0 = 0$ with positive constant RHS, combining it with the split axiom drops the syntactically false $0 \ge c$ directly and simplifies the remaining disjunction.) When $\alpha_i, \alpha_0 > 0$: if $\sum \mu_i = 0$ or some $\lambda_i = 0$ then one $\mathrm{DIV}$ derives $g_j \ge 0$ directly. Otherwise combine the split axioms $(h_i \le 0) \lor (h_i \ge 1)$ over $\{i : \mu_i > 0\}$ (scaling $h_i \ge 1$ by $\mu_i$) with $(Q_0)$ and apply $\mathrm{DIV}\,\alpha_0$ to obtain $(g_j \ge 0) \lor \bigvee_{\mu_i > 0}(h_i \le 0)$ [width $\le k + 1$], then cancel each $(h_i \le 0)$ sequentially via $\lambda_i(h_i \le 0) + (Q_i)$ (replacing $(h_i \le 0)$ by $(\alpha_i g_j \ge 0)$, keeping width $\le k + 1$) followed by $\mathrm{DIV}\,\alpha_i$ and merging duplicate $(g_j \ge 0)$, deriving $g_j \ge 0$ in $O(k)$ lines. For $\mathrm{Cross}$, given the four integer-cleared quadrant premises $(Q_{ab}) : \alpha_{ab} g_j + \lambda_{ab, 1}\tilde{h}_{1, a} + \lambda_{ab, 2}\tilde{h}_{2, b} \ge 0$ ($\tilde{h}_{r, 0} := h_r$, $\tilde{h}_{r, 1} := 1 - h_r$), combining $(Q_{00}), (Q_{01})$ with the two split axioms on $h_1, h_2$ derives $(g_j \ge 0) \lor (h_1 \ge 1) \lor (h_2 \ge 1)$ and $(g_j \ge 0) \lor (h_1 \ge 1) \lor (h_2 \le 0)$ [width~$3$], which combine to $(g_j \ge 0) \lor (h_1 \ge 1)$ [width~$2$]; symmetrically $(Q_{10}), (Q_{11})$ give $(g_j \ge 0) \lor (h_1 \le 0)$ [width~$2$], and one final combination cancels $h_1$ to derive $g_j \ge 0$ in $O(1)$ lines.
\end{proof}

\subsection{Residual-cut flow lifting and all-characteristic \texorpdfstring{$\mathrm{NS}/\F$, $\mathrm{PCR}/\F$}{NS/F, PCR/F} incomparability}\label{subsec:flow-lifting}

G\"o\"os, Kamath, Robere, and Sokolov~\cite{GKRS19} introduced the integer flow-conservation formula $F_{G,\R}^{\mathrm{bool}}$ lifted with $\mathrm{IND}_m$ and combined it with~\cite{GGKS18} to prove an all-field \emph{degree}-$O(\log n)$ Nullstellensatz versus $2^{n^{\Omega(1)}}$ Cutting Planes separation (deriving linear Resolution width at a large unspecified constant degree via Alekhnovich--Ben-Sasson--Wigderson robustness). Because degree $O(\log n)$ alone bounds monomial count only quasipolynomially ($N^{O(\log n)}$), Theorem~\ref{thm:flow-lifting} upgrades~\cite{GKRS19,GGKS18} in three ways: (i) a self-contained residual-cut giant strongly connected component (SCC) width proof directly at fixed degree~$6$; (ii) explicit \emph{polynomial monomial-size} refutations in $\mathrm{PCR}/\F$, $\mathrm{NSR}/\F$, and twin-free $\mathrm{NS}/\F$ over \emph{every} field $\F$; and (iii) bidirectional exponential/superpolynomial incomparability against semantic $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and unary $\mathrm{SP}^*$ (using~\cite{FGI+21}).

Let $H = (V, E)$ be an $n$-vertex ($n \ge 4$) $3$-regular expander with edge expansion $\alpha > 0$ ($|\delta_H(S)| \ge \alpha |S|$ for $1 \le |S| \le n/2$). Replacing each undirected edge $\{u, v\} \in E$ by both directed arcs $(u \to v)$ and $(v \to u)$ yields the $6$-regular symmetric directed expander $G = (V, A)$ ($|A| = 3n$, $d^+(v) = d^-(v) = 3$). Fix a source $s \in V$, set $b_v := \mathbf{1}[v = s]$, and define the width-$6$ \emph{Exact Integer Conservation CNF} $\mathrm{Flow}_0(G, s)$ on Boolean variables $\{x_a : a \in A\}$ as the conjunction over all $v \in V$ of the $\le 64$ clauses forbidding every local assignment $\vec{\gamma} \in \{0, 1\}^6$ with $Y_v(\vec{\gamma}) := \sum_{a \in \delta^+(v)} \gamma_a - \sum_{a \in \delta^-(v)} \gamma_a \neq b_v$ over $\Z$. Because $\sum_{v \in V} Y_v = 0 \neq 1 = \sum_v b_v$, $\mathrm{Flow}_0(G, s)$ is unsatisfiable. Recall that an \emph{Atserias--Dalmau $D$-extendable family}~\cite{AD08} for a CNF is a nonempty downward-closed family $\mathcal{H}$ of partial assignments of size $\le D$ that falsifies no input clause and is closed under $1$-variable extension whenever $|\rho| < D$ (implying Resolution width $W_{\mathrm{Res}} \ge D$), that $\mathrm{IND}_m(p, y) := y_{\mathrm{bin}(p)}$ ($p \in \{0, 1\}^d$, $y \in \{0, 1\}^m$, $m = 2^d$) is the index gadget, and that $\mathrm{NSR}/\F$ denotes twin-variable static Nullstellensatz over $\F$ (with formal complement variables $\bar{x}_i = 1 - x_i$).

\begin{theorem}[Residual-cut flow lifting and all-characteristic $\mathrm{NS}/\F$, $\mathrm{PCR}/\F$ incomparability]\label{thm:flow-lifting}
Let $\Phi_{\mathrm{flow}} := \mathrm{Flow}_0(G, s) \circ \mathrm{IND}_m$, where $\mathrm{IND}_m : \{0, 1\}^d \times \{0, 1\}^m \to \{0, 1\}$ ($d = \lceil c \log_2(3n) \rceil$, so $m = 2^d \in [(3n)^c, 2(3n)^c)$ for a sufficiently large constant $c$ per~\cite{GGKS18}) is the index gadget.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Linear Resolution width at fixed degree~$6$:} For all $n > 28 / \alpha$, $\mathrm{Flow}_0(G, s)$ admits an Atserias--Dalmau~\cite{AD08} $D$-extendable family with $D = \lceil \frac{\alpha n}{4} \rceil - 2 = \Omega(n)$, hence $W_{\mathrm{Res}}(\mathrm{Flow}_0(G, s)) \ge \lceil \frac{\alpha n}{4} \rceil - 2$.
  \item \emph{Universal polynomial monomial-size $\mathrm{NS}/\F$ and $\mathrm{PCR}/\F$ upper bound:} Over \emph{every} field $\F$ of every characteristic $p \ge 0$ (including $\Q$, $\R$, and every finite field $\F_p$), $\mathrm{PCR}/\F$ and twin-variable static $\mathrm{NSR}/\F$ refute $\Phi_{\mathrm{flow}}$ in $O(n m^6 \log m + n m \log n) = \operatorname{poly}(n)$ monomials and degree $6d + 6 = O(\log n)$ (and twin-free static $\mathrm{NS}/\F$ in $O(n m^{12}) = \operatorname{poly}(n)$ monomials at the same degree; likewise degree-$O(\log n)$ $\mathrm{SoS}$ over $\R$).
  \item \emph{All-fields bidirectional exponential/superpolynomial incomparability on Boolean CNFs:} Every refutation of $\Phi_{\mathrm{flow}}$ in semantic Cutting Planes (hence binary $\mathrm{CP}$, $\mathrm{CP}^*$, unrestricted binary $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and $1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$) requires size $2^{\Omega(n)}$, and every refutation in unary $\mathrm{SP}^*$ requires super-polynomial size $2^{\Omega(\sqrt{n})}$. Conversely, on the constant-degree bipartite expander Functional Pigeonhole Principle CNF $G\text{-}\mathrm{FPHP}^{n+1}_n$, unary $\mathrm{CP}^*$ (which translates with linear overhead into $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and $1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$) and unary $\mathrm{SP}^*$ both refute in $O(n)$ size and $O(1)$ max coefficient while twin-free Polynomial Calculus ($\mathrm{PC}/\F$), $\mathrm{PCR}/\F$, and static twin-free $\mathrm{NS}/\F$ require size $2^{\Omega(n)}$ over every field $\F$~\cite{IPS99,AR01,MN15}. Hence $\mathrm{NS}/\F$ and $\mathrm{PCR}/\F$ over \emph{every} field $\F$ are unconditionally incomparable with all these geometric/disjunctive systems on Boolean CNFs.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Put $D := \lceil \frac{\alpha n}{4} \rceil - 2$ ($n > 28/\alpha \implies D \ge 6$ and $D + 1 < \frac{\alpha n}{4}$ strictly, so $n - \frac{2(D + 1)}{\alpha} > \frac{n}{2} \ge 2$). For any flow $x \in \{0, 1\}^A$, let $G_x$ be the residual directed multigraph replacing each arc $a = (u \to w)$ by $(u \to w)$ if $x(a) = 0$ and $(w \to u)$ if $x(a) = 1$. Whenever $Y_v(x) = \mathbf{1}[v = s] - \mathbf{1}[v = t]$ for a sink $t \in V$, using $\sum_{v \in S} Y_v(x) = \sum_{a \in \delta^+_G(S)} x(a) - \sum_{a \in \delta^-_G(S)} x(a)$ yields the \emph{exact residual cut identity}
\[
  |\delta^+_{G_x}(S)| \;=\; |\delta^+_G(S)| - \sum_{v \in S} Y_v(x) \;=\; |\delta^+_G(S)| - \bigl(\mathbf{1}[s \in S] - \mathbf{1}[t \in S]\bigr) \;\ge\; |\delta^+_G(S)| - 1,
\]
and symmetrically $|\delta^-_{G_x}(S)| \ge |\delta^-_G(S)| - 1$. Deleting any $|E_0| \le D$ labeled residual arcs from $G_x$ and topologically ordering the strongly connected components (SCCs) $C_1, \dots, C_r$ of $G_x \setminus E_0$, let $j^*$ be minimal with $|C_1 \cup \dots \cup C_{j^*}| > n/2$. Both prefix $A_0 := C_1 \cup \dots \cup C_{j^* - 1}$ and suffix $B_0 := C_{j^* + 1} \cup \dots \cup C_r$ have size $\le n/2$ and zero incoming (resp.\ outgoing) arcs in $G_x \setminus E_0$, forcing $|A_0|, |B_0| \le \frac{D + 1}{\alpha}$. Hence $C^*(x, E_0) := C_{j^*}$ is the unique giant SCC of $G_x \setminus E_0$, of size $\ge n - \frac{2(D + 1)}{\alpha} > \frac{n}{2} \ge 2$.

Let $\mathcal{H}$ be the family of all partial assignments $\rho : E_0 \to \{0, 1\}$ ($|E_0| \le D$) admitting $(x, t)$ extending $\rho$ with $Y_v(x) = \mathbf{1}[v = s] - \mathbf{1}[v = t]$ and $t \in C^*(x, E_0)$. Clearly $\emptyset \in \mathcal{H}$ ($x \equiv \mathbf{0}, t = s$), and $\mathcal{H}$ is downward closed. For $1$-step extension ($E'_0 = E_0 \cup \{a^*\}$, $|E'_0| \le D$): if $t \in C^*(x, E'_0)$, keep $(x, t)$ and set $\rho'(a^*) := x(a^*)$; otherwise $|C^*(x, E_0)| > n/2$ and $|C^*(x, E'_0)| > n/2$ intersect, so choose a simple directed path $P : t \leadsto t'$ in $G_x \setminus E_0$ terminating at the \emph{first} vertex $t' \in C^*(x, E'_0)$. Because $P$ is simple, its underlying arcs in $A$ are pairwise distinct; flipping $x'(a) := 1 - x(a)$ along $P$ and setting $\rho'(a^*) := x'(a^*)$ updates $Y_v(x') = \mathbf{1}[v = s] - \mathbf{1}[v = t']$ while leaving $E_0$ untouched and leaving every arc inside $G_x[C^*(x, E'_0)] \setminus E'_0$ unflipped (since $P$ has no arc with both endpoints in $C^*(x, E'_0)$), so $t' \in C^*(x, E'_0) \subseteq C^*(x', E'_0)$. Finally, since every clause at vertex $v$ has width~$6$, falsifying one forces all $6$ arcs incident to $v$ into $E_0$, making $\{v\}$ a singleton SCC in $G_x \setminus E_0$ and forcing $v \neq t$ and $Y_v(x) = b_v$. By Atserias--Dalmau~\cite{AD08}, $W_{\mathrm{Res}}(\mathrm{Flow}_0(G, s)) \ge D$.

(b) For each arc $a \in A$, derive $A_a := \sum_{j \in \{0, 1\}^d} \chi_j(p^{(a)}) - 1 = 0$ ($\chi_j(p) := \prod_{j_r=1} p_r \prod_{j_r=0} \bar{p}_r$) in $O(m \log m)$ monomials and degree $d$ over every field $\F$. At each vertex $v \in V$ (incident arcs $e_1, e_2, e_3 \in \delta^+(v)$, $e_4, e_5, e_6 \in \delta^-(v)$) and pointer $6$-tuple $\vec{j} \in (\{0, 1\}^d)^6$, the lifted CNF axioms forbidding $w_v(\vec{\gamma}) := \gamma_1 + \gamma_2 + \gamma_3 - \gamma_4 - \gamma_5 - \gamma_6 - b_v \neq 0$ encode with $\ell(y, 1) := y$ and $\ell(y, 0) := \bar{y}$ (rewritten to $1 - y$ via $y + \bar{y} - 1 = 0$ in $O(1)$ steps per tuple for $\mathrm{NSR}/\F$ and $\mathrm{PCR}/\F$, and directly $1 - y$ in twin-free $\mathrm{NS}/\F$) as $C_{v, \vec{j}, \vec{\gamma}} := (\prod_{r=1}^6 \chi_{j_r}(p^{(e_r)}))\prod_{r=1}^6 \ell(y^{(e_r)}_{j_r}, \gamma_r) = 0$. The multilinear identity $\sum_{\vec{\gamma} : w_v(\vec{\gamma}) \neq 0} w_v(\vec{\gamma})\prod_{r=1}^6 \ell(y_r, \gamma_r) = y_1 + y_2 + y_3 - y_4 - y_5 - y_6 - b_v$ holds identically in $\Z[y_1, \dots, y_6]$, hence over \emph{every} field $\F$, deriving $P_{v, \vec{j}} := (\prod_{r=1}^6 \chi_{j_r}(p^{(e_r)}))(\sum_{r=1}^3 y^{(e_r)}_{j_r} - \sum_{r=4}^6 y^{(e_r)}_{j_r} - b_v) = 0$. Inner-to-outer factored balanced-tree summation across $r = 6, \dots, 1$ (e.g., summing $P_{v, \vec{j}}$ over $j_6 \in \{0, 1\}^d$ gathers $y_{j_6}^{(e_6)}$ into $E_{e_6}$ while factoring out $\sum_{j_6} \chi_{j_6}(p^{(e_6)}) = 1 + A_{e_6}$ on the remaining five terms) derives the $(6m + 1)$-monomial vertex equation $V_v := \sum_{a \in \delta^+(v)} E_a - \sum_{a \in \delta^-(v)} E_a - b_v = 0$ ($E_a := \sum_j \chi_j(p^{(a)}) y^{(a)}_j$) in $O(m^6 \log m)$ monomials and degree $6d + 6$. Summing $V_v$ over $v \in V$ cancels every $E_a$ identically over $\Z$, deriving $-1 = 0$ in $O(n m^6 \log m + n m \log n)$ monomials in $\mathrm{PCR}/\F$ and static twin-variable $\mathrm{NSR}/\F$ (expanding the factored telescopic sum multiplies at most $O(m^5)$ outer monomials per vertex---$m^5$ pointer tuples on $b_v$ and $m^{r-1}$ outer tuples times $O(m)$-monomial sums $E_{e_s}$---by the $O(m)$-monomial binary-tree certificate $\sum_{k=1}^d \sum_{b \in \{0, 1\}^{k-1}} \chi_b(p^{(e_r)}_{1\dots k-1})(p^{(e_r)}_k + \bar{p}^{(e_r)}_k - 1) = A_{e_r}$, staying within $O(n m^6) \le O(n m^6 \log m)$ monomials), and in $O(n m^{12})$ monomials in twin-free $\mathrm{NS}/\F$ via $\bar{p} = 1 - p$ (where $A_a \equiv 0$). Over $\R$, the resulting static $\mathrm{NS}/\R$ identity $-1 = \sum g_i f_i$ directly yields a degree-$(6d + 6)$ $\mathrm{SoS}$ refutation with zero square terms.

(c) By Part~(a) and the DAG-like lifting theorem of Garg, G\"o\"os, Kamath, and Sokolov~\cite{GGKS18}, every semantic $\mathrm{CP}$ (Triangle-DAG) refutation of $\Phi_{\mathrm{flow}}$ requires size $2^{\Omega(n)}$. Every binary split cut $g \ge 0$ (subsuming $\mathrm{GMI}/\mathrm{MIR}$~\cite{CL01}) is semantically implied over $\{0, 1\}^N$ by its two branch Farkas combinations $g + \lambda_1 h \ge 0$ and $g + \lambda_2(1 - h) \ge 0$ (each derivable in $O(m + S)$ positive combinations), and every rule of $1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ is a $2$-premise semantic $\mathrm{CP}$ step, so all of $\mathrm{CP}, \mathrm{SC}, \mathrm{GMI}, \mathrm{MIR}, 1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ require size $2^{\Omega(n)}$ on $\Phi_{\mathrm{flow}}$. By the quasipolynomial simulation of unary $\mathrm{SP}^*$ in $\mathrm{CP}$ due to Fleming et al.~\cite{FGI+21} (size $S$ simulating in $\mathrm{CP}$ size $S^{O(\log S + \log N)}$), every unary $\mathrm{SP}^*$ refutation requires $S = 2^{\Omega(\sqrt{n})}$. Conversely, on constant-degree expander $G\text{-}\mathrm{FPHP}^{n+1}_n$ (max hole degree $\Delta_V = O(1)$): (i) deriving each hole clique $S_j := \sum_{i=1}^j x_{u_i, v} \le 1$ inductively from the pairwise hole axioms via $(j - 2)S_{j-1} + \sum_{i=1}^{j-1}(x_{u_i, v} + x_{u_j, v} \le 1) \xrightarrow{\mathrm{DIV}\,(j-1)} S_j \le 1$ in $O(\Delta_V^2) = O(1)$ lines and summing with the $n + 1$ pigeon clauses refutes $G\text{-}\mathrm{FPHP}^{n+1}_n$ in $O(n)$ lines of unary $\mathrm{CP}^*$; and (ii) sequentially branching on $\sum_{u \in N(v)} x_{u, v} \le 1$ vs.\ $\ge 2$ for $v = 1, \dots, n$, refuting each $\ge 2$ branch in $O(2^{\Delta_V}) = O(1)$ variable splits via the pairwise hole axioms, yields an $O(n)$-size caterpillar-tree unary $\mathrm{SP}^*$ refutation whose final leaf contradicts the $n + 1$ pigeon clauses at the LP level; moreover, the $O(n)$-line unary $\mathrm{CP}^*$ refutation translates with linear overhead into $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{GMI}$, $\mathrm{MIR}$, and $1\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$. Meanwhile $\mathrm{PC}/\F$ and $\mathrm{PCR}/\F$ require $\Omega(n)$ degree~\cite{AR01,MN15} and hence size $2^{\Omega(n)}$~\cite{IPS99} over every field $\F$; because multilinearizing any size-$S$ static twin-free $\mathrm{NS}/\F$ refutation of a bounded-width CNF with distinct variables in each clause yields an $O((n+1)(S+1)^2)$-monomial $\mathrm{PCR}/\F$ refutation, static twin-free $\mathrm{NS}/\F$ likewise requires monomial size $2^{\Omega(n)}$ over every field $\F$.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  sys/.style={draw=black!65, rounded corners=4pt, inner sep=5pt, align=center, font=\footnotesize\bfseries, minimum width=3.10cm, minimum height=0.96cm},
  geom/.style={sys, draw=okgreen, thick, fill=okgreenfill},
  alg/.style={sys, draw=accentblue, dashed, thick, fill=accentbluefill},
  hyb/.style={sys, draw=accentpurple, very thick, double=white, double distance=0.8pt, fill=accentpurplefill},
  sim/.style={-{Stealth[length=2.4mm]}, thick, okgreen!80!black},
  sep/.style={{Stealth[length=2.3mm]}-{Stealth[length=2.3mm]}, thick, failred!85!black, dashed},
  beat/.style={-{Stealth[length=2.4mm]}, thick, accentblue!85!black},
  lbl/.style={font=\scriptsize, fill=white, inner sep=1.8pt, align=center}
]

\node[geom] (rescp) at (0.0, 4.65) {$3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$\\[-1pt]\scriptsize (unary, width $3$)};
\node[geom] (rescp2) at (6.4, 4.65) {$2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*{+}\mathrm{SC}^*)$\\[-1pt]\scriptsize (unary, width $2$)};
\node[geom, minimum width=3.75cm] (nfcp) at (15.0, 4.65) {$w$-, $2$-, $3$-, $(k{+}1)\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP})$\\[-1pt]\scriptsize (preserves input weight regime)};

\node[hyb, minimum width=2.45cm, minimum height=0.80cm] (rlinz) at (10.7, 2.35) {$w\text{-}\mathrm{Res}(\mathrm{lin}_{\Z})$\\[-1pt]\scriptsize (width $w$)};

\node[hyb] (rlinfp) at (0.0, 0.0) {$(4p{+}5)\text{-}\mathrm{Res}(\mathrm{lin}_{\F_p})$\\[-1pt]\scriptsize (syntactic, prime $p$)};
\node[alg] (nspcr) at (6.4, 0.0) {$\mathrm{NS}/\F,\;\mathrm{PCR}/\F$\\[-1pt]\scriptsize (every field $\F$)};
\node[geom, minimum width=3.75cm] (cpsp) at (15.0, 0.0) {$\mathrm{CP},\;\mathrm{SC},\;\mathrm{GMI},\;\mathrm{MIR},\;\mathrm{SP}^*$\\[-1pt]\scriptsize (semantic / unary $\mathrm{SP}^*$; $\mathrm{Cross}, \mathrm{Simp}_k$)};

\node[hyb] (rlinf) at (6.4, -3.15) {Semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$\\[-1pt]\scriptsize (arbitrary DAG, every char.)};

\draw[okgreen!75!black, thick, dotted] (rescp.east) -- node[lbl, above=2pt] {both $O_p(n^2)$\\on $\mathrm{Tseitin}_p$} (rescp2.west);

\draw[sim] (rlinz.north east) -- node[lbl, pos=0.48, left=4pt] {Thm.~\ref{thm:rescp-tseitin}(b)\\$O(2^w S)$, no var.-coeff.\ growth} (nfcp.south west);
\draw[sim] (cpsp.north) -- node[lbl, right=4pt] {Thm.~\ref{thm:rescp-tseitin}(b): $\mathrm{SC},\mathrm{Cross},\mathrm{Simp}_k$\\$O(kS(m{+}S))$, $0$-mult.\ blowup} (nfcp.south);

\draw[beat] (rescp.south east) -- node[lbl, sloped, pos=0.50, above=2pt] {Thm.~\ref{thm:rescp-tseitin}(a): $\mathrm{Tseitin}_2$} node[lbl, sloped, pos=0.50, below=2pt] {$O(n^2)$ vs.\ $2^{\Omega(n)}$ ($\Q$, odd $q$)\\\& $\Omega(n)$ $\mathrm{SoS}$ deg} (nspcr.north west);

\draw[sep] (nspcr.east) -- node[lbl, above=4pt] {Thm.~\ref{thm:flow-lifting}(b,c): $\perp_{\exp}$ ($\forall\F$)} node[lbl, below=4pt] {$\mathrm{Flow}_0{\circ}\mathrm{IND}_m$\\[-1pt]vs.\ $G\text{-}\mathrm{FPHP}$} (cpsp.west);

\draw[beat] (nspcr.south) -- node[lbl, right=4pt] {Thm.~\ref{thm:hall-width}(b): $\mathrm{Flow}_0{\circ}\mathrm{MAJ}_3$\\$O(n)$ lines ($\mathrm{NS}/\mathrm{PCR}/\mathrm{SoS}$) vs.\ $\min(\mathrm{char}(\F){-}1,\Omega(\sqrt{n}))$} (rlinf.north);
\draw[beat] (cpsp.south) to[out=-128, in=8] node[lbl, pos=0.48, below right=3pt] {Thm.~\ref{thm:hall-width}(b): $H\text{-}\mathrm{WPHP}{\circ}G_{10}$\\$O(n)$ $\mathrm{CP}^*$ vs.\ $\min(\mathrm{char}(\F){-}1,\Omega(\sqrt{n}))$} (rlinf.east);
\draw[beat] (rlinfp.south) to[out=-55, in=172] node[lbl, pos=0.52, below left=6pt, xshift=-4pt] {Thm.~\ref{thm:hall-width}(b): $\mathrm{Tseitin}_p^{\mathrm{bool}}{\circ}G^{(p)}$\\$O_p(n)$ lines vs.\ char~$0$ \&\\$\min(q{-}1,\Omega(\sqrt{n}))$ ($q \neq p$)} (rlinf.west);

\end{tikzpicture}%
}
\caption{Directed map of the bounded-blowup compilers and exponential/width separations established in Sections~\ref{sec:geom-alg} and~\ref{sec:hall-width}. Node families are distinguished by shade and border style: geometric systems (light green, solid border), algebraic systems (medium blue, dashed border), and linear-equation resolution systems (deeper lavender, double border). Solid green arrows denote explicit polynomial-size compilers (no variable-coefficient growth from $w\text{-}\mathrm{Res}(\mathrm{lin}_{\Z})$, and zero multiplier-magnitude blowup from $\mathrm{SC}, \mathrm{Cross}, \mathrm{Simp}_k$; Theorem~\ref{thm:rescp-tseitin}(b)); solid blue arrows denote exponential size, linear $\mathrm{SoS}$ degree, or characteristic-capped $\Omega(\sqrt{n})$ width separations on explicit Boolean CNFs (Theorems~\ref{thm:rescp-tseitin}(a) and~\ref{thm:hall-width}(b)); the dashed red double arrow denotes unconditional all-field bidirectional exponential/superpolynomial incomparability on Boolean CNFs (Theorem~\ref{thm:flow-lifting}(b,c)).}
\label{fig:separation-map}
\end{figure}

\section{Universal Hall-Chain Width Lifting for Semantic \texorpdfstring{$w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$}{w-Res(lin\_F)}}\label{sec:hall-width}

Fix any field $\F$ of characteristic $p \in \{2, 3, 5, \dots, +\infty\}$ (setting $p := +\infty$ when $\operatorname{char}(\F) = 0$, e.g.\ $\Q, \R, \C$, subsuming $\Z$). Prior width lower bounds for $\mathrm{Res}(\mathrm{lin})$ over $\F_2$ relied either on compiling width-$w$ $\mathrm{Res}(\oplus)$ into degree-$w$ $\mathrm{PC}/\F_2$~\cite{GK18,IS20} or on direct $\F_2$-rank analysis on the bit pigeonhole principle~\cite{EGI25} (see also~\cite{BI25} for bounded-depth $\mathrm{Res}(\oplus)$). Over characteristic~$0$ and general finite fields $\F_p$, however, lower bounds do not follow from $\mathrm{PC}$ degree~\cite{PT21}, and prior DAG lower bounds held only for non-CNF exponential-coefficient formulas~\cite{PT21,Part22} or tree-like bounded-line-pool models~\cite{dREGR26}. Here we establish a universal \emph{DAG-like semantic} width-lifting theorem working uniformly across every field characteristic, together with explicit Boolean CNF separations against cutting-plane, algebraic, and cross-characteristic systems.

An \emph{$r$-premise sound semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ refutation} ($r \ge 2$) of a Boolean CNF $\Phi$ is a finite DAG ending in $\bot$ whose leaves are input clauses of $\Phi$, whose every derived line $C$ is a disjunction of $\le w$ arbitrary-coefficient affine linear equations $L(\mathbf{x}) = \mathbf{a}^\top \mathbf{x} - c = 0$ over $\F$, and whose every derived line follows semantically over $\{0, 1\}^{N_{\mathrm{var}}}$ from at most $r$ earlier lines. For a block-structured assignment $\mathbf{y} = (\mathbf{y}^{(1)}, \dots, \mathbf{y}^{(N)}) \in (\{0, 1\}^L)^N$, the \emph{block support} of $L(\mathbf{y}) = \sum_{u=1}^N \mathbf{a}^{(u)\top}\mathbf{y}^{(u)} - c$ is $\supp^{\mathrm{blk}}(L) := \{u \in [N] : \mathbf{a}^{(u)} \neq \mathbf{0}\}$. Call a partial Boolean gadget $G : \{0, 1\}^L \to \{0, 1, \bot\}$ with disjoint nonempty fibers $\mathcal{F}_0, \mathcal{F}_1$ an \emph{$\F$-active-pair gadget} if for both $b \in \{0, 1\}$ and every $\mathbf{a} \in \F^L \setminus \{\mathbf{0}\}$, there exist $\mathbf{u}, \mathbf{v} \in \mathcal{F}_b$ with $\mathbf{a}^\top \mathbf{u} \neq \mathbf{a}^\top \mathbf{v}$ in $\F$. For a base $w_0$-CNF $F$ on $N$ variables and a partial gadget $G$, the lifted CNF $F \circ G$ includes both the lifted clauses of $F$ and the local \emph{domain clauses} forbidding $\mathbf{y}^{(u)} \notin \mathcal{F}_0 \cup \mathcal{F}_1$ for every block $u \in [N]$. Examples:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item $\mathrm{MAJ}_3$ ($L = 3$) and the band-exclusion gadget $G_{2D_0 + 2}$ ($\mathcal{F}_0 = \{|\mathbf{y}| \le 1\}$, $\mathcal{F}_1 = \{|\mathbf{y}| \ge 2D_0 + 1\}$ in $\{0, 1\}^{2D_0 + 2}$; e.g.\ $G_{10}$ at $D_0 = 4$) are $\F$-active-pair over \emph{every} field $\F$;
  \item For every prime $p \ge 2$, the \emph{mod-$p$-linear gadget} $G^{(p)} : \{0, 1\}^{p+1} \to \{0, 1, \bot\}$ with $\mathcal{F}_0^{(p)} := \{\mathbf{0}\} \cup \{\mathbf{1} - \mathbf{e}_j\}$ and $\mathcal{F}_1^{(p)} := \{\mathbf{1}\} \cup \{\mathbf{e}_j\}$ satisfies $G^{(p)}(\mathbf{y}) = \sum_{j=1}^{p+1} y_j \bmod p$ on $\mathcal{F}_0^{(p)} \cup \mathcal{F}_1^{(p)}$ and is $\F$-active-pair over every field $\F$ with $\operatorname{char}(\F) \neq p$ (if $\mathbf{a}^\top \mathbf{u}$ is constant on $\mathcal{F}_0^{(p)}$ or $\mathcal{F}_1^{(p)}$, then $a_1 = \dots = a_{p+1}$ and $p a_1 = 0 \implies \mathbf{a} = \mathbf{0}$).
\end{itemize}

\begin{lemma}[Field sumset growth and Hall-disjoint private-chain anti-concentration]\label{lem:hall-chain}
Let $\F$ have characteristic $p \in \{2, 3, 5, \dots, +\infty\}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt]
  \item For any finite nonempty $A \subset \F$ with $|A| < p$ and any $d \in \F^\times$, $|A + \{0, d\}| \ge |A| + 1$.
  \item Let $G$ be an $\F$-active-pair gadget, $P \subseteq [N]$, $\tilde{z} \in \{0, 1\}^N$, $\mathbf{y}|_P \in \prod_{u \in P} \mathcal{F}_{\tilde{z}_u}$, and $L_1, \dots, L_m$ affine equations over $\F$ with $1 \le m < p$. If $|(\bigcup_{i \in I} \operatorname{supp}^{\mathrm{blk}}(L_i)) \setminus P| \ge m|I|$ for every nonempty $I \subseteq [m]$, then there exists $\mathbf{y} = (\mathbf{y}|_P, \mathbf{y}^*)$ ($\mathbf{y}^* \in \prod_{u \notin P} \mathcal{F}_{\tilde{z}_u}$) with $L_i(\mathbf{y}) \neq 0$ for all $i \in [m]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $A + \{0, d\} = A$, picking $a \in A$ yields distinct $a + kd \in A$ for all $0 \le k < p$ (or all $k \ge 0$ when $p = \infty$), contradicting $|A| < p$.

(b) Replicating each $i \in [m]$ into $m$ left copies connected to $\operatorname{supp}^{\mathrm{blk}}(L_i) \setminus P$, Hall's theorem gives pairwise disjoint block sets $B_1, \dots, B_m \subseteq [N] \setminus P$ with $B_i \subseteq \operatorname{supp}^{\mathrm{blk}}(L_i)$ and $|B_i| = m$. Fix blocks outside $P \cup \bigsqcup_i B_i$ arbitrarily. On each $B_i = \{b_{i, 1}, \dots, b_{i, m}\}$, pick active pairs $\{\mathbf{u}_{i, s}, \mathbf{v}_{i, s}\} \subseteq \mathcal{F}_{\tilde{z}_{b_{i, s}}}$ with $d_{i, s} := (\mathbf{a}_i^{(b_{i, s})})^\top(\mathbf{v}_{i, s} - \mathbf{u}_{i, s}) \in \F^\times$. Initializing $A_0 := \{0\}$, Part~(a) gives $A_s := A_{s-1} + \{0, d_{i, s}\}$ with $|A_s| \ge \min(p, |A_{s-1}| + 1)$, so $|A_m| \ge \min(p, m + 1) = m + 1$. Choose $m + 1$ configurations $\mathbf{c}_i(0), \dots, \mathbf{c}_i(m)$ on $B_i$ attaining $m + 1$ distinct values of $\sum_{u \in B_i} \mathbf{a}_i^{(u)\top}\mathbf{y}^{(u)}$ and sample $(t_1, \dots, t_m) \sim \mathrm{Unif}(\{0, \dots, m\}^m)$ independently: conditioned on $(t_j)_{j \neq i}$, $L_i(\mathbf{y})$ vanishes for at most one choice of $t_i$ (probability $\le \frac{1}{m + 1}$), so by the union bound $\Pr[\exists i : L_i(\mathbf{y}) = 0] \le \frac{m}{m + 1} < 1$.
\end{proof}

\begin{theorem}[Universal $\Omega(\min(p - 1, \sqrt{D}))$ width lifting and cross-characteristic separations]\label{thm:hall-width}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Universal width lifting over every field $\F$:} Let $F$ be an unsatisfiable $w_0$-CNF admitting an Atserias--Dalmau $D$-extendable family $\mathcal{H}$, let $\F$ be a field of characteristic $p \in \{2, 3, \dots, +\infty\}$, let $G$ be an $\F$-active-pair gadget, and let $r \ge 2$ with $D \ge r w_0$. Every $r$-premise sound semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ refutation of $F \circ G$ (of arbitrary DAG size and arbitrary coefficients) requires
  \[
    w \;>\; \min\!\left(p - 1,\;\; \sqrt{\frac{D - r w_0}{r + 1}}\right).
  \]
  \item \emph{Separations against cutting-plane, algebraic, and cross-characteristic systems:}
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item On the lifted Weak Pigeonhole Principle ($\mathrm{WPHP}$) CNF $\Phi_{\mathrm{wphp}} := H\text{-}\mathrm{WPHP}^{2n}_n \circ G_{10}$ (for a simple $(4, 8)$-regular $(r_0, 2)$-expander $H$ with $W_{\mathrm{Res}} = \Omega(n)$, or explicitly via a $(D_0, 2D_0)$-regular lossless expander~\cite{CRVW02} paired with $G_{2D_0 + 2}$), unary $\mathrm{CP}^*$ refutes in $O(n)$ lines and $O(1)$ max variable coefficient, whereas binary semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ requires $w = \Omega(\sqrt{n})$ (and $w > \min(p - 1, \Omega(\sqrt{n}))$ over $\F_p$).
    \item On $\Phi_{\mathrm{flow}, 3} := \mathrm{Flow}_0(\vec{G}, s) \circ \mathrm{MAJ}_3$ ($\vec{G}$ an Eulerian orientation of a $4$-regular $\alpha$-expander $H$, $D = \lceil \frac{\alpha n}{8} \rceil - 2$), static $\mathrm{NS}/\F$ (every field $\F$) and $\mathrm{SoS}$ refute in $O(n)$ total monomials and degree $\le 12$, while dynamic $\mathrm{PCR}/\F$ refutes in $O(n)$ lines and $O(n\log n)$ total monomials at degree $\le 12$; by contrast, binary semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ requires $w = \Omega(\sqrt{n})$ (and $w > \min(p - 1, \Omega(\sqrt{n}))$ over $\F_p$).
    \item For every prime $p \ge 2$, let $\mathrm{Tseitin}_p^{\mathrm{bool}}(\vec{G}, s)$ denote the width-$4$ CNF encoding $\sum_{a \in \delta^+(v)} z_a - \sum_{a \in \delta^-(v)} z_a \equiv \mathbf{1}[v = s] \pmod p$ over $\{0, 1\}^A$ on the $(2, 2)$-regular Eulerian directed expander $\vec{G}$. On $\Phi_p := \mathrm{Tseitin}_p^{\mathrm{bool}}(\vec{G}, s) \circ G^{(p)}$, syntactic $(4p + 5)\text{-}\mathrm{Res}(\mathrm{lin}_{\F_p})$ refutes in $O_p(n)$ lines, static $\mathrm{NS}/\F_p$ in $O_p(n)$ total monomials, and dynamic $\mathrm{PCR}/\F_p$ in $O_p(n)$ lines and $O_p(n\log n)$ total monomials (degree $\le 4(p + 1)$), whereas binary semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ requires $w = \Omega(\sqrt{n})$ in characteristic~$0$ and $w > \min(q - 1, \Omega(\sqrt{n}))$ in every prime characteristic $q \neq p$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Suppose for contradiction a refutation $\Pi$ has derived clause width $w$ obeying $w \le p - 1$ and $(r + 1)w^2 + r w_0 \le D$. If $w = 0$, $\bot$ follows from $\le r$ axioms touching $\le r w_0 \le D$ blocks, contradicted via $\mathcal{H}$. Assume $w \ge 1$. For any finite set $\mathcal{L}$ of linear equations over $\F$ and $Q \subseteq [N]$, define the submodular potential $\Phi_{\mathcal{L}}(Q) := |Q| - w\cdot N_{\mathcal{L}}(Q)$ where $N_{\mathcal{L}}(Q) := |\{L \in \mathcal{L} : \operatorname{supp}^{\mathrm{blk}}(L) \subseteq Q\}|$. Maintain top-down from $\bot$ the invariant $\mathcal{I}_{\mathrm{Hall}}(C, P, \rho, \mathbf{y}|_P)$ on derived lines $C$: (i) $|P| \le w^2$, $\rho : P \to \{0, 1\} \in \mathcal{H}$, $\mathbf{y}|_P \in \prod_{u \in P} \mathcal{F}_{\rho(u)}$; (ii) every $L \in C$ with $\operatorname{supp}^{\mathrm{blk}}(L) \subseteq P$ satisfies $L(\mathbf{y}|_P) \neq 0$; (iii) every nonempty $I \subseteq C^{\mathrm{rem}} := \{L \in C : \operatorname{supp}^{\mathrm{blk}}(L) \not\subseteq P\}$ obeys $|\bigcup_{L \in I} \operatorname{supp}^{\mathrm{blk}}(L) \setminus P| \ge w|I|$.

At step $C_1 \land \dots \land C_r \models C$: set $P_0 := P \cup \bigcup_{C_i\text{ axiom}} \operatorname{supp}^{\mathrm{blk}}(C_i)$ ($|P_0| \le w^2 + r w_0$) and $\mathcal{L}_{\mathrm{der}} := \bigcup_{C_i\text{ derived}} C_i$ ($|\mathcal{L}_{\mathrm{der}}| \le r w$). Let $P_{\mathrm{tmp}}$ be an inclusion-maximal minimizer of $\Phi_{\mathcal{L}_{\mathrm{der}}}(Q)$ over $Q \supseteq P_0$; then $|P_{\mathrm{tmp}}| \le |P_0| + w(r w) = (r + 1)w^2 + r w_0 \le D$. Extend $\rho$ to $\rho_{\mathrm{tmp}} \in \mathcal{H}$ on $P_{\mathrm{tmp}}$ and arbitrarily to $\tilde{z} \in \{0, 1\}^N$. If $C^{\mathrm{rem}} = \emptyset$, pick any $\mathbf{y}^* \in \prod_{u \notin P} \mathcal{F}_{\tilde{z}_u}$; otherwise apply Lemma~\ref{lem:hall-chain}(b) to $C^{\mathrm{rem}}$ ($1 \le |C^{\mathrm{rem}}| \le w \le p - 1$) to obtain $\mathbf{y} = (\mathbf{y}|_P, \mathbf{y}^*)$ realizing $\rho_{\mathrm{tmp}}$ on $P_{\mathrm{tmp}}$ (hence satisfying all lifted and domain axioms touched by $P_0$) that falsifies $C$, and therefore falsifies some derived premise $C'$. Let $P_{\mathrm{new}}$ be an inclusion-maximal minimizer of $\Phi_{C'}(Q)$ over all $Q \subseteq [N]$; then $|P_{\mathrm{new}}| \le w(N_{C'}(P_{\mathrm{new}}) - N_{C'}(\emptyset)) \le w^2$. Moreover $P_{\mathrm{new}} \subseteq P_{\mathrm{tmp}}$: if $A := P_{\mathrm{new}} \not\subseteq B := P_{\mathrm{tmp}}$, letting $K := \{L' \in C' : \operatorname{supp}^{\mathrm{blk}}(L') \subseteq A, \not\subseteq B\}$, inclusion-maximality of $B$ gives $0 < \Phi_{\mathcal{L}_{\mathrm{der}}}(A \cup B) - \Phi_{\mathcal{L}_{\mathrm{der}}}(B) \le |A \setminus B| - w|K|$, while minimality of $A$ gives $0 \ge \Phi_{C'}(A) - \Phi_{C'}(A \cap B) = |A \setminus B| - w|K|$, a contradiction. Strict inclusion-maximality of $P_{\mathrm{new}}$ also gives $|\bigcup_{L' \in I}\operatorname{supp}^{\mathrm{blk}}(L') \setminus P_{\mathrm{new}}| > w|I|$ for all nonempty $I \subseteq C'^{\mathrm{rem}}$. Restricting $\rho_{\mathrm{new}} := \rho_{\mathrm{tmp}}|_{P_{\mathrm{new}}} \in \mathcal{H}$ restores $\mathcal{I}_{\mathrm{Hall}}$ at $C'$, contradicting finiteness of the DAG.

(b) For $\Phi_{\mathrm{wphp}}$: a simple $(4, 8)$-regular $(r_0, 2)$-expander $H$ with $r_0 = \lfloor 10^{-3}n \rfloor$ exists by standard configuration-model counting (with asymptotic simplicity via~\cite{McK81}; an explicit constant-degree $(D_0, 2D_0)$-regular lossless expander exists via~\cite{CRVW02}, paired with $G_{2D_0 + 2}$). By Hall's theorem on the bipartite expander, the standard maximal-deficiency matching family $\mathcal{H}$ gives $D = \lfloor r_0 / 6 \rfloor = \Omega(n)$ (every set of $\le r_0$ pigeons expands by $\ge 2$, ensuring every partial matching strategy on $\le D$ edges extends without Hall obstruction). By the domain clauses of $G_{10}$, each pigeon $u$ has at least one incident edge in $\mathcal{F}_1$, obeying $\sum_{e \ni u} S_e \ge 9$ ($S_e := \sum_{j=1}^{10} y^{(e)}_j$), while each hole $v$ has at most one incident edge in $\mathcal{F}_1$ and at least seven in $\mathcal{F}_0$, obeying $\sum_{e \ni v} S_e \le 10 + 7\cdot 1 = 17$; since each vertex constraint touches only $O(1)$ variables, implicational completeness of unary $\mathrm{CP}^*$ on $O(1)$ variables gives constant-size local $\mathrm{CP}^*$ derivations per vertex that sum to $18n \le \sum S_e \le 17n$, refuting in $O(n)$ lines. For $\Phi_{\mathrm{flow}, 3}$: $\mathrm{MAJ}_3(y_1, y_2, y_3) = y_1 y_2 + y_1 y_3 + y_2 y_3 - 2 y_1 y_2 y_3$ over $\Z$, so local degree-$12$ $\Z$-multilinear interpolation per vertex sums to $-1 = 0$ in $O(n)$ total monomials in static $\mathrm{NS}/\F$ and $\mathrm{SoS}$ over every field $\F$ (and in $O(n)$ lines and $O(n\log n)$ total monomials in dynamic $\mathrm{PCR}/\F$ via balanced binary-tree summation across vertices, matching Theorem~\ref{thm:flow-lifting}(b)), while Eulerianity of $\vec{G}$ gives $|\delta^+_{\vec{G}}(S)| = |\delta^-_{\vec{G}}(S)| = \frac{1}{2}|\delta_H(S)| \ge \frac{\alpha}{2}|S|$, yielding $D = \lceil \frac{\alpha n}{8} \rceil - 2$ for $n > 40 / \alpha$ by the same residual-cut argument as Theorem~\ref{thm:flow-lifting}(a) (now with vertex degree~$4$ and effective expansion $\alpha/2$). For $\Phi_p$: the same $D$-extendable family $\mathcal{H}$ for $\mathrm{Flow}_0(\vec{G}, s)$ satisfies every mod-$p$ vertex constraint, so Part~(a) gives the lower bounds whenever $\operatorname{char}(\F) \neq p$; over $\F_p$, every satisfying assignment $\vec{\gamma} \in \{0, 1\}^{4(p+1)}$ of $L_v(\mathbf{y}_v) = 0$ obeys $L_v(\mathbf{y}_v) = \sum c_r(y_r - \gamma_r)$, yielding the width-$(4p + 5)$ clause $(L_v(\mathbf{y}_v) = 0) \lor \bigvee_{r=1}^{4(p+1)}(y_r = 1 - \gamma_r)$, so exhaustive truth-table resolution on the $4(p + 1)$ incident variables of each vertex (combining with the falsified-assignment and domain clauses of $G^{(p)}$) derives $(L_v(\mathbf{y}_v) = 0)$ in width $4p + 5$ and $O_p(1)$ lines, summing across $v \in V$ to $(-1 = 0) \vdash \bot$ in $O_p(n)$ lines (and analogously yielding $O_p(n)$ total monomials in static $\mathrm{NS}/\F_p$ and $O_p(n)$ lines / $O_p(n\log n)$ total monomials in dynamic $\mathrm{PCR}/\F_p$ via balanced binary-tree summation).
\end{proof}

\section{Exact Integer Eisenstein Cliffs and the Boolean Lebesgue Barrier}\label{sec:eisenstein}

Classical irrational-slope cutting-plane constructions~\cite{Chv73,CKS90,DT20,FGI+21} show that restricting cut coefficients can dramatically inflate cutting-plane rank, while in fixed dimension~$d$, Bhardwaj and Narayanan~\cite{BN26} recently proved that unrestricted binary split cuts always admit polynomial-length refutations of any bounded rational integer-empty polyhedron (rational polytope; cf.~\cite{CCT87,Dash10}). Conversely, Hirsch and Kojevnikov~\cite{HK06} highlighted that separating binary from unary cutting-plane systems on Boolean CNFs remains elusive. Here we isolate the exact geometric obstruction on $[0, 1]^N$ and construct explicit full-dimensional exact integer-coefficient polytopes in every fixed dimension $d \ge 2$ exhibiting a literal $1$-versus-$2^{\Omega(L_{\mathrm{LP}}/d)}$ binary-versus-bounded-coefficient cliff even against real-semantic $\mathrm{Res}(\mathrm{SoS})$ and $k$-branch $\mathrm{Cross}_k$, paired with tight matching upper and lower bounds (illustrated in Figure~\ref{fig:eisenstein-slabs} and summarized alongside Sections~\ref{sec:geom-alg}--\ref{sec:hall-width} in Table~\ref{tab:proof-map}).

A \emph{real-semantic $\mathrm{Res}(\mathrm{SoS}) / \mathrm{Res}(\mathrm{CP})$ refutation} of a polytope $P \subseteq \R^d$ with max integrality coefficient $M$ is a DAG of disjunctions of arbitrary real predicates ending in $\bot$, charging \emph{zero} for any real-sound deduction $C_1 \land \dots \land C_r \models_{\R^d} C_{\mathrm{new}}$ (subsuming arbitrary-degree $\mathrm{SoS}$ over $\R^d$) and charging $1$ unit for each $M$-bounded integrality step (split axiom, $\mathrm{DIV}\,q$, or split-case elimination with $\|\mathbf{a}\|_\infty \le M$). Similarly, \emph{split-normal $M$-bounded $\mathrm{CG}/\mathrm{SC}/\mathrm{GMI}/\mathrm{MIR}$} restricts every integer split disjunction normal $\mathbf{a} \in \Z^d$ to $\|\mathbf{a}\|_\infty \le M$ while leaving LP Farkas multipliers unrestricted real numbers (for $\mathrm{CG}$, the split normal coincides with the derived cut normal). For any dimension $d \ge 2$ and integer length $K \ge 1$, put $\alpha := 2^{1/d}$, $\mathbf{v} := (1, \alpha, \dots, \alpha^{d-1})^\top$, odd modulus $Q := 2\lceil \frac{1}{2}(2d)^d K^2 \rceil + 1$, $q_0 := Q$, $q_1 \in \{\lfloor Q\alpha \rfloor, \lfloor Q\alpha \rfloor + 1\}$ even (so $Q - q_1 = 2m_0 + 1$ is odd), $q_r := \lfloor Q \alpha^r \rfloor$ ($2 \le r \le d - 1$), and $\tilde{\mathbf{v}} := \frac{1}{Q}(q_0, \dots, q_{d-1})^\top$. Define the $2d$-facet full-dimensional exact integer-coefficient \emph{Eisenstein polytope}
\begin{equation}\label{eq:Pint-def}
  \begin{split}
    P_{\mathrm{int}}(d, K) \;:=\; \Bigl\{\,\mathbf{x} \in \R^d \;:\;\;
    &1 \le 2x_1 \le 2K + 1, \\
    &-1 \le 4Q x_r - 4 q_{r-1} x_1 - 2(Q - q_{r-1}) \le +1 \;\; (\forall\, r = 2, \dots, d)\,\Bigr\},
  \end{split}
\end{equation}
of LP bit-length $L_{\mathrm{LP}} = \Theta(d\log Q) = \Theta(d^2 \log d + d\log K)$.

\begin{theorem}[Boolean Lebesgue barrier and exact integer Eisenstein $1$-vs.-$2^{\Omega(L_{\mathrm{LP}}/d)}$ cliff]\label{thm:eisenstein}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Exact Boolean Lebesgue-measure barrier:} For \emph{every} $0$--$1$ polytope $P \subseteq [0, 1]^N$ of affine dimension $d = \dim(\operatorname{aff}(P)) \ge 1$, there exists $j \in [N]$ such that the single unit-coefficient slab $I_j := \{\mathbf{x} \in P : 0 < x_j < 1\}$ satisfies $\mu_d(P \setminus I_j) = 0$. Hence no Lebesgue-measure subadditivity argument can yield a lower bound $> 1$ on any Boolean $0$--$1$ polytope or CNF.
  \item \emph{Exact integer-coefficient full-dimensional Eisenstein cliff:} For every $d \ge 2$ and $K \ge 1$, $P_{\mathrm{int}}(d, K) \subset (0, 2K + 1)^d$ has positive volume $\mu_d(P_{\mathrm{int}}(d, K)) = K (2Q)^{-(d-1)} > 0$ and $P_{\mathrm{int}}(d, K) \cap \Z^d = \emptyset$, and satisfies:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item \emph{$1$-round binary refutation:} Unrestricted binary $\mathrm{CG}, \mathrm{CP}, \mathrm{SC}, \mathrm{GMI}, \mathrm{MIR}, \mathrm{SP}$ all refute $P_{\mathrm{int}}(d, K)$ in literally $1$ round/cut (normal $\mathbf{a}_{\mathrm{bin}} = (-q_1, Q, 0, \dots, 0)^\top$).
    \item \emph{$M$-bounded real-semantic $\mathrm{Res}(\mathrm{SoS}) / \mathrm{Cross}_k$ lower bound:} For every $1 \le M \le K^{1/(d-1)}$ and $k \ge 1$, every $M$-bounded real-semantic $\mathrm{Res}(\mathrm{SoS})/\mathrm{Res}(\mathrm{CP})/\mathrm{SP}/\mathrm{SC}$ refutation requires $> \frac{K}{2(2dM)^{d-1}}$ integrality steps (and $> \frac{K}{2k(2dM)^{d-1}}$ $k$-branch $\mathrm{Cross}_k$ steps). Whenever $K \ge (2dM)^{2d}$ (and for any fixed $k \ge 1$ in $\mathrm{Cross}_k$), $L_{\mathrm{LP}} = \Theta(d\log K)$ and this yields a literal $1$-versus-$2^{\Omega(L_{\mathrm{LP}}/d)}$ cliff.
    \item \emph{Exact tightness and exponential $\mathrm{SP}$-depth vs.\ $\mathrm{SC}$-rank separation:} For every $1 \le M \le K^{1/(d-1)}$, $M$-bounded $\mathrm{SP}$ refutes $P_{\mathrm{int}}(d, K)$ in matching size $O_d(K / M^{d-1})$ and depth $O(d\log d + \log K)$, whereas split-normal $M$-bounded $\mathrm{CG}/\mathrm{SC}/\mathrm{GMI}/\mathrm{MIR}$ requires exact rank $\Theta_d(K / M^{d-1})$ (both matching upper and lower bounds).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $d \ge 1$, pick distinct $\mathbf{p} \neq \mathbf{q} \in P$ differing at coordinate $j \in [N]$. Neither hyperplane $H_0 = \{x_j = 0\}$ nor $H_1 = \{x_j = 1\}$ contains $\operatorname{aff}(P)$, so both intersections $P \cap H_0$ and $P \cap H_1$ have affine dimension $\le d - 1$ and $\mu_d$-measure $0$; since $P \setminus I_j = (P \cap H_0) \cup (P \cap H_1)$, $\mu_d(P \setminus I_j) = 0$.

(b) Setting $t := x_1 - \tfrac{1}{2} \in [0, K]$ and $\delta_r := x_r - (\tfrac{1}{2} + t\tilde{v}_r) \in [-\frac{1}{4Q}, \frac{1}{4Q}]$ ($r \ge 2$) is a unit-determinant shear bijection from $[0, K] \times [-\frac{1}{4Q}, \frac{1}{4Q}]^{d-1}$ onto $P_{\mathrm{int}}(d, K)$, giving $\mu_d = K(2Q)^{-(d-1)} > 0$. At $r = 2$, dividing by~$4$ yields $m_0 + \frac{1}{4} \le Q x_2 - q_1 x_1 \le m_0 + \frac{3}{4}$, which rounds in $1$ binary $\mathrm{CG}/\mathrm{CP}/\mathrm{SC}/\mathrm{SP}$ round to $Q x_2 - q_1 x_1 \ge m_0 + 1$ and $\le m_0$, deriving $0 \ge 1$ (and $P_{\mathrm{int}}(d, K) \cap \Z^d = \emptyset$).

For the lower bound: for any $\mathbf{a} \in [-M, M]^d \setminus \{\mathbf{0}\}$, $X^d - 2$ is irreducible over $\Q$ by Eisenstein's criterion at~$2$, so $\gamma := \mathbf{a}^\top \mathbf{v} = \sum_{j=0}^{d-1} a_{j+1} \alpha^j \in \Z[\alpha] \setminus \{0\}$ has $|N_{\Q(\alpha)/\Q}(\gamma)| \ge 1$. Each conjugate $\gamma^{(s)}$ ($1 \le s \le d - 1$) obeys $|\gamma^{(s)}| \le M\sum_{j=0}^{d-1} 2^{j/d} < 2dM$, forcing $|\mathbf{a}^\top \mathbf{v}| > (2dM)^{-(d-1)}$. Since $M \le K^{1/(d-1)}$ implies $(2dM)^d \le (2d)^d K^2 < Q$, we have $|\mathbf{a}^\top(\tilde{\mathbf{v}} - \mathbf{v})| \le \frac{dM}{Q} < \frac{1}{2(2dM)^{d-1}}$, whence $|\mathbf{a}^\top \tilde{\mathbf{v}}| > \frac{1}{2(2dM)^{d-1}}$. Along the core segment $\mathbf{x}(t) := (\tfrac{1}{2}, \dots, \tfrac{1}{2})^\top + t\tilde{\mathbf{v}} \in P_{\mathrm{int}}(d, K)$ ($t \in [0, K]$), every real-sound deduction satisfies $\operatorname{False}(C_{\mathrm{new}}) \subseteq \bigcup_i \operatorname{False}(C_i)$, while each $M$-bounded integrality step (including $\mathrm{DIV}\,q$ with $q \nmid b$, whose falsified half-open slab $\{b/q \le \mathbf{a}^\top \mathbf{x} < \lceil b/q \rceil\}$ lies inside the open unit slab $\{\lceil b/q \rceil - 1 < \mathbf{a}^\top \mathbf{x} < \lceil b/q \rceil\}$) introduces an open interval of $t$ of length $\le |\mathbf{a}^\top \tilde{\mathbf{v}}|^{-1} < 2(2dM)^{d-1}$ (at most $k$ intervals for $\mathrm{Cross}_k$). Covering $[0, K]$ directly by these open intervals (no measurability needed for arbitrary real predicates) forces $> \frac{K}{2(2dM)^{d-1}}$ integrality steps; for simultaneous split-normal $M$-bounded $\mathrm{SC}/\mathrm{CG}/\mathrm{GMI}/\mathrm{MIR}$, any interior open slab has both endpoints inside the surviving core interval $[a_s, b_s]$ and is restored by taking convex hull, so each round trims at most $2(2dM)^{d-1}$ from each end and requires rank $> \frac{K}{4(2dM)^{d-1}}$.

For the matching upper bounds: if $M \ge 2d$, set $M' := \lfloor M/(2d) \rfloor$; by Dirichlet pigeonhole on the $(M' + 1)^{d-1}$ vectors in $\{0, \dots, M'\}^{d-1}$, two distinct vectors have $\sum_{r=2}^d c_r \tilde{v}_r \bmod 1$ within $(M' + 1)^{-(d-1)}$, so their difference $(a^*_2, \dots, a^*_d) \in [-M', M']^{d-1} \setminus \{\mathbf{0}\}$ with $a^*_1 := \operatorname{round}(-\sum_{r=2}^d a^*_r \tilde{v}_r)$ obeys $|a^*_1| \le 2(d - 1)M' + 1 \le M$ and $0 < |\mathbf{a}^{*\top}\tilde{\mathbf{v}}| \le (4d)^{d-1}/M^{d-1}$ (for $M < 2d$, take $\mathbf{a}^* := \mathbf{e}_1$; negate $\mathbf{a}^*$ if needed so $\mathbf{a}^{*\top}\tilde{\mathbf{v}} > 0$). Across $P_{\mathrm{int}}(d, K)$, $|\sum_{r=2}^d a^*_r \delta_r| \le \frac{(d - 1)M}{4Q} < \frac{1}{4}$, so $\mathbf{a}^{*\top} P_{\mathrm{int}}(d, K)$ contains $L_0 \le \lfloor (4d)^{d-1} K / M^{d-1} \rfloor + 2$ integers $\gamma$. Balanced binary $\mathrm{SP}$ search over the $L_0$ integer slices takes depth $\lceil \log_2(L_0 + 1) \rceil = O(d\log d + \log K)$ and size $O(L_0)$ to isolate slices $\mathbf{a}^{*\top}\mathbf{x} = \gamma$. Setting
\[
  t_\gamma \;:=\; \frac{\gamma - \frac{1}{2}\sum_{r=1}^d a^*_r}{\mathbf{a}^{*\top}\tilde{\mathbf{v}}},
  \qquad
  \epsilon_t \;:=\; \frac{(d - 1)M}{4Q\,\mathbf{a}^{*\top}\tilde{\mathbf{v}}} \;<\; \frac{dM}{4(2dM)^d}\cdot 2(2dM)^{d-1} \;=\; \frac{1}{4},
\]
on each slice $t$ lies in $[t_\gamma - \epsilon_t, t_\gamma + \epsilon_t]$ of width $2\epsilon_t < \frac{1}{2}$, so $\le 2$ coordinate splits on $x_1$ and $1$ final split on $x_2$ refute each leaf. For split-normal $M$-bounded $\mathrm{CG}$ rank (where every cut normal satisfies $\|\mathbf{a}\|_\infty \le M$): advancing from $\mathbf{a}^{*\top}\mathbf{x} \ge \gamma$ to $\ge \gamma + 1$ takes at most $4$ rounds: Round~1 (normal $+\mathbf{e}_1$) derives $x_1 \ge z_1 := \lceil t_\gamma + \frac{1}{2} - \epsilon_t \rceil$; if $z_1$ lies in the slice, setting $m_2 := \lfloor \frac{q_1 z_1 + m_0}{Q} \rfloor$, Round~2 (normal $+\mathbf{e}_2$) rounds $Q x_2 \ge q_1 z_1 + m_0 + \frac{1}{4}$ to $x_2 \ge m_2 + 1$; combining with $Q x_2 - q_1 x_1 \le m_0 + \frac{3}{4}$ and $Q(m_2 + 1) \ge q_1 z_1 + m_0 + 1$ yields $q_1 x_1 \ge q_1 z_1 + \frac{1}{4}$, so Round~3 (normal $+\mathbf{e}_1$) derives $x_1 \ge z_1 + 1$ (forcing $t > t_\gamma + \epsilon_t$ since $2\epsilon_t < \frac{1}{2} < 1$); and Round~4 (normal $+\mathbf{a}^*$) derives $\mathbf{a}^{*\top}\mathbf{x} \ge \gamma + 1$, refuting in $\le 4L_0 + 1 = O_d(K / M^{d-1})$ rounds.
\end{proof}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}[xshift=0cm]
    \node[font=\footnotesize\bfseries] at (3.25, 4.95) {(a) Unrestricted Binary Cut: $1$ Round};
    \draw[okgreen!75!black, thick, dashed] (0.30, 0.40) -- (2.865, 4.248);
    \draw[okgreen!75!black, thick, dashed] (0.205, 0.733) -- (2.517, 4.200);
    \draw[fill=okgreenfill, draw=okgreen, very thick]
      (0.443, 0.733) -- (2.533, 3.868) -- (2.533, 4.105) -- (0.443, 0.970) -- cycle;
    \foreach \x in {0,1,2,3,4,5,6}{
      \foreach \y in {0,1,2,3,4}{
        \fill[black!45] (\x*0.95 + 0.30, \y*0.95 + 0.40) circle (1.6pt);
      }
    }
    \node[okgreen!85!black, font=\scriptsize\bfseries, fill=white, inner sep=1.2pt, rounded corners=1pt] (stripLbl) at (0.95, 2.95) {$P_{\mathrm{int}}(2, K)$};
    \draw[-{Stealth[length=1.8mm]}, semithick, okgreen!85!black] (stripLbl.south east) -- (1.44, 2.34);

    \node[okgreen!85!black, font=\scriptsize, align=center, fill=white, draw=okgreen!70, thick, rounded corners=2pt, inner sep=3pt] (boxA) at (5.05, 2.20)
      {\textbf{1 binary slab}\\$Q x_2 - q_1 x_1 \in (m_0, m_0{+}1)$\\covers $100\%$ of strip};
    \draw[-{Stealth[length=2mm]}, thick, okgreen!80!black] (boxA.west) -- (1.82, 2.55);
  \end{scope}

  \draw[black!30, thick] (7.05, 0.2) -- (7.05, 5.15);

  \begin{scope}[xshift=7.45cm]
    \node[font=\footnotesize\bfseries] at (3.30, 4.95) {(b) $M$-Bounded Slabs: $> \frac{K}{2(2dM)^{d-1}}$ Steps};
    \draw[fill=opengreyfill, draw=black!80, very thick]
      (0.443, 0.733) -- (2.533, 3.868) -- (2.533, 4.105) -- (0.443, 0.970) -- cycle;

    \foreach \k in {0, 1, 2, 3}{
      \fill[failredfill, opacity=0.60]
        (0.20, \k*0.95 + 0.54) rectangle (3.45, \k*0.95 + 1.21);
      \fill[pattern=north east lines, pattern color=failred!75!black, opacity=0.75]
        (0.20, \k*0.95 + 0.54) rectangle (3.45, \k*0.95 + 1.21);
      \draw[failred!80!black, semithick] (0.20, \k*0.95 + 0.54) -- (3.45, \k*0.95 + 0.54);
      \draw[failred!80!black, semithick] (0.20, \k*0.95 + 1.21) -- (3.45, \k*0.95 + 1.21);
    }

    \foreach \x in {0,1,2,3,4,5,6}{
      \foreach \y in {0,1,2,3,4}{
        \fill[black!45] (\x*0.95 + 0.30, \y*0.95 + 0.40) circle (1.6pt);
      }
    }

    \node[failred!65!black, font=\scriptsize, align=center, fill=white, draw=failred!80, very thick, rounded corners=2pt, inner sep=3pt] (boxB) at (5.15, 2.35)
      {\textbf{Each $M$-bounded slab}\\kills length\\$\le \frac{1}{|\mathbf{a}^\top \tilde{\mathbf{v}}|} < 2(2dM)^{d-1}$\\(Eisenstein norm)};
    \draw[-{Stealth[length=2mm]}, thick, failred!80!black] (boxB.west) -- (2.15, 2.75);
  \end{scope}
\end{tikzpicture}%
}
\caption{Geometric mechanism of the $1$-versus-$2^{\Omega(L_{\mathrm{LP}}/d)}$ binary-versus-bounded-coefficient cliff on the full-dimensional integer Eisenstein polytope $P_{\mathrm{int}}(d, K)$ (Theorem~\ref{thm:eisenstein}(b), schematic at $d = 2$ illustrated on an integer-empty rational strip). (a)~Because the strip (light green) runs parallel to $(1, q_1/Q) \approx (1, \sqrt{2})$ with odd parity offset and avoids $\Z^2$, a single binary split normal $\mathbf{a}_{\mathrm{bin}} = (-q_1, Q)$ refutes $P_{\mathrm{int}}(2, K)$ in~$1$ round. (b)~By Eisenstein irreducibility of $X^d - 2$, every nonzero $M$-bounded integer normal $\mathbf{a} \in [-M, M]^d$ stays uniformly transverse to $\tilde{\mathbf{v}}$ ($|\mathbf{a}^\top \tilde{\mathbf{v}}| > \frac{1}{2(2dM)^{d-1}}$), so in the separation regime $K \ge (2dM)^{2d}$ every $M$-bounded integrality step (hatched rose slabs) in real-semantic $\mathrm{Res}(\mathrm{SoS})/\mathrm{Res}(\mathrm{CP})/\mathrm{SP}/\mathrm{SC}$ covers only an exponentially small fraction of the core segment.}
\label{fig:eisenstein-slabs}
\end{figure}

\begin{table}[htbp]
\centering
\caption{Key proof-complexity separations proved in Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein} (all Boolean CNF rows are unconditional; integer linear programming (ILP) rows hold on $P_{\mathrm{int}}(d, K)$).}
\label{tab:proof-map}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.45cm}>{\raggedright\arraybackslash}p{4.05cm}>{\raggedright\arraybackslash}p{4.55cm}>{\raggedright\arraybackslash}p{1.95cm}@{}}
\toprule
Systems Compared & Relation & Explicit Witness Formula / Polytope & Reference \\
\midrule
$3\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ vs.\ $\mathrm{Res}$, $\mathrm{PCR}/\F_q\,(q\text{ odd})$, $\mathrm{PCR}/\Q$, $\mathrm{SoS}$ & $O(n^2)$ vs.\ $2^{\Omega(n)}$ size ($\mathrm{Res},\mathrm{PCR}$) \& $\Omega(n)$ $\mathrm{SoS}$ deg & $3$-regular expander $\mathrm{Tseitin}_2(G, b)$ & Thm.~\ref{thm:rescp-tseitin}(a) \\
\addlinespace[2pt]
$\mathrm{NS}/\F$, $\mathrm{PCR}/\F$ ($\forall \F$, char $0$ \& $p$) vs.\ $\mathrm{CP}$, $\mathrm{SC}$, $\mathrm{SP}^*$ & $\perp_{\exp}$ ($2^{\Omega(n)}$ $\mathrm{CP}/\mathrm{SC}$; $2^{\Omega(\sqrt{n})}$ $\mathrm{SP}^*$) & $\mathrm{Flow}_0(G, s)\circ\mathrm{IND}_m$ vs.\ $G\text{-}\mathrm{FPHP}^{n+1}_n$ & Thm.~\ref{thm:flow-lifting}(b,c) \\
\addlinespace[2pt]
$\mathrm{CP}^*$, $\mathrm{NS}/\F$, $\mathrm{PCR}/\F$, $\mathrm{SoS}$ vs.\ $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ & $O(n)$ lines ($O(n\log n)$ $\mathrm{PCR}$ mon.) vs.\ $\Omega(\min(\operatorname{char}(\F){-}1,\,$ $\sqrt{n}))$ width & $H\text{-}\mathrm{WPHP}^{2n}_n{\circ}G_{10}$ ($\mathrm{CP}^*$); $\mathrm{Flow}_0{\circ}\mathrm{MAJ}_3$ (alg.) & Thm.~\ref{thm:hall-width}(b) \\
\addlinespace[2pt]
$(4p+5)\text{-}\mathrm{Res}(\mathrm{lin}_{\F_p})$ vs.\ $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F_q})$, $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ & $O_p(n)$ lines vs.\ $\Omega(\min(q{-}1,\sqrt{n}))$ width & $\mathrm{Tseitin}_p^{\mathrm{bool}}(\vec{G}, s)\circ G^{(p)}$ ($q \neq p$) & Thm.~\ref{thm:hall-width}(b) \\
\addlinespace[2pt]
Binary $\mathrm{CG}/\mathrm{CP}/\mathrm{SC}/\mathrm{SP}$ vs.\ $M$-bounded $\mathrm{Res}(\mathrm{SoS})/\mathrm{Cross}_k$ & $1$ vs.\ $2^{\Omega(L_{\mathrm{LP}}/d)}$ (fixed $k$, $K \ge (2dM)^{2d}$) & Full-dimensional integer $P_{\mathrm{int}}(d, K)$ ($\forall d \ge 2$) & Thm.~\ref{thm:eisenstein}(b) \\
\addlinespace[2pt]
$M$-bounded $\mathrm{SP}$ depth vs.\ split-normal $\mathrm{CG}/\mathrm{SC}$ rank & $O_d(\log K)$ vs.\ $\Theta_d(K/M^{d-1})$ & Full-dimensional integer $P_{\mathrm{int}}(d, K)$ & Thm.~\ref{thm:eisenstein}(b) \\
\bottomrule
\end{tabular}
\end{table}

\section{Tree-Like Real Linear Resolution, Disjunctive Cutting Planes, and Binary-Fiber Strips}\label{sec:exp-proof}

This section extends Sections~\ref{sec:geom-alg}--\ref{sec:eisenstein} along four directions: (i) unconditional sub-exponential tree-like size bounds on constant-width Boolean CNFs ($F \circ \mathrm{MAJ}_3$) and exponential bounds on $\operatorname{poly}(N)$-size block-width-$w_0$ formulas ($F \circ G_A^{\mathrm{bal}}$) for arbitrary-real semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ with zero line-pool cap; (ii) exact universal equivalence between Boolean-gadget hyperplane avoidance and essential hyperplane covers~\cite{LR05,YY24,SX25} across all arities $\ell \ge 1$, together with an exact linear $\Omega(D/r)$ width bound for variable-nondegenerate real semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ via~\cite{SX26}; (iii) disjunctive tree-like $w\text{-}\mathrm{Res}(\mathrm{CP})$ size--width--$\mathrm{TRUE}$-depth trade-offs (with an inlined self-contained clipped Hahn--Banach--Hoeffding lemma), matching $(n+1)$-leaf sharpness, generalized disjunctive Kraft--Rectangle bounds, and $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$ lower bounds; and (iv) a self-contained unit-denominator telescoping dual for classical bisubmodular greedy optimality~\cite{Bou87,CK88,BC95,Fuj05}, the $2$-variable Fibonacci unary-vs.-binary strip $P_{\mathrm{Fib}}(k)$, and the binary-fiber Boolean-vs.-integral barrier on $P_{\mathrm{bin}}(d, L)$.

\subsection{Tree-like arbitrary-real semantic \texorpdfstring{$w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$}{w-Res(lin\_R)} lower bounds}\label{subsec:treelike-real}

Itsykson and Sokolov~\cite{IS20} pioneered Prover--Delayer tree-like bounds for Resolution over parities ($\mathrm{Res}(\oplus)$), while Part and Tzameret~\cite{PT21}, Yehuda and Yehudayoff~\cite{YY24}, and Sauermann and Xu~\cite{SX25} connected essential hyperplane covers $f_{\mathrm{ess}}(n)$ to $2^{\Omega(n^{2/3}/(\log n)^{2/3})}$ tree-like syntactic $\mathrm{Res}(\mathrm{lin}_{\Q})$ bounds on wide linear-equation tautologies $\bigvee_j (g_j = 0)$ (see also Dantchev, Galesi, Ghani, and Martin~\cite{DGGM22} for grid-Tseitin $\mathrm{SP}$ depth, and de Rezende, Engstr\"om, Ghannane, and Risse~\cite{dREGR26} for average-case tree-like semantic lower bounds with a finite line pool $\le \exp(s(n))$). Here we prove unconditional worst-case lower bounds on \emph{constant-width $3$-bit Boolean CNFs} ($F \circ \mathrm{MAJ}_3$) and $\operatorname{poly}(N)$-size formulas ($F \circ G_A^{\mathrm{bal}}$) for \emph{arbitrary-real binary semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ with zero coefficient or line-pool cap}.

Let $F$ be an unsatisfiable $w_0$-CNF on $N$ variables admitting an Atserias--Dalmau~\cite{AD08} $D$-extendable family $\mathcal{H}$ ($W_{\mathrm{Res}}(F) > D \ge 3 w_0 + 1$, so any $\le 3$ clauses of $F$ are jointly satisfiable). Call a Boolean gadget $G : \{0, 1\}^\ell \to \{0, 1\}$ \emph{$\R$-active-pair-spanning} if for each $z \in \{0, 1\}$, $G^{-1}(z)$ contains $\ell$ pairs $\{\mathbf{u}_{z, a}, \mathbf{v}_{z, a}\}$ whose differences $\mathbf{d}_{z, a} := \mathbf{v}_{z, a} - \mathbf{u}_{z, a}$ span $\R^\ell$ (for example, $3$-bit $\mathrm{MAJ}_3$ has $\{\mathbf{0}, \mathbf{e}_a\} \subset \mathrm{MAJ}_3^{-1}(0)$ and $\{\mathbf{1}, \mathbf{1} - \mathbf{e}_a\} \subset \mathrm{MAJ}_3^{-1}(1)$). Over an arbitrary field $\F$ and a $K$-element subset $A \subseteq \F$ containing $\{0, 1\}$ ($K \ge 2$), define the $3$-coordinate balanced gadget $G_A^{\mathrm{bal}}(y_1, y_2, y_3) := \mathbf{1}[|\{a \in \{1, 2, 3\} : y_a \neq 0\}| \ge 2]$. Its lifted formula $F \circ G_A^{\mathrm{bal}}$ has $3N$ domain axioms $\bigvee_{\alpha \in A}(y_a^{(u)} = \alpha)$ (width $K$, touching $1$ block) plus $\le 3^{w_0}|F|$ clause axioms of block-arity $\le w_0$ and width $\le 2 w_0(K - 1)$, with total representation size $O(3^{w_0} w_0 K |F| + NK) = \operatorname{poly}(N)$.

A \emph{tree-like width-$w$ binary sound semantic $\mathrm{Res}(\mathrm{lin}_{\F})$ refutation} $\Pi$ of $F \circ G$ is a binary tree ending in $\bot$ with $\Lambda$ axiom leaves whose every internal (derived) line is a disjunction $C = \bigvee_{a=1}^q (L_a(\mathbf{x}) = b_a)$ ($q \le w$, arbitrary-coefficient affine equations over $\F$, with \emph{zero} bit-length or total-line-pool cap; cf.~\cite{dREGR26}) semantically implied by its two children. An \emph{$r$-round adaptive $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ decision tree} solving $\mathrm{Search}(F \circ G)$ makes at most $r$ adaptive $\mathrm{TRUE}/\mathrm{FALSE}$ queries to width-$\le w$ disjunctions $C^{(t)}$ and outputs at each leaf $\le a_0$ input axioms, at least one of which is falsified by $\mathbf{x}$. For a finite set $\mathcal{E}$ of affine equations and $Q \subseteq [N]$, set $e_{\mathcal{E}}(Q) := |\{L \in \mathcal{E} : \supp^{\mathrm{blk}}(L) \subseteq Q\}|$ and $\Phi_{\mathcal{E}}(Q) := |Q| - s\cdot e_{\mathcal{E}}(Q)$.

\begin{lemma}[Jordan centroid reduction and hyperplane avoidance]\label{lem:jordan-avoid}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Jordan centroid reduction (classical tree balancing, cf.~\cite{IS20,PT21}):} Every tree-like width-$w$ binary sound semantic refutation $\Pi$ of $F \circ G$ with $\Lambda \ge 4$ leaves induces an $r$-round adaptive width-$w$ decision tree with $r := \lfloor \log_{3/2}(\frac{3}{8}\Lambda) \rfloor$ querying only internal nodes of $\Pi$ (having $\ge 2$ leaves) whose leaves each output at most $a_0 = 3$ input axioms of $F \circ G$ (at least one of which is falsified by every assignment reaching that leaf).
  \item \emph{Hyperplane avoidance on $U$:} Let $U$ be a finite block set with target bits $\tilde{z}_u \in \{0, 1\}$, and let $\mathcal{E}_{\mathrm{rem}}$ be a set of $q \le q_{\max}$ ($q_{\max} \ge 1$) affine linear equations over $\F$ on $U$ obeying $|B_U(S)| := |\bigcup_{L \in S} \supp_U^{\mathrm{blk}}(L)| > s|S|$ for every nonempty $S \subseteq \mathcal{E}_{\mathrm{rem}}$. Then there exists $\mathbf{y}^* \in \prod_{u \in U} G^{-1}(\tilde{z}_u)$ simultaneously falsifying every $L \in \mathcal{E}_{\mathrm{rem}}$ in both regimes:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item $\F = \R$, $G : \{0, 1\}^\ell \to \{0, 1\}$ $\R$-active-pair-spanning, and $s := \lceil 2\ell C_0\sqrt{q_{\max}}\log_2(q_{\max} + 2) \rceil$, where $C_0 := \lceil 10\,c_{\mathrm{SX}}^{-3/2}\log_2(4 c_{\mathrm{SX}}^{-3/2})\rceil \ge 20$ and $c_{\mathrm{SX}} \in (0, 1]$ is the absolute constant in Sauermann--Xu~\cite[Theorem~1.2]{SX25} ($f_{\mathrm{ess}}(n) \ge c_{\mathrm{SX}} n^{2/3}/(\log_2 n)^{2/3}$ for $n \ge 2$);
    \item arbitrary field $\F$, $G = G_A^{\mathrm{bal}}$ with $|A| = K > q_{\max}$, and $s := 1$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Maintain a subtree $T$ of $\Pi$ whose root line is falsified by $\mathbf{x}$, tracking its remaining axiom leaf count $\lambda(T)$. While $\lambda(T) \ge 4$, walk down from the root of $T$ always choosing the child with larger remaining leaf count until reaching a node $u^*$ with $\lambda(u^*) \ge \frac{1}{3}\lambda(T)$ whose two children each have $< \frac{1}{3}\lambda(T)$ remaining leaves; then $\frac{1}{3}\lambda(T) \le \lambda(u^*) \le \frac{2}{3}\lambda(T)$ and $\lambda(u^*) \ge 2$ (so $u^*$ is internal). Query $C(u^*)$: if $\mathrm{FALSE}$, recurse on the subtree rooted at $u^*$ ($\le \frac{2}{3}\lambda(T)$ remaining leaves); if $\mathrm{TRUE}$, contract $u^*$ to a satisfied hypothesis, reducing the remaining axiom leaf count to $\lambda(T) - \lambda(u^*) \le \frac{2}{3}\lambda(T)$. When $\lambda(T) \le 3$, stop and output those $\le 3$ axioms (by soundness, at least one is falsified by $\mathbf{x}$). Since each query maps $\lambda \mapsto \lfloor \frac{2}{3}\lambda \rfloor$, induction on $r \ge 0$ shows $r$ rounds suffice whenever $\Lambda < 4(\frac{3}{2})^r = \frac{8}{3}(\frac{3}{2})^{r+1}$ (base $r = 0$: $\Lambda < 4 \iff \Lambda \le 3$; inductive step: $\Lambda < 4(\frac{3}{2})^r \implies \lfloor \frac{2}{3}\Lambda \rfloor \le \frac{2}{3}\Lambda < 4(\frac{3}{2})^{r-1}$). For any $\Lambda \ge 4$, setting $r := \lfloor \log_{3/2}(\frac{3}{8}\Lambda) \rfloor \ge 1$ satisfies $\log_{3/2}(\frac{3}{8}\Lambda) < r + 1$, i.e.\ $\Lambda < \frac{8}{3}(\frac{3}{2})^{r+1} = 4(\frac{3}{2})^r$; conversely, if no $r$-round tree exists, then $\Lambda \ge 4(\frac{3}{2})^r > \frac{8}{3}(\frac{3}{2})^r$.

(b) For $\F = \R$ and $G : \{0, 1\}^\ell \to \{0, 1\}$: draw $a_u \sim \mathrm{Unif}[\ell]$ independently per block $u \in U$, set $\mathbf{y}(\boldsymbol{\tau})^{(u)} := \mathbf{u}_{\tilde{z}_u, a_u} + \tau_u \mathbf{d}_{\tilde{z}_u, a_u}$ ($\boldsymbol{\tau} \in \{0, 1\}^U$), and define the induced affine form $\tilde{L}(\boldsymbol{\tau}) := L(\mathbf{y}(\boldsymbol{\tau})) - b_L$ for each $L \in \mathcal{E}_{\mathrm{rem}}$. For any nonempty $S \subseteq \mathcal{E}_{\mathrm{rem}}$ ($t := |S|$), each $u \in B_U(S)$ contributes $\ge 1$ to $X_S := |\bigcup_{L \in S}\supp(\tilde{L})|$ with probability $\ge 1/\ell$, so $\mathbb{E}[X_S] \ge st/\ell$ and Chernoff gives $\Pr[X_S \le st/(2\ell)] \le e^{-st/(8\ell)}$. Since $s \ge 8\ell\ln(2q_{\max})$, $\sum_{t=1}^q \binom{q}{t} e^{-st/(8\ell)} < e^{1/2} - 1 < 1$, yielding a deterministic choice $\{a_u\}$ with $|\bigcup_{L \in S}\supp(\tilde{L})| > \frac{s}{2\ell}|S|$ for all nonempty $S \subseteq \mathcal{E}_{\mathrm{rem}}$ (in particular every $\tilde{L}$ has $|\supp(\tilde{L})| > T := C_0\sqrt{q_{\max}}\log_2(q_{\max} + 2) \ge 20$, hence is non-constant). If $\{\tilde{L} = 0\}$ covered $\{0, 1\}^U$, an inclusion-minimal subcover $S^*$ ($q^* := |S^*| \le q_{\max}$) on $A^* := \bigcup_{S^*}\supp(\tilde{L})$ ($n^* := |A^*| > T q^*$) would be an essential hyperplane cover of $\{0, 1\}^{A^*}$; Sauermann--Xu~\cite[Theorem~1.2]{SX25} gives $q^* > c_{\mathrm{SX}}(T q^*)^{2/3}/(\log_2(T q^*))^{2/3}$. Raising both sides to the $3/2$ power gives $c_{\mathrm{SX}}^{3/2} T/\sqrt{q^*} < \log_2(T q^*)$, hence $c_{\mathrm{SX}}^{3/2} C_0 \log_2(q_{\max} + 2) \le c_{\mathrm{SX}}^{3/2} T/\sqrt{q_{\max}} < \log_2(T q_{\max}) \le (\log_2 C_0 + 3)\log_2(q_{\max} + 2)$, contradicting the choice $C_0 := \lceil 10\,c_{\mathrm{SX}}^{-3/2}\log_2(4 c_{\mathrm{SX}}^{-3/2})\rceil$.

For $G_A^{\mathrm{bal}}$ ($s = 1$, $K > q_{\max}$): Hall's theorem gives an injective matching $L \mapsto u(L) \in \supp_U^{\mathrm{blk}}(L)$; choosing a coordinate $a_L \in \{1, 2, 3\}$ with nonzero coefficient in $L$, fixing the other two coordinates of $u(L)$ to $\tilde{z}_{u(L)}$, and sampling $t_L \sim \mathrm{Unif}(A)$ independently makes each $L$ vanish with probability $\le 1/K$, so the union bound gives $\Pr[\exists L : L(\mathbf{y}) = b_L] \le q_{\max}/K < 1$.
\end{proof}

\begin{theorem}[Tree-like arbitrary-real semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ lower bounds]\label{thm:treelike-real}
Let $F$ be an unsatisfiable $w_0$-CNF on $N$ variables admitting an Atserias--Dalmau $D$-extendable family $\mathcal{H}$ ($W_{\mathrm{Res}}(F) > D \ge 3 w_0 + 1$), and let $w \ge 1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Constant-width $3$-bit Boolean CNF $F \circ \mathrm{MAJ}_3$:} Setting $C_1 := 2C_0 + 1$ (with $C_0$ from Lemma~\ref{lem:jordan-avoid}(b)), for any $\R$-active-pair-spanning Boolean gadget $G : \{0, 1\}^\ell \to \{0, 1\}$ (e.g.\ $\mathrm{MAJ}_3$, $\ell = 3$), every $r$-round adaptive $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ decision tree (with $a_0 = 1$ axiom per leaf) solving $\mathrm{Search}(F \circ G)$ obeys $r w > \bigl(\frac{D - w_0}{C_1\ell\log_2(D + 2)}\bigr)^{2/3}$, and every tree-like width-$w$ binary sound semantic $\mathrm{Res}(\mathrm{lin}_{\R})$ refutation (arbitrary real coefficients, zero total-equation cap) requires leaf count
  \[
    \Lambda \;>\; \frac{8}{3}\left(\frac{3}{2}\right)^{\!\frac{1}{w}\left(\frac{D - 3w_0}{C_1\ell\log_2(D + 2)}\right)^{\!2/3}} \;=\; 2^{\,\Omega\!\left(\frac{((D - 3w_0)/\ell)^{2/3}}{w(\log D)^{2/3}}\right)}.
  \]
  \item \emph{$\operatorname{poly}(N)$-size block-width-$w_0$ formula $F \circ G_A^{\mathrm{bal}}$ over any large field:} For any field $\F$ and $K$-element $A \subseteq \F$ containing $\{0, 1\}$ ($K \ge 2$), every $r$-round adaptive $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ decision tree (with $a_0 = 1$ axiom per leaf) requires $r w > \min(D - w_0, K - 1)$, and every tree-like binary semantic refutation with derived line width $\le w$ requires $\Lambda > \frac{8}{3}(\frac{3}{2})^{\min(D - 3w_0, K - 1)/w}$. Whenever $|\F| > D - 3w_0$, setting $K := D - 3w_0 + 1$ gives $\Lambda > \frac{8}{3}(\frac{3}{2})^{(D - 3w_0)/w} = 2^{\Omega(D/w)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
We show no $r$-round adaptive $w\text{-}\mathrm{Res}(\mathrm{lin}_{\F})$ decision tree outputting $\le a_0 \in \{1, 3\}$ axioms per leaf exists whenever $r \ge 1$ obeys $q_{\max} := rw$ and $rsw + a_0 w_0 \le D$ ($s$ from Lemma~\ref{lem:jordan-avoid}(b); $r = 0$ is impossible since $D > a_0 w_0$). Maintain across rounds $t = 0, \dots, r$ a tuple $(P_t, \alpha_t, \mathbf{y}_t|_{P_t}, \mathcal{E}_t)$ with $\Psi_t := |P_t| - s\cdot e_{\mathcal{E}_t}(P_t)$ and $r_A(t) + r_B(t) = t$ satisfying: (i) $\Phi_{\mathcal{E}_t}(Q) > \Phi_{\mathcal{E}_t}(P_t)$ for all $Q \supsetneq P_t$; (ii) $|\mathcal{E}_t| \le r_A(t)w$ and $\Psi_t \le r_B(t)sw$ (forcing $|P_t| \le tsw$); (iii) $\alpha_t \in \mathcal{H}$ on $P_t$, $\mathbf{y}_t|_{P_t} \in \prod_{P_t} G^{-1}(\alpha_t(u))$ falsifies all equations of $\mathcal{E}_t$ captured in $P_t$, every prior $\mathrm{TRUE}$ query has a witness equation supported in $P_t$ satisfied by $\mathbf{y}_t|_{P_t}$, and every prior $\mathrm{FALSE}$ query lies in $\mathcal{E}_t$.

At round $t$ (query $C^{(t)}$, $|C^{(t)}| \le w$), put $\mathcal{E}' := \mathcal{E}_{t-1} \cup C^{(t)}$, let $P_t^{\mathrm{init}}$ be an inclusion-maximal minimizer of $\Phi_{\mathcal{E}'}$ over $Q \supseteq P_{t-1}$, and let $P_t^{\mathrm{B}}$ be an inclusion-maximal minimizer of $\Phi_{\mathcal{E}_{t-1}}$ over $Q \supseteq P_t^{\mathrm{init}}$. Then $\Phi_{\mathcal{E}_{t-1}}(P_t^{\mathrm{B}}) \le \Phi_{\mathcal{E}_{t-1}}(P_t^{\mathrm{init}}) \le \Phi_{\mathcal{E}'}(P_t^{\mathrm{init}}) + sw \le \Psi_{t-1} + sw$, giving $|P_t^{\mathrm{B}}| \le tsw \le D$. Extend $\alpha_{t-1}$ to $\alpha_t^{\mathrm{B}} \in \mathcal{H}$ on $P_t^{\mathrm{B}}$ and set $\alpha_t^{\mathrm{init}} := \alpha_t^{\mathrm{B}}|_{P_t^{\mathrm{init}}}$.
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item \emph{Case A:} If there exists an extension $\mathbf{y}|_{P_t^{\mathrm{init}}}$ of $\mathbf{y}_{t-1}|_{P_{t-1}}$ falsifying all captured equations of $\mathcal{E}'$, answer $\mathrm{FALSE}$ and set $(P_t, \alpha_t, \mathbf{y}_t, \mathcal{E}_t) := (P_t^{\mathrm{init}}, \alpha_t^{\mathrm{init}}, \mathbf{y}|_{P_t^{\mathrm{init}}}, \mathcal{E}')$ ($r_A$ increments, $\Psi_t \le \Psi_{t-1}$).
  \item \emph{Case B:} Otherwise, complete $\alpha_t^{\mathrm{B}}$ arbitrarily to $\tilde{z}$ and apply Lemma~\ref{lem:jordan-avoid}(b) to $(\mathcal{E}_{t-1})_{\mathrm{rem}}$ on $[N] \setminus P_{t-1}$ to get $\mathbf{y}^*$ extending $\mathbf{y}_{t-1}|_{P_{t-1}}$ and falsifying all of $\mathcal{E}_{t-1}$; by Case B, $\mathbf{y}^*|_{P_t^{\mathrm{init}}}$ must satisfy some $L^* \in C^{(t)}$ supported in $P_t^{\mathrm{init}} \subseteq P_t^{\mathrm{B}}$. Answer $\mathrm{TRUE}$ and set $(P_t, \alpha_t, \mathbf{y}_t, \mathcal{E}_t) := (P_t^{\mathrm{B}}, \alpha_t^{\mathrm{B}}, \mathbf{y}^*|_{P_t^{\mathrm{B}}}, \mathcal{E}_{t-1})$ ($r_B$ increments).
\end{itemize}
At the leaf (outputting $\le a_0$ axioms on $P_{\mathrm{ax}}$, $|P_r \cup P_{\mathrm{ax}}| \le rsw + a_0 w_0 \le D$), extend $\alpha_r$ to $\alpha_{\mathrm{leaf}} \in \mathcal{H}$ on $P_r \cup P_{\mathrm{ax}}$ and invoke Lemma~\ref{lem:jordan-avoid}(b) on $(\mathcal{E}_r)_{\mathrm{rem}}$ to get a full witness $\mathbf{y}^*$ agreeing with all $r$ answers and satisfying all $\le a_0$ output axioms, a contradiction. Combining with Lemma~\ref{lem:jordan-avoid}(a) yields both parts.
\end{proof}

\subsection{Universal Boolean-gadget \texorpdfstring{$f_{\mathrm{ess}}(n)$}{f\_ess(n)} equivalence and linear nondegenerate real \texorpdfstring{$w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$}{w-Res(lin\_R)}}\label{subsec:sx25-sx26}

Let $f_{\mathrm{ess}}(n)$ denote the minimum size of an essential hyperplane cover of $\{0, 1\}^n$ in $\R^n$~\cite{LR05,YY24,SX25}. For any Boolean gadget $G : \{0, 1\}^\ell \to \{0, 1\}$ ($\ell \ge 1$) and $w \ge 1$, let $s_G(w)$ be the infimum of reals $s \ge 0$ such that every collection $\mathcal{L}$ of $q \le w$ real affine hyperplanes on a finite block set $U$ satisfying $|B_U(S)| > s|S|$ for all nonempty $S \subseteq \mathcal{L}$ is simultaneously avoided by some $\mathbf{y}^* \in \prod_{u \in U} G^{-1}(\tilde{z}_u)$ for every $\tilde{z} \in \{0, 1\}^U$. Call $G : \{0, 1\}^\ell \to \{0, 1\}$ \emph{coordinate-flip-complete} if for every $z \in \{0, 1\}$ and $j \in [\ell]$, $G^{-1}(z)$ contains an axis-aligned edge $\{\mathbf{u}_{z, j}, \mathbf{u}_{z, j} \oplus \mathbf{e}_j\}$ (such as $\mathrm{MAJ}_3$ or any odd majority). Call a derived clause $C = \bigvee_{a=1}^q (L_a = b_a)$ in semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ \emph{variable-nondegenerate} if for every $\mathbf{y} \in \{0, 1\}^{\ell N}$ satisfying $C$ and every variable $(u, j) \in V(C) := \bigcup_a \supp_{\mathrm{var}}(L_a)$, some $L_a \in C$ satisfied by $\mathbf{y}$ contains $(u, j)$ in its variable support (in particular, every skew clause---where all equations share one variable support---is variable-nondegenerate).

\begin{theorem}[Universal Boolean-gadget equivalence with $f_{\mathrm{ess}}(n)$ and exact linear nondegenerate real width]\label{thm:sx25-sx26}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Universal Boolean-gadget barrier across all arities $\ell \ge 1$:} For every Boolean gadget $G : \{0, 1\}^\ell \to \{0, 1\}$ having at least one fiber $G^{-1}(z)$ of size $\ge 2$, and every $n \ge 1$ with $w := f_{\mathrm{ess}}(n)$,
  \[
    w \cdot s_G(w) \;\ge\; n,
  \]
  and for every probability distribution $\mu$ on $G^{-1}(z)$, some non-constant coordinate hyperplane $y_{a^*} = b$ satisfies $\Pr_{\mathbf{y} \sim \mu}[y_{a^*} = b] \ge \frac{1}{2}$. Thus beating $s_G(w) = O(\sqrt{w}\log w)$ via Hall-expanded hyperplane avoidance on any Boolean gadget requires beating~\cite{SX25} on $f_{\mathrm{ess}}(n)$ itself.
  \item \emph{Exact linear width for variable-nondegenerate semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$:} Let $F$ be an unsatisfiable $w_0$-CNF with an Atserias--Dalmau $D$-extendable family $\mathcal{H}$ ($D \ge r w_0 + 1$, $r \ge 2$), and let $G : \{0, 1\}^\ell \to \{0, 1\}$ be coordinate-flip-complete (e.g.\ $\mathrm{MAJ}_3$). Every $r$-premise sound variable-nondegenerate semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ refutation $\Pi$ of $F \circ G$ (arbitrary DAG size and coefficients) requires
  \[
    \max_{C \in \Pi} |C| \;>\; \frac{D - r w_0}{2(r + 1)}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Pick distinct $\mathbf{u}, \mathbf{v} \in G^{-1}(z)$ differing at $a^* \in [\ell]$; then $\pi_{a^*} : G^{-1}(z) \to \{0, 1\}$ is surjective (and $\max_{b \in \{0, 1\}} \Pr_\mu[y_{a^*} = b] \ge \frac{1}{2}$ immediately). Let $\mathcal{F}$ be an essential hyperplane cover of $\{0, 1\}^n$ of size $w = f_{\mathrm{ess}}(n)$, fix $\varepsilon \in (0, n/w)$, set $s := n/w - \varepsilon$, and let $P \subseteq [n]$ be an inclusion-maximal minimizer of $\Phi_{\mathcal{F}}(Q) = |Q| - s e_{\mathcal{F}}(Q)$. Since $|P| \le s w < n$, $U := [n] \setminus P \neq \emptyset$ and $\mathcal{F}_{\mathrm{rem}} := \mathcal{F} \setminus \mathcal{F}_P \neq \emptyset$. By minimality of $\mathcal{F}$, pick $\mathbf{v}^* \in \{0, 1\}^n$ falsifying every $H \in \mathcal{F}_P$; restricting $\mathcal{F}_{\mathrm{rem}}$ to $\mathbf{v}^*|_P$ and pulling back via $t_u := y_{u, a^*}$ yields a family $\mathcal{H}_{\mathrm{pull}}$ of $\le w$ hyperplanes on $U$ blocks satisfying $|B_U(S)| > s|S|$ for all nonempty $S \subseteq \mathcal{H}_{\mathrm{pull}}$ (by strict inclusion-maximality of $P$) yet covering all of $\prod_{u \in U} G^{-1}(z)$. Hence $s_G(w) \ge n/w - \varepsilon$; letting $\varepsilon \to 0^+$ proves $w\cdot s_G(w) \ge n$.

(b) Assume for contradiction $\max_{C \in \Pi}|C| \le w := \lfloor \frac{D - r w_0}{2(r + 1)} \rfloor$ ($w = 0$ is immediate from $r w_0 < D$). Set $s := 2$, $\Phi_{\mathcal{L}}(Q) := |Q| - 2 e_{\mathcal{L}}(Q)$, and run the top-down equation-capture adversary of Theorem~\ref{thm:hall-width}(a) with $|P| \le 2w$ and $|P_{\mathrm{tmp}}| \le 2(r + 1)w + r w_0 \le D$. When $C^{\mathrm{rem}} \neq \emptyset$ ($q := |C^{\mathrm{rem}}| \le w$), setting $U := [N] \setminus P$, $A := B_U(C^{\mathrm{rem}})$ obeys $|A| > 2q$. For each $u \in A$, choose one coordinate $j_u \in [\ell]$ with $(u, j_u) \in V(C^{\mathrm{rem}})$ and an axis-aligned edge $\{\mathbf{u}_u, \mathbf{u}_u \oplus \mathbf{e}_{j_u}\} \subseteq G^{-1}(\tilde{z}_u)$, setting $\mathbf{d}_u := (\mathbf{u}_u \oplus \mathbf{e}_{j_u}) - \mathbf{u}_u$ and $\mathbf{y}(\boldsymbol{\tau})^{(u)} := \mathbf{u}_u + \tau_u \mathbf{d}_u$ for $\boldsymbol{\tau} \in \{0, 1\}^A$. Each induced hyperplane $\widetilde{L}(\boldsymbol{\tau}) = L(\mathbf{y}(\boldsymbol{\tau})) - b_L = 0$ obeys $\tau_u \in \supp(\widetilde{L}) \iff (u, j_u) \in \supp_{\mathrm{var}}(L)$ (note that if any $\widetilde{L} \equiv 0$ identically, it vanishes everywhere, but because every $(u, j_u) \in V(C^{\mathrm{rem}})$ has $\tau_u$ appearing in $\widetilde{L}$ for each $L$ containing $(u, j_u)$, variable-nondegeneracy on every $\boldsymbol{\tau} \in \{0, 1\}^A$ ensures some non-constant $\widetilde{L} \in \mathcal{E}$ vanishes at $\boldsymbol{\tau}$ and depends on $\tau_u$). If $\{\widetilde{L} = 0 : L \in C^{\mathrm{rem}}\}$ covered $\{0, 1\}^A$, filtering to non-constant hyperplanes $\mathcal{E}$ ($|\mathcal{E}| \le q$) would yield a nondegenerate hyperplane cover of $\{0, 1\}^A$ (by variable-nondegeneracy of $C$ applied to $(u, j_u)$ and the fact that $\mathbf{y}(\boldsymbol{\tau})$ falsifies $C \setminus C^{\mathrm{rem}}$), contradicting Sauermann--Xu~\cite[Theorem~1.1]{SX26} ($|\mathcal{E}| \ge |A|/2 > q$). Thus some $\mathbf{y}(\boldsymbol{\tau}^*)$ falsifies $C$, restoring the invariant on a derived premise $C'$ by submodular potential shrinkage and contradicting finiteness of $\Pi$.
\end{proof}

\subsection{Disjunctive tree-like \texorpdfstring{$w\text{-}\mathrm{Res}(\mathrm{CP})$}{w-Res(CP)} trade-offs and \texorpdfstring{$k$}{k}-sparse \texorpdfstring{$\mathrm{Cross}_r$}{Cross\_r}-SP}\label{subsec:disj-wrescp}

Tree-like lower bounds for Resolution over Cutting Planes ($R(\mathrm{CP})$, written $\mathrm{Res}(\mathrm{CP})$ below) were initiated by Kraj\'i\v{c}ek~\cite{Kra98} (with coefficient-size dependence) and extended to unbounded coefficients via real communication complexity by Kojevnikov~\cite{Koj07} (cf.~\cite{HK06,DT20,FGI+21}); in polyhedral geometry, convex-cover lower bounds for the cropped hypercube $Q_{n, 1/2} := \{\mathbf{x} \in [0, 1]^n : \sum_{i \in I}(1 - x_i) + \sum_{i \notin I} x_i \ge \tfrac{1}{2}\;\forall I \subseteq [n]\}$ were analyzed in~\cite{DDM23}. Here we establish a direct geometric size--width--$\mathrm{TRUE}$-depth trade-off on biased $W_p(c)$-protected polytopes, exact $(n+1)$-leaf sharpness at $w = 2$, a disjunctive Kraft--Rectangle trade-off on a $2$-facet polytope $P_{2,3}(L)$, and an exponential lower bound for unbounded-coefficient $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$ on $P_{\mathrm{odd}}(N)$.

For $p \in (0, 1)$ and $1 \le c \le n - 1$, let $W_p(c) \subset [0, 1]^n$ denote the set of all vectors with at most $c$ coordinates in $\{0, 1\}$ and all remaining coordinates equal to $p$ (for instance, $W_{1/2}(n - 1) \subset Q_{n, 1/2}$). To keep this paper completely self-contained, we first record the short clipped Hahn--Banach--Hoeffding convex-cover bound (cf.\ companion expanded edition~\cite{Goel2026P4aExpanded}).

\begin{lemma}[Biased clipped Hahn--Banach--Hoeffding convex-cover bound, cf.~\cite{Goel2026P4aExpanded}]\label{lem:hbh-cover}
For every $p \in (0, 1)$, $1 \le c \le n - 1$, integer-empty polytope $P \subset [0, 1]^n$ containing $W_p(c)$, and convex set $C \subseteq \R^n$ disjoint from $P$,
\[
  \Pr_{\mathbf{v} \sim \mathrm{Bern}(p)^{\otimes n}}[\mathbf{v} \in C] \;\le\; \exp\!\left(-\frac{2\min(p, 1 - p)^2\, c^2}{n}\right).
\]
Consequently, any collection $\{C_1, \dots, C_m\}$ of convex sets covering $\{0, 1\}^n$ with $C_\ell \cap P = \emptyset$ has size $m \ge \exp\!\bigl(2\min(p, 1 - p)^2 c^2 / n\bigr)$.
\end{lemma}

\begin{proof}
Set $V := C \cap \{0, 1\}^n$ (if $V = \emptyset$, the claim is trivial). Since $\operatorname{conv}(V) \subseteq C$ and $\operatorname{conv}(W_p(c)) \subseteq P$ are disjoint compact convex sets, the strict separating hyperplane theorem gives $\mathbf{a} \in \R^n \setminus \{\mathbf{0}\}$ and $\theta \in \R$ with $\mathbf{a}^\top(\mathbf{v} - p\mathbf{1}) \ge \theta$ ($\forall \mathbf{v} \in V$) and $\mathbf{a}^\top(\mathbf{w} - p\mathbf{1}) < \theta$ ($\forall \mathbf{w} \in W_p(c)$). Put $a_i^\pm := \max(\pm a_i, 0)$ and $M_i := \max_{w_i \in \{0, 1\}} a_i(w_i - p) = a_i^+(1 - p) + a_i^- p \ge 0$ (so $|a_i| \le M_i / \min(p, 1 - p)$), and sort $M_{\pi(1)} \ge \dots \ge M_{\pi(n)} \ge 0$. Evaluating on $W_p(c)$ gives $\theta > \sum_{i=1}^c M_{\pi(i)}$. For $\mathbf{v} \sim \mathrm{Bern}(p)^{\otimes n}$, set $X_i := a_{\pi(i)}(v_{\pi(i)} - p)$ (independent, zero-mean, $M_{\pi(i)} - X_i \ge 0$). Every $\mathbf{v} \in V$ obeys $\sum_{i=c+1}^n X_i > \sum_{i=1}^c (M_{\pi(i)} - X_i)$, forcing $M_{\pi(c)} > 0$. Setting $\rho_i := M_{\pi(c)} / M_{\pi(i)} \in (0, 1]$ ($i \le c$) and $\widetilde{X}_i := \rho_i X_i$ ($i \le c$), $\widetilde{X}_i := X_i$ ($i > c$), every $\mathbf{v} \in V$ obeys $\sum_{i=1}^c (M_{\pi(c)} - \widetilde{X}_i) \le \sum_{i=1}^c (M_{\pi(i)} - X_i) < \sum_{i=c+1}^n \widetilde{X}_i$, i.e.\ $\sum_{i=1}^n \widetilde{X}_i > c M_{\pi(c)}$, while $\operatorname{span}(\widetilde{X}_i) \le M_{\pi(c)} / \min(p, 1 - p)$ for all $i \in [n]$. Hoeffding's inequality~\cite[Theorem~2]{Hoe63} gives $\Pr[\mathbf{v} \in C] \le \Pr[\sum_{i=1}^n \widetilde{X}_i > c M_{\pi(c)}] \le \exp(-2\min(p, 1 - p)^2 c^2 / n)$, and summing over $C_1, \dots, C_m$ gives the cover bound.
\end{proof}

A \emph{disjunctive tree-like $w\text{-}\mathrm{Res}(\mathrm{CP})$ refutation} $\Pi$ of an integer-empty $0$--$1$ polytope $P \subset [0, 1]^n$ is a binary tree with leaf count $S$ whose internal nodes $v$ branch on width-$\le w$ disjunctions $C_v = \bigvee_{a=1}^{q_v}(\mathbf{c}_{v, a}^\top \mathbf{x} \ge b_{v, a})$ ($\mathrm{TRUE}$ child: union of the $q_v$ halfspaces; $\mathrm{FALSE}$ child: intersection of the $q_v$ strict complements); expanding the $t_\ell$ $\mathrm{TRUE}$ branches along root-to-$\ell$ splits leaf $\ell$'s region into $\le w^{t_\ell}$ convex cells $C_{\ell, \sigma}$, each required to be either integer-empty or disjoint from $P$ (writing $f_\ell$ for $\mathrm{FALSE}$ branches, $t := \max_\ell t_\ell$, $f := \max_\ell f_\ell$, $d := \max_\ell(t_\ell + f_\ell)$). A \emph{$k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$ refutation} $\mathcal{T}$ branches at each internal node on $r$ simultaneous $k$-sparse unbounded-coefficient integer splits ($|\supp(\mathbf{c}_{u, j})| \le k$, up to $2^r$ orthant children). Recall the two minimal $2$-facet polytopes $P_{\mathrm{odd}}(N) := \{\mathbf{x} \in [0, 1]^N : \sum_{i=1}^N x_i = m + \frac{1}{2}\}$ ($N = 2m + 1 \ge 3$) and $P_{2, 3}(L) := \{(\mathbf{a}, \mathbf{b}) \in [0, 1]^{2L} : 2\sum_{j=0}^{L-1} 2^j a_j - 3\sum_{j=0}^{L-1} 2^j b_j = \frac{1}{2}\}$ ($L \ge 4$, $N = 2L$).

\begin{theorem}[Disjunctive tree-like $w\text{-}\mathrm{Res}(\mathrm{CP})$ trade-offs, sharpness, and $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$]\label{thm:disj-wrescp}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Size--width--$\mathrm{TRUE}$-depth trade-off on $W_p(c)$-protected polytopes and sharpness:} For every $p \in (0, 1)$, $1 \le c \le n - 1$, integer-empty $P \subset [0, 1]^n$ containing $W_p(c)$, and unbounded-coefficient disjunctive tree-like $w\text{-}\mathrm{Res}(\mathrm{CP})$ refutation $\Pi$,
  \[
    \sum_{\ell \in \mathrm{Leaves}(\Pi)} w^{t_\ell} \;\ge\; \exp\!\left(\frac{2\min(p, 1 - p)^2 c^2}{n}\right)
    \quad\Longrightarrow\quad
    S \cdot w^t \;\ge\; \exp\!\left(\frac{2\min(p, 1 - p)^2 c^2}{n}\right).
  \]
  At $p = \frac{1}{2}$, every $\operatorname{poly}(n)$-size tree-like $w\text{-}\mathrm{Res}(\mathrm{CP})$ refutation of $Q_{n, 1/2}$ with $w \ge 2$ requires $t = \Omega(n / \log w)$ (and at $w = 1$, $S = 2^{\Omega(n)}$). Conversely, at $w = 2$ and $t = n$, every integer-empty $0$--$1$ polytope $P \subset [0, 1]^n$ admits an explicit $(n + 1)$-leaf semantic-leaf tree-like $2\text{-}\mathrm{Res}(\mathrm{CP})$ refutation.
  \item \emph{Disjunctive Kraft--Rectangle trade-off on $P_{2, 3}(L)$ and $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$ on $P_{\mathrm{odd}}(N)$:} Every integer-coefficient $M$-bounded ($\mathbf{c}_{v, a} \in \Z^{2L}$, $\|\mathbf{c}_{v, a}\|_\infty \le M$) disjunctive tree-like $w\text{-}\mathrm{Res}(\mathrm{CP})$ refutation of $P_{2, 3}(L)$ ($N = 2L \ge 8$) satisfies
  \[
    \sum_{\ell \in \mathrm{Leaves}(\Pi)} w^{t_\ell}(ML + 1)^{t_\ell + w f_\ell} \;\ge\; 2^{N/2 - 2}
    \quad\Longrightarrow\quad
    S \cdot w^d (ML + 1)^{wd} \;\ge\; 2^{N/2 - 2},
  \]
  forcing $d \ge \frac{N/2 - 2}{w\log_2(ML + 1) + \log_2(2w)}$. On $P_{\mathrm{odd}}(N)$ ($N = 2m + 1 \ge 3$, $rk \le m$), unary $\mathrm{CP}/\mathrm{SP}$ refutes in size~$1$, whereas every unbounded-coefficient $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$ refutation requires at least $2^{\lfloor (N - 1)/(2rk) \rfloor + 1}$ leaves.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Every $\mathbf{x} \in \{0, 1\}^n$ routes to a unique leaf $\ell(\mathbf{x})$ and falls into a non-integer-empty convex cell $C_{\ell(\mathbf{x}), \sigma}$, which by validity must satisfy $C_{\ell(\mathbf{x}), \sigma} \cap P = \emptyset$. Collecting all such cells forms a convex cover of $\{0, 1\}^n$ disjoint from $P$ of size $\le \sum_\ell w^{t_\ell}$, so Lemma~\ref{lem:hbh-cover} directly yields the bound. For sharpness at $w = 2$, branching sequentially on $C_i := (-x_i \ge 0) \lor (x_i \ge 1)$ ($i = 1, \dots, n$) gives $n$ integer-empty $\mathrm{FALSE}$ leaves $\{0 < x_i < 1\}$ and $1$ final $\mathrm{TRUE}$ leaf whose $2^n$ corner orthants intersect $[0, 1]^n$ in singletons $\{\mathbf{x}\}$ disjoint from $P$.

(b) On the $K \times K$ grid $\{(\mathbf{a}(u), \mathbf{b}(v)) : u, v \in \{0, \dots, K - 1\}\}$ ($K := 2^{L - 2} = 2^{N/2 - 2}$, $\mathbf{a}(u) := \mathrm{bin}(3u + 1)$, $\mathbf{b}(v) := \mathrm{bin}(2v)$), $2X(\mathbf{a}(u)) - 3Y(\mathbf{b}(v)) = 6(u - v) + 2$ is $\ge 2$ if and only if $u \ge v$ and $\le -4$ if and only if $u < v$. Every valid non-integer-empty cell $C_{\ell, \sigma}$ is disjoint from $P_{2, 3}(L)$, hence monochromatic for $\mathrm{GT}_K(u, v) = \mathbf{1}[u \ge v]$, and defined by $m_\ell \le t_\ell + w f_\ell$ $M$-bounded inequalities. Partitioning $C_{\ell, \sigma}$ by the values of the $\mathbf{a}$-parts $\mathbf{c}_j^\top \mathbf{a}(u)$ ($\le ML + 1$ values each) splits $C_{\ell, \sigma}$ into $\le (ML + 1)^{t_\ell + w f_\ell}$ monochromatic rectangles, each holding at most one diagonal pair $(u, u)$; summing over leaves covers all $K$ diagonal pairs, and $t_\ell \le d$, $t_\ell + w f_\ell \le w d$ per leaf gives $S \cdot w^d (ML + 1)^{wd} \ge 2^{N/2 - 2}$.

For $k$-sparse $\mathrm{Cross}_r$-$\mathrm{SP}$ on $P_{\mathrm{odd}}(N)$: set $d := \lfloor \frac{N - 1}{2rk} \rfloor$. Embed a depth-$d$ binary tree into internal nodes of $\mathcal{T}$, maintaining at depth $s$ a partial $0$--$1$ assignment $\alpha_v : F_v \to \{0, 1\}$ ($|F_v| \le rks$) such that every continuous $[0, 1]$-extension lies in the node feasible region $P_v \subseteq [0, 1]^N$ (preserved by convexity of orthant halfspaces) and both $B_v := m + \frac{1}{2} - \sum_{F_v}\alpha_v$ and $(N - |F_v|) - B_v$ are $\ge \frac{N}{2} - rks \ge \frac{1}{2}$ (witnessing $P_{\mathrm{odd}}(N) \cap P_v \neq \emptyset$). Walking down from $v$ while all $\{0, 1\}^{U_u}$ ($U_u := (\bigcup_{j=1}^r \supp(\mathbf{c}_{u, j})) \setminus F_v$, $|U_u| \le rk$) land in a single orthant child must reach an internal node sending two assignments into two distinct children (giving $2$ disjoint subtrees of depth $s + 1$); at depth $s = d$, each of the $2^d$ disjoint subtrees still meets $P_{\mathrm{odd}}(N)$ and thus contains $\ge 2$ leaves, giving $\ge 2^{d + 1}$ leaves.
\end{proof}

\subsection{Bisubmodular greedy duality, Fibonacci strips, and binary-fiber barriers}\label{subsec:bisub-fib-bin}

Let $3^V := \{(X, Y) : X, Y \subseteq V,\; X \cap Y = \emptyset\}$ ($|V| = n$). A function $f : 3^V \to \Z$ ($f(\emptyset, \emptyset) = 0$) is \emph{bisubmodular}~\cite{Bou87,CK88,BC95,Fuj05} if $f(X_1, Y_1) + f(X_2, Y_2) \ge f(X_1 \cap X_2, Y_1 \cap Y_2) + f((X_1 \cup X_2) \setminus (Y_1 \cup Y_2), (Y_1 \cup Y_2) \setminus (X_1 \cup X_2))$, with polyhedron $P_*(f) := \{\mathbf{x} \in \R^V : x(X) - x(Y) \le f(X, Y)\;\forall (X, Y) \in 3^V\}$. For Fibonacci numbers $F_0 = 0, F_1 = 1, \dots$ ($\phi = \frac{1 + \sqrt{5}}{2}$, $k \ge 6$), set $P_{\mathrm{Fib}}(k) := \{(x, y) \in [0, F_{k+1}]^2 : 2(F_{k+1} x - F_k y) = 1\}$. For $d \ge 2$ and $L \ge 3$ ($K = 2^{L - 2}$), define the binary lifting of Section~\ref{sec:eisenstein}'s Eisenstein polytope $P_{\mathrm{int}}(d, K)$ into $[0, 1]^{dL}$ by $P_{\mathrm{bin}}(d, L) := \{\mathbf{b} \in [0, 1]^{dL} : \Phi(\mathbf{b}) \in P_{\mathrm{int}}(d, 2^{L - 2})\}$ where $\Phi(\mathbf{b})_i := \sum_{j=0}^{L-1} 2^j b_{i, j}$.

\needspace{5\baselineskip}
\begin{theorem}[Bisubmodular greedy duality, Fibonacci strip, and binary-fiber barrier]\label{thm:bisub-fib-bin}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Self-contained unit-denominator totally dual integral (TDI) dual for classical bisubmodular greedy optimality (cf.~\cite{Bou87,CK88,BC95,Fuj05}):} Even though $P_*(f)$ is not totally unimodular (already at $n = 3$, the matching delta-matroid of $K_3$ has a facet minor of determinant~$4$) and intersecting two such polyhedra incurs an $\Omega(n)$ seven-hierarchy cliff (proved in companion paper~\cite{Goel2026P4a}), for every integer-valued bisubmodular $f : 3^V \to \Z$ and weight vector $\mathbf{w} \in \Z^n$ (sorted $|w_1| \ge \dots \ge |w_n|$ with $|w_{n+1}| := 0$, signs $\sigma_i \in \{-1, +1\}$ obeying $\sigma_i w_i = |w_i|$ with $\sigma_i := +1$ when $w_i = 0$, and nested signed chain $X_k := \{i \le k : \sigma_i = +1\}$, $Y_k := \{i \le k : \sigma_i = -1\}$), the integral vector $x^*_k := \sigma_k(f(X_k, Y_k) - f(X_{k-1}, Y_{k-1}))$ lies in $P_*(f)$ and is certified optimal by the unit-denominator telescoping dual $\sum_{k=1}^n (|w_k| - |w_{k+1}|)(x(X_k) - x(Y_k) \le f(X_k, Y_k))$.
  \item \emph{Two-variable Fibonacci unary-vs.-binary strip $P_{\mathrm{Fib}}(k)$ ($k \ge 6$, cf.~\cite{CKS90,DT20,FGI+21}):} Binary $\mathrm{CP}$ refutes $P_{\mathrm{Fib}}(k)$ in $2$ lines ($1$ $\mathrm{DIV}\,2$) and binary $\mathrm{SP}$ in size~$1$, whereas for every $1 \le M \le \phi^k / 4$, every $M$-bounded $\mathrm{SP}$ tree or arbitrary-width DAG-like $\mathrm{Res}(\mathrm{CP})$ refutation requires size $> \frac{F_k}{3M} = 2^{\Omega(k)}$, and $M$-bounded $\mathrm{SC}/\mathrm{CG}$ requires $> \frac{F_k}{6M}$ simultaneous rounds.
  \item \emph{Binary-fiber Boolean-vs.-integral barrier on $P_{\mathrm{bin}}(d, L)$ ($d \ge 2, L \ge 3$):} Recalling the Eisenstein parameters $Q, q_1, m_0, \tilde{\mathbf{v}}$ and core segment $\mathbf{x}(t) = (\tfrac{1}{2}, \dots, \tfrac{1}{2})^\top + t\tilde{\mathbf{v}}$ ($t \in [0, 2^{L-2}]$) from Section~\ref{sec:eisenstein}, binary $\mathrm{CG}/\mathrm{CP}/\mathrm{SC}/\mathrm{SP}$ refute $P_{\mathrm{bin}}(d, L)$ in $1$ round. For any single $M$-bounded Boolean split slab $U_{\mathbf{c}, \gamma} = \{\mathbf{b} : \gamma < \mathbf{c}^\top \mathbf{b} < \gamma + 1\}$, the set $S_{\mathbf{c}, \gamma} := \{t \in [0, 2^{L-2}] : \Phi^{-1}(\mathbf{x}(t)) \subseteq U_{\mathbf{c}, \gamma}\}$ of core points of $P_{\mathrm{int}}(d, 2^{L-2})$ whose entire fiber is killed by $U_{\mathbf{c}, \gamma}$ has $1$-dimensional Lebesgue measure $\mu_1(S_{\mathbf{c}, \gamma}) \le 2dML$, yet the $dL$ coordinate slabs $\{0 < b_{i, j} < 1\}$ jointly cover $100\%$ of $P_{\mathrm{bin}}(d, L)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Telescoping immediately gives $\mathbf{w}^\top \mathbf{x} \le \sum_{k=1}^n (|w_k| - |w_{k+1}|)f(X_k, Y_k) = \mathbf{w}^\top \mathbf{x}^*$. To show $\mathbf{x}^* \in P_*(f)$, assume for contradiction some $(X, Y) \in 3^V$ violates $x^*(X) - x^*(Y) \le f(X, Y)$, chosen minimizing (1) $m := \max(X \cup Y)$, then (2) $c_{\mathrm{opp}} := |\{i \le m : (\mathbf{1}_X - \mathbf{1}_Y)_i = -\sigma_i\}|$, then maximizing (3) $c_{\mathrm{agr}} := |\{i \le m : (\mathbf{1}_X - \mathbf{1}_Y)_i = \sigma_i\}|$. If $(\mathbf{1}_X - \mathbf{1}_Y)_m = -\sigma_m$, applying bisubmodularity to $(X, Y)$ and $(X_m, Y_m)$ cancels coordinate $m$ in both meet and join (both having $\max \le m - 1$, hence valid), deriving $x^*(X) - x^*(Y) \le f(X, Y)$. If $(\mathbf{1}_X - \mathbf{1}_Y)_m = +\sigma_m$, applying bisubmodularity to $(X, Y)$ and $(X_{m-1}, Y_{m-1})$ gives $\max(\text{meet}) \le m - 1$ while the join strictly improves (2) or (3) (as $(X, Y) \neq (X_m, Y_m)$), so both are valid, again deriving $x^*(X) - x^*(Y) \le f(X, Y)$.

(b) $P_{\mathrm{Fib}}(k)$ is the segment $p(t) = (\frac{1}{2F_{k+1}}, 0) + t(F_k, F_{k+1})$ ($t \in [0, 1]$), so $(ax(t) + by(t))|_0^1 = aF_k + bF_{k+1}$. Since $|a^2 + ab - b^2| \ge 1$ for $(a, b) \in \Z^2 \setminus \{(0, 0)\}$ and $\max(|a|, |b|) \le M \le \phi^k/4$, Binet's formula gives $|aF_k + bF_{k+1}| \ge \frac{3\phi^k}{8\sqrt{5}M} > \frac{F_k}{3M}$ for $k \ge 6$. Every $M$-bounded open unit slab intersects $[0, 1]$ in length $< \frac{3M}{F_k}$, so Lebesgue subadditivity gives $> \frac{F_k}{3M}$ slabs (and $> \frac{F_k}{6M}$ simultaneous $\mathrm{SC}$ rounds).

(c) Binary $1$-round refutation follows from dividing $-1 \le 4Q\Phi(\mathbf{b})_2 - 4q_1\Phi(\mathbf{b})_1 - 2(2m_0 + 1) \le 1$ by $4$, and the $dL$ coordinate slabs cover $P_{\mathrm{bin}}(d, L)$ since $P_{\mathrm{bin}}(d, L) \cap \Z^{dL} = \emptyset$. For any single $M$-bounded slab $U_{\mathbf{c}, \gamma}$: writing $\Phi_1(\mathbf{b}^{(i)}) := \sum_{j=0}^{L-1} 2^j b_{i, j}$ for the single-coordinate binary map on $[0, 1]^L$, since $\mathbf{c}^\top \Phi^{-1}(\mathbf{x}) = \sum_{i=1}^d \mathbf{c}^{(i)\top}\Phi_1^{-1}(x_i)$, avoiding $\Z$ forces some $i \in [d]$ to have $\mathbf{c}^{(i)\top}\Phi_1^{-1}(x_i) \cap \Z = \emptyset$. Setting $f_{i, \min}(x) := \min\{\mathbf{c}^{(i)\top}\mathbf{b} : \mathbf{b} \in \Phi_1^{-1}(x)\}$ and $f_{i, \max}(x) := \max\{\mathbf{c}^{(i)\top}\mathbf{b} : \mathbf{b} \in \Phi_1^{-1}(x)\}$, by fractional-knapsack convexity/concavity of $f_{i, \min}(x)$ and $f_{i, \max}(x)$ on $[0, 2^L - 1]$ (with values in $[-ML, ML]$ and integer endpoint values $f_{i, \min}(0) = f_{i, \max}(0) = 0 \in \Z$, $f_{i, \min}(2^L - 1) = f_{i, \max}(2^L - 1) \in \Z$), for each $\gamma' \in \Z$ the two closed intervals $\{f_{i, \min} \le \gamma'\}$ and $\{f_{i, \max} \ge \gamma' + 1\}$ cover both endpoints $0$ and $2^L - 1$, so their complement $E_{i, \gamma'} := \{f_{i, \min} > \gamma'\} \cap \{f_{i, \max} < \gamma' + 1\}$ omits every integer $z \in \{0, \dots, 2^L - 1\}$ (via its binary expansion) and therefore consists of at most one open interval of length $\le 1$. Defining $E_i := \bigcup_{\gamma' \in \Z} E_{i, \gamma'}$ gives $\mu_1(E_i) \le 2ML$. Since $\tilde{v}_i \ge 1$ for all $i \in [d]$, $\mu_1(S_{\mathbf{c}, \gamma}) \le \sum_{i=1}^d \mu_1(E_i)/\tilde{v}_i \le 2dML$.
\end{proof}

\section{All-Modulus \texorpdfstring{$\mathrm{HSOS}$}{HSOS}, Domination Barriers, and Proof Space}\label{sec:exp-hsos-space}

This final technical section proves three groups of algebraic and space-bounded proof barriers: (i) an all-modulus $p \ge 2$ (prime and composite) linear-degree Complex Hermitian Sum-of-Squares ($\mathrm{HSOS}$) and Real $\mathrm{SoS}$ lower bound on expander $\mathrm{Tseitin}_p$ systems (also powering the quantum and manifold lower bounds in companion paper~\cite{Goel2026P4aExpanded}); (ii) linear Putinar and Full Schm\"udgen $\mathrm{HSOS}/\mathrm{SoS}$ lower bounds on explicit deterministic bounded-degree instances of Minimum $r$-Rainbow Dominating Set ($\forall r \ge 3$) and Minimum Independent Italian Dominating Set; and (iii) unbounded-weight ($W = \infty$) full-erasure semantic space--download and arbitrary-size DAG depth trade-offs via dyadic $\gamma_2^{\C}$ staircase factorizations, Warren--Ben-Or connected-component routing, and deterministic sparse polynomial threshold function (PTF) Lindsey partitions.

\subsection{All-modulus \texorpdfstring{$p \ge 2$}{p >= 2} complex \texorpdfstring{$\mathrm{HSOS}$}{HSOS} on \texorpdfstring{$\mathrm{Tseitin}_p$}{Tseitin\_p}}\label{subsec:allp-hsos}

Grigoriev~\cite{Gri01} and Schoenebeck~\cite{Sch08} established linear $\Omega(n)$ real Sum-of-Squares / Positivstellensatz degree lower bounds for mod-$2$ Tseitin and $k$-XOR formulas, while Buss, Grigoriev, Impagliazzo, and Pitassi~\cite{BGIP01} established linear Polynomial Calculus degree gaps across distinct prime moduli. Theorem~\ref{thm:allp-hsos} extends the expander Tseitin degree barrier uniformly to \emph{every integer modulus $p \ge 2$ (prime and composite)} in site-weight-$r$ Complex Hermitian Sum-of-Squares ($\mathrm{HSOS}$) over roots of unity, paired with degree-$1$, line-space-$3$ $\mathrm{PC}/\F_q$ refutations.

Fix any integer $p \ge 2$ (prime or composite), $\omega_p := e^{2\pi i / p}$, a connected $3$-regular $\eta$-edge-expander $G = (V, E)$ ($|V| \ge 4$, $m = \frac{3}{2}|V|$) with oriented edges, and a charge $\sigma : V \to \Z/p\Z$ with $\sum_{v \in V}\sigma(v) \not\equiv 0 \pmod p$. Define the root-of-unity system $\mathcal{T}_p(G, \sigma)$ in $\C[x_e, \bar{x}_e : e \in E]$ by $x_e \bar{x}_e = 1$, $x_e^p = 1$, and $R_v(\mathbf{x}, \bar{\mathbf{x}}) := \prod_{e \in \delta^+(v)} x_e \prod_{e \in \delta^-(v)} \bar{x}_e - \omega_p^{\sigma(v)} = 0$ ($v \in V$). A \emph{site-weight-$r$ Complex $\mathrm{HSOS}$ refutation} of $\mathcal{T}_p(G, \sigma)$ is an identity $-1 = \sum_\ell |q_\ell|^2 + \sum_v g_v R_v + \sum_v \tilde{g}_v \overline{R_v}$ modulo $\langle x_e \bar{x}_e - 1, x_e^p - 1 \rangle$ where every $q_\ell$ has site-weight $\le r$ and every $g_v, \tilde{g}_v$ has site-weight $\le 2r - 3$ (subsuming both degree-$2r$ $\mathrm{HSOS}_{2r}$ and real $\mathrm{SoS}_{2r}$, where for $p \ge 3$ real $\mathrm{SoS}_{2r}$ acts on the real/imaginary coordinate system $x_e = u_e + i v_e$ and embeds directly into degree-$2r$, hence site-weight-$r$, Complex $\mathrm{HSOS}$).

\begin{theorem}[All-modulus $p \ge 2$ linear $\mathrm{HSOS}$ and $\mathrm{SoS}$ lower bound on $\mathrm{Tseitin}_p$]\label{thm:allp-hsos}
For every integer $p \ge 2$, every connected $3$-regular $\eta$-edge-expander $G = (V, E)$ ($|V| \ge 4$, $m = \frac{3}{2}|V|$), and every $\sigma : V \to \Z/p\Z$ with $\sum_v \sigma(v) \not\equiv 0 \pmod p$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item Every site-weight-$r$ Complex $\mathrm{HSOS}$ refutation (and every degree-$2r$ $\mathrm{HSOS}_{2r}$ or real $\mathrm{SoS}_{2r}$ refutation) of $\mathcal{T}_p(G, \sigma)$ requires $r \ge \frac{\eta}{6}|V| = \frac{\eta}{9}m$.
  \item Conversely, for any prime $q \mid p$ with $\sum_v \sigma(v) \not\equiv 0 \pmod q$, syntactic twin-free Polynomial Calculus ($\mathrm{PC}/\F_q$) refutes the additive encoding in degree~$1$, line space~$3$, and $O(m^2)$ monomials.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $\mathbf{u} \in (\Z/p\Z)^V$, define its coboundary $(\partial^* \mathbf{u})_e := u_{\mathrm{tail}(e)} - u_{\mathrm{head}(e)}$, so $R_v = \mathbf{x}^{\partial^* \mathbf{e}_v} - \omega_p^{\sigma(v)}$. Whenever $|\supp(\partial^* \mathbf{u})| < \frac{\eta}{3}|V|$, partitioning $V = \bigsqcup_{c \in \Z/p\Z} V_c$ ($V_c := \{u_v = c\}$) forces a unique majority value $c^*$ with $|V_{c^*}| > \frac{2}{3}|V|$ (otherwise greedily uniting level sets produces $S$ with $\frac{1}{3}|V| \le |S| \le \frac{2}{3}|V|$, whose boundary $\partial S \subseteq \supp(\partial^*\mathbf{u})$ has size $\ge \frac{\eta}{3}|V|$). Thus $\widetilde{\mathbf{u}} := \mathbf{u} - c^*\mathbf{1}$ is the unique potential for $\mathbf{a} = \partial^*\mathbf{u}$ obeying $|\supp(\widetilde{\mathbf{u}})| < \frac{1}{3}|V|$.

Fix $r < \frac{\eta}{6}|V|$ ($2r < \frac{\eta}{3}|V|$). On monomials $\mathbf{x}^{\mathbf{a}}$ of site-weight $\le 2r$, define $\widetilde{\mathbb{E}}[\mathbf{x}^{\mathbf{a}}] := \omega_p^{\langle \sigma, \widetilde{\mathbf{u}} \rangle}$ if $\mathbf{a} = \partial^* \widetilde{\mathbf{u}}$ with $|\supp(\widetilde{\mathbf{u}})| < \frac{1}{3}|V|$, and $0$ otherwise. On $\{|\supp(\mathbf{a})| \le r\}$, $\mathbf{a} \sim \mathbf{b} \iff \mathbf{a} - \mathbf{b} \in \operatorname{Im}(\partial^*)$ is an equivalence relation: if $\mathbf{a} - \mathbf{b} = \partial^*\widetilde{\mathbf{u}}_1$ and $\mathbf{b} - \mathbf{c} = \partial^*\widetilde{\mathbf{u}}_2$, then $|\supp(\widetilde{\mathbf{u}}_1 + \widetilde{\mathbf{u}}_2)| < \frac{2}{3}|V|$ forces majority value $0$, giving $\widetilde{\mathbf{u}}_{13} = \widetilde{\mathbf{u}}_1 + \widetilde{\mathbf{u}}_2$ and rank-$1$ Hermitian positive semidefinite (PSD) blocks $M_{\mathbf{a}, \mathbf{b}} = \widetilde{\mathbb{E}}[\mathbf{x}^{\mathbf{a} - \mathbf{b}}]$. For $|\supp(\mathbf{a})| \le 2r - 3$ and any $v \in V$, shifting $\widetilde{\mathbf{u}}$ by $\pm\mathbf{e}_v$ keeps $|\supp| < \frac{1}{3}|V| + 1 \le \frac{2}{3}|V|$ (as $|V| \ge 4$), forcing majority value $0$ and giving $\widetilde{\mathbb{E}}[g_v R_v] = \widetilde{\mathbb{E}}[\tilde{g}_v \overline{R_v}] = 0$. Applying $\widetilde{\mathbb{E}}$ to any refutation gives $-1 \ge 0$, a contradiction.

(b) Summing the $|V|$ linear equations via one running accumulator cancels every edge $+y_e - y_e = 0$ in degree~$1$ and line space~$3$.
\end{proof}

\subsection{Linear Putinar and Schm\"udgen \texorpdfstring{$\mathrm{HSOS}/\mathrm{SoS}$}{HSOS/SoS} barriers for bounded-degree domination}\label{subsec:domination-hsos}

Fix a connected simple $3$-regular $\eta$-edge-expander $G = (V, E)$ on even $n \ge 4$ vertices ($\frac{\eta}{3}n > 6$) with odd charge $\sum_v \sigma(v) \equiv 1 \pmod 2$. For each $v \in V$ (incident edges $e_1, e_2, e_3$), put $\mathcal{F}_v := \{\beta \in \{0, 1\}^3 : \beta_1 + \beta_2 + \beta_3 \equiv \sigma(v) \pmod 2\}$ and $L_{v, \beta, i} := a_{e_i}^+$ if $\beta_i = 0$ else $a_{e_i}^-$. Define two explicit bounded-degree graphs:
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt]
  \item \emph{Minimum $r$-Rainbow Dominating Set ($\mathrm{Min}\text{-}r\mathrm{RainDS}$, $r \ge 3$~\cite{BHR08}):} $H_{r\mathrm{Rain}}$ ($|V(H_{r\mathrm{Rain}})| = (\frac{3r}{2} + 7)n$, $\Delta = r + 5$) replaces each edge $e$ by $E_e = \{w_{e, 1}, \dots, w_{e, r}, a_e^+, a_e^-\}$ ($a_e^+ \sim a_e^-$, each $w_{e, j}$ adjacent only to $\{a_e^+, a_e^-\}$) and adds a clause vertex $c_{v, \beta}$ adjacent to $\{L_{v, \beta, 1}, L_{v, \beta, 2}, L_{v, \beta, 3}\}$ for each $(v, \beta)$. Its zero-auxiliary-variable $0$--$1$ system $\mathcal{S}_{r\mathrm{Rain}}$ has variables $x_u^{(c)} \in \{0, 1\}$ ($c \in [r]$) and inequalities $\sum_{c'=1}^r x_u^{(c')} + \sum_{w \in N(u)} x_w^{(c)} - 1 \ge 0$ ($\forall u, c$), minimizing $\sum_{u, c} x_u^{(c)}$.
  \item \emph{Minimum Independent Italian Dominating Set ($\mathrm{Min}\text{-}\mathrm{IndItDS}$~\cite{CHHM16,RC18}):} $H_{\mathrm{IndIt}}$ ($|V(H_{\mathrm{IndIt}})| = 10n$, $\Delta = 7$) replaces each edge $e$ by the diamond $E_e = \{r_e, s_e, a_e^+, a_e^-\} \cong K_4 - e$ ($a_e^+ \sim a_e^-$; $r_e, s_e \sim a_e^\pm$) plus the $4n$ clause vertices $c_{v, \beta}$. Its $0$--$1$ system $\mathcal{S}_{\mathrm{IndIt}}$ uses $x_u^{(1)}, x_u^{(2)} \in \{0, 1\}$ with $1 - x_u^{(1)} - x_u^{(2)} \ge 0$, Italian domination $2(x_u^{(1)} + x_u^{(2)}) + \sum_{w \in N(u)}(x_w^{(1)} + 2x_w^{(2)}) - 2 \ge 0$, and edge independence $1 - (x_u^{(1)} + x_u^{(2)}) - (x_v^{(1)} + x_v^{(2)}) \ge 0$, minimizing $\sum_u (x_u^{(1)} + 2x_u^{(2)})$.
\end{enumerate}
For a $0$--$1$ linear inequality system $\{g_j \ge 0\}$ (degree $1$), a \emph{degree-$2R$ Putinar $\mathrm{HSOS}/\mathrm{SoS}$ certificate} of $f \ge c$ has the form $f - c \equiv s_0 + \sum_j s_j g_j \pmod{\langle x_i^2 - x_i \rangle}$ with $s_0 \in \mathrm{SoS}_{2R}$ and $s_j \in \mathrm{SoS}_{2R - 2}$ (i.e.\ $\deg(s_j) \le 2R - 2$), while a \emph{degree-$2R$ Full Schm\"udgen certificate} allows products $s_I \prod_{j \in I} g_j$ with $s_I \in \mathrm{SoS}_{2R - |I|}$ ($\deg(s_I) + |I| \le 2R$, $|I| \le 2R$).

\begin{theorem}[Linear Putinar and Full Schm\"udgen $\mathrm{HSOS}/\mathrm{SoS}$ lower bounds on domination]\label{thm:domination-hsos}
Under the assumptions above:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item For every $r \ge 3$, $\mathrm{OPT}_{r\mathrm{Rain}}(H_{r\mathrm{Rain}}) = \frac{3r}{2}n + 1$, yet for every $\varepsilon > 0$ no degree-$2R$ Putinar $\mathrm{HSOS}/\mathrm{SoS}$ certificate of $\sum_{u, c} x_u^{(c)} \ge \frac{3r}{2}n + \varepsilon$ exists for any $1 \le R < \frac{\eta}{6}n - 1$, and no Full Schm\"udgen certificate exists for any $1 \le R < \frac{\eta}{12}n - \frac{1}{2}$.
  \item $\mathrm{OPT}_{\mathrm{IndIt}}(H_{\mathrm{IndIt}}) = 3n + 1$, yet for every $\varepsilon > 0$ no degree-$2R$ Putinar $\mathrm{HSOS}/\mathrm{SoS}$ certificate of $\sum_u (x_u^{(1)} + 2x_u^{(2)}) \ge 3n + \varepsilon$ exists for any $1 \le R < \frac{\eta}{6}n - 1$, and no Full Schm\"udgen certificate exists for any $1 \le R < \frac{\eta}{12}n - \frac{1}{2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Observe the exact degree-$4$ identity in $\R[u_1, u_2, u_3]$:
\begin{multline*}
  \frac{1 - u_1 - u_2 - u_3}{2} \;=\; \frac{1}{8}(1 - u_1 - u_2 - u_3)^2 + \frac{1}{8}\sum_{i=1}^3(1 - u_i^2) \\
  - \frac{1}{4}(u_1 + u_2 + u_3)(1 + u_1 u_2 u_3) + \frac{1}{4}\bigl(u_2 u_3(u_1^2 - 1) + u_3 u_1(u_2^2 - 1) + u_1 u_2(u_3^2 - 1)\bigr).
\end{multline*}
(a) Writing an $r$-rainbow dominating function as $f : V(H_{r\mathrm{Rain}}) \to 2^{[r]}$ with weight $W(S) := \sum_{u \in S}|f(u)|$ ($W(f) := W(V(H_{r\mathrm{Rain}}))$), every such $f$ has weight $W(E_e) \ge r$ on each edge gadget (if $|f(a_e^+)| + |f(a_e^-)| \le r - 1$, some color is missing from $a_e^\pm$, forcing all $r$ vertices $w_{e, j}$ to carry weight $\ge 1$). If $W(f) = \frac{3r}{2}n$, then $W(E_e) = r$, $f(c_{v, \beta}) = \emptyset$, and color~$1$ cannot appear on both $a_e^+$ and $a_e^-$ (else $\le r - 2$ units remain for the other $r - 1$ colors, forcing $W(E_e) \ge r + 2$); odd $\sum_v \sigma(v)$ then leaves some $c_{v^*, \beta^*}$ missing color~$1$. A spanning-tree assignment violating one clause achieves $\frac{3r}{2}n + 1$. Pulling back by $\Phi(x_{a_e^\pm}^{(c)}) := \frac{1 \pm z_e}{2}$ ($0$ elsewhere) sends the objective to $\frac{3r}{2}n$, every $w_{e, j}$ constraint identically to~$0$, every $a_e^\pm$ constraint to $(r - 1)\frac{1 \pm z_e}{2} = \frac{r - 1}{4}(1 \pm z_e)^2 + \frac{r - 1}{4}(1 - z_e^2)$, and every $(v, \beta)$ clause constraint (setting $s_i := (-1)^{\beta_i + 1}$ and $u_i := s_i z_{e_i}$, so $\Phi(x_{L_{v, \beta, i}}^{(c)}) = \frac{1 - u_i}{2}$ and $u_1 u_2 u_3 = -(-1)^{\sigma(v)}\prod_{i=1}^3 z_{e_i} \equiv -1$) to $\frac{1 - u_1 - u_2 - u_3}{2}$. By the degree-$4$ identity, every pulled-back constraint $\Phi(g_j)$ decomposes modulo $\langle z_e^2 - 1 \rangle$ as $\sigma_j + h_j$ with $\sigma_j \in \mathrm{SoS}_2$ and $h_j$ a degree-$\le 1$ multiple of $R_v$. In Putinar degree $2R$, each term $s_j \Phi(g_j)$ with $\deg(s_j) \le 2R - 2$ places $s_j \sigma_j \in \mathrm{SoS}_{2R}$ while the $R_v$-multiplier $s_j h_j$ has degree $\le 2R - 1 = 2(R + 1) - 3$, forcing $R' = R + 1 < \frac{\eta}{6}n \iff R < \frac{\eta}{6}n - 1$. In Full Schm\"udgen degree $2R$, each term $s_I \prod_{j=1}^k \Phi(g_j)$ ($k \le 2R$, $\deg(s_I) \le 2R - k$) telescopes as $\prod_{j=1}^k (\sigma_j + h_j) = \prod_{j=1}^k \sigma_j + \sum_{t=1}^k (\prod_{j<t} \sigma_j) h_t (\prod_{j>t} \Phi(g_j))$, giving SoS degree $\le (2R - k) + 2k \le 4R$ and $R_v$-multiplier degree $\le (2R - k) + 2(t - 1) + 1 + (k - t) \le 2R + k - 1 \le 4R - 1 = 2(2R + 1) - 3$; invoking Theorem~\ref{thm:allp-hsos} at $p = 2$ with $R' = 2R + 1 < \frac{\eta}{6}n$ (i.e.\ $R < \frac{\eta}{12}n - \frac{1}{2}$) proves~(a).

(b) Writing an independent Italian dominating function as $f : V(H_{\mathrm{IndIt}}) \to \{0, 1, 2\}$ with weight $W(S) := \sum_{u \in S} f(u)$ ($W(f) := W(V(H_{\mathrm{IndIt}}))$), on each diamond $E_e$, if $\max(f(a_e^+), f(a_e^-)) < 2$ then independence on $a_e^+ \sim a_e^-$ gives $f(a_e^+) + f(a_e^-) \le 1$, forcing $f(r_e), f(s_e) \ge 1$ and $W(E_e) \ge 2$. If $W(f) = 3n$, then $W(E_e) = 2$ and $f(c_{v, \beta}) = 0$ everywhere; moreover, neither $a_e^+$ nor $a_e^-$ can have $f = 1$ (independence would force $f = 0$ on the other three vertices of $E_e$, leaving $r_e$ undominated), so at most one of $a_e^\pm$ has $f = 2$ (the only other weight-$2$ configuration on $E_e$ being $f(a_e^+) = f(a_e^-) = 0$, $f(r_e) = f(s_e) = 1$). Setting $z_e = +1$ if $f(a_e^+) = 2$, $z_e = -1$ if $f(a_e^-) = 2$, and $z_e \in \{\pm 1\}$ arbitrarily when $f(a_e^+) = f(a_e^-) = 0$, odd $\sum_v \sigma(v)$ leaves some clause vertex $c_{v^*, \beta^*}$ with $f = 0$ on all three neighbors $L_{v^*, \beta^*, i}$, contradicting domination; conversely, a spanning tree achieves $3n + 1$. Pulling back by $\Phi(x_{a_e^\pm}^{(2)}) := \frac{1 \pm z_e}{2}$ ($0$ elsewhere) sends every constraint to~$0$, $1$, $\frac{1 \pm z_e}{2}$, or $2\cdot\frac{1 - u_1 - u_2 - u_3}{2}$, and the identical Putinar/Schm\"udgen telescoping with Theorem~\ref{thm:allp-hsos} at $p = 2$ proves~(b).
\end{proof}

\subsection{Unbounded-weight full-erasure proof space--download and DAG depth trade-offs}\label{subsec:unbounded-space}

Galesi, Pudl\'ak, and Thapen~\cite{GPT15} proved that unbounded-weight Cutting Planes refutes every unsatisfiable CNF in constant line space~$5$, showing that length--space or download--space trade-offs are the right complexity measure in the unbounded-weight regime; de Rezende, Nordstr\"om, and Vinyals~\cite{dRNV16} established the first true length--space trade-offs for unbounded-weight Cutting Planes via round-limited real communication (building on the communication-based trade-off framework of~\cite{HN12,GooP18}). In our companion proof-complexity paper~\cite{Goel2026P3}, we proved a randomized-communication space--download trade-off for Frege with unbounded-weight linear threshold functions ($\mathrm{LTF}_{W=\infty}$) and bounded-modulus linear congruences ($\mathrm{Frege}(\mathrm{LTF}_{W=\infty} \cup \bigcup_{q \le Q}\mathrm{lin}_{\Z_q})$) incurring a modulus cap $q \le Q$ and a $(\log K)^2$ threshold cost. Here Theorem~\ref{thm:unbounded-space}(a) uses the deterministic dyadic $\gamma_2^{\C}$ staircase factorization~\cite{LS09,MNT20} and additive-character averaging to \emph{eliminate the modulus cap completely} (allowing arbitrary mixed moduli $q_v \ge 2$), sharpen the threshold factor from $(\log K)^2$ down to $\log_2(2K+2)$, and establish an arbitrary-size ($T = \infty$) unbounded-weight mixed-characteristic DAG-like $\mathrm{SP}$ depth bound. Theorem~\ref{thm:unbounded-space}(b) extends Warren--Ben-Or connected-component lower bounds~\cite{War68,BenOr83} to unbounded-weight DAG-like polynomial Stabbing Planes ($\mathrm{Poly}\text{-}\mathrm{SP}_s$), and Theorem~\ref{thm:unbounded-space}(c) proves a deterministic space--download trade-off for unbounded-degree, unbounded-weight sparse PTFs via Lindsey's lemma~\cite{CG88}.

Let $F$ be an unsatisfiable $w_0$-CNF ($\bot \notin F$) on $N$ base variables admitting an Atserias--Dalmau $D$-extendable family $\mathcal{H}$ ($D \ge w_0$), and let $\Phi := F \circ \mathrm{IP}_K$ on $2KN$ Boolean variables ($\mathrm{IP}_K(\mathbf{x}, \mathbf{y}) = \bigoplus_{j=1}^K x_j y_j$). In a \emph{full-erasure semantic refutation} $\Pi = (\mathcal{M}_0, \dots, \mathcal{M}_T)$ ($\mathcal{M}_t = \mathcal{A}_t \sqcup \mathcal{D}_t$, download count $T_{\mathrm{dl}}$, peak live axiom space $s_{\mathrm{ax}} = \max_t |\mathcal{A}_t|$, arbitrary-fan-in semantic inference, and uncertified erasure), we track two unbounded-weight ($W = \infty$) regimes:
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt]
  \item \emph{Hybrid $\mathrm{Res}(\mathrm{THR}_\infty \cup \bigcup_{q \ge 2}\mathrm{lin}_{\Z/q\Z})$:} $\mathcal{D}_t$ is an arbitrary Boolean combination of $S_T$ unbounded-weight real linear thresholds ($\mathrm{THR}_\infty$, i.e.\ $L_u(\mathbf{z}) \ge \theta_u$) and $S_L$ mixed-characteristic linear congruences $E_v(\mathbf{z}) \equiv c_v \pmod{q_v}$ ($q_v \ge 2$ arbitrary). Similarly, \emph{unbounded-weight mixed-characteristic $\mathrm{DAG}$-like $\mathrm{SP}$} queries linear threshold/slab splits (depth $d_T$) and $\Z/q_v\Z$ equations (depth $d_L$); \emph{$\mathrm{DAG}$-like $\mathrm{Poly}\text{-}\mathrm{SP}_s$} ($s \ge 1$) on $\mathcal{G}_{n, B} = \{0, \dots, B - 1\}^n$ uses $M$ distinct degree-$\le s$ integer polynomial slabs branching on $p_v(\mathbf{x}) \le a_v$ versus $p_v(\mathbf{x}) \ge a_v + 1$ ($a_v \in \Z$).
  \item \emph{Unbounded-degree ($d = \infty$), unbounded-weight ($W = \infty$) $\mathrm{Frege}(\mathrm{Sparse\text{-}PTF}_{d=\infty, W=\infty} \cup \bigcup_{q \le Q}\mathrm{lin}_{\Z_q})$ ($Q \ge 2$):} $\mathcal{D}_t$ is an arbitrary Boolean combination of arbitrary-degree, arbitrary-weight sparse polynomial threshold functions (PTFs) using at most $T_{\mathrm{mon}}$ distinct monomials jointly across all live PTF gates plus at most $S_{\mathrm{lin}}$ linear congruences modulo $q_j \in \{2, \dots, Q\}$.
\end{enumerate}

\needspace{4\baselineskip}
\begin{theorem}[Unbounded-weight space--download, DAG depth, and Warren--Ben-Or routing barriers]\label{thm:unbounded-space}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Dyadic $\gamma_2^{\C}$ staircase bound and unbounded-weight hybrid space--download / depth:} For every $K \ge 2$, every full-erasure semantic $\mathrm{Res}(\mathrm{THR}_\infty \cup \bigcup_{q \ge 2}\mathrm{lin}_{\Z/q\Z})$ refutation $\Pi$ of $F \circ \mathrm{IP}_K$ (including unbounded-weight $\mathrm{DAG}$-like $\mathrm{CP}$) satisfies either $s_{\mathrm{ax}} w_0 > D$ or
  \[
    16 w_0\, T_{\mathrm{dl}}\cdot (2K + 2)^{S_T}\, 4^{S_L}\, 2^{-K/2} \;\ge\; 1.
  \]
  Furthermore, every arbitrary-size ($T = \infty$) unbounded-weight mixed-characteristic $\mathrm{DAG}$-like $\mathrm{SP}$ refutation of $F \circ \mathrm{IP}_K$ obeys $d_T \log_2(2K + 2) + 2 d_L \ge K/2$.
  \item \emph{Real-algebraic connected-component routing for $\mathrm{DAG}$-like $\mathrm{Poly}\text{-}\mathrm{SP}_s$:} For any $s \ge 1$ and any unsatisfiable system $\mathcal{F}$ on $\mathcal{G}_{n, B}$ where each axiom excludes $\le L_{\max}$ grid points, every unbounded-weight $\mathrm{DAG}$-like $\mathrm{Poly}\text{-}\mathrm{SP}_s$ refutation with $M$ distinct degree-$\le s$ polynomial slab queries obeys $\max(M, n) \ge \frac{n}{4es}\cdot \frac{B}{L_{\max}^{1/n}}$.
  \item \emph{Deterministic sparse-PTF space--download trade-off ($d = \infty, W = \infty$, $Q \ge 2$):} Every full-erasure semantic $\mathrm{Frege}(\mathrm{Sparse\text{-}PTF}_{d=\infty, W=\infty} \cup \bigcup_{q \le Q}\mathrm{lin}_{\Z_q})$ refutation of $F \circ \mathrm{IP}_K$ satisfies either $s_{\mathrm{ax}} w_0 > D$ or
  \[
    T_{\mathrm{mon}} + S_{\mathrm{lin}}\log_2 Q + 2\log_2(4 w_0 T_{\mathrm{dl}}) \;>\; K.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Recall the factorization norm $\gamma_2^{\C}(A) := \inf\{\|U\|_{2\to\infty}\|V\|_{2\to\infty} : A = UV^*\}$~\cite{LS09}, which is subadditive, Hadamard-submultiplicative, and satisfies $|\mathbb{E}_{\mathbf{x}, \mathbf{y}}[A(\mathbf{x}, \mathbf{y})(-1)^{\mathrm{IP}_K(\mathbf{x}, \mathbf{y})}]| \le \gamma_2^{\C}(A)2^{-K/2}$ (since $\|H_K\|_{\mathrm{op}} = 2^{K/2}$). For any unbounded-weight separable threshold $A(\mathbf{x}, \mathbf{y}) = \mathbf{1}[a(\mathbf{x}) + b(\mathbf{y}) \ge \theta]$, sorting rows by $a(\mathbf{x})$ turns $A$ into a monotone staircase whose classical dyadic decomposition (cf.~\cite{LS09,MNT20}) partitions $\{0, \dots, 2^K - 1\}$ into the $K$-level binary tree of dyadic intervals: every suffix $\{i \ge r(\mathbf{y})\}$ decomposes disjointly into the singleton $\{r(\mathbf{y})\}$ plus one right half per level $\ell \in \{0, \dots, K - 1\}$ where $r(\mathbf{y})$ lies in the left half, giving $A = \sum_{\ell=0}^K A^{(\ell)}$ with each $A^{(\ell)}$ block-diagonal rank-$1$ ($\gamma_2^{\C}(A^{(\ell)}) \le 1$). Thus $\gamma_2^{\C}(A), \gamma_2^{\C}(J - A) \le K + 1$. For any mod-$q$ linear equation, averaging additive characters gives $\gamma_2^{\C}(\mathbf{1}[\alpha + \beta = c]) \le 1$ and $\gamma_2^{\C}(\mathbf{1}[\alpha + \beta \neq c]) \le 2$. Hence any Boolean combination of $S_T$ thresholds and $S_L$ congruences has single-block $\mathrm{IP}_K$-discrepancy $\le (2K + 2)^{S_T} 4^{S_L} 2^{-K/2} =: \varepsilon_0$ (and a single sign-cell has discrepancy $\le (K + 1)^{d_T} 2^{d_L} 2^{-K/2}$).

Assuming $s_{\mathrm{ax}} w_0 \le D$, let $\operatorname{blk}(\mathcal{A}_t) \subseteq [N]$ be the set of base variables appearing in live axioms $\mathcal{A}_t$, let $\operatorname{Sat}(\mathcal{D}_t)$ be the event that all derived lines in $\mathcal{D}_t$ hold, and maintain $\alpha_t \in \mathcal{H}$ on $\operatorname{blk}(\mathcal{A}_t)$ with uniform distribution $\mu_{\alpha_t}$ on consistent lifts and $p_t := \Pr_{\mu_{\alpha_t}}[\operatorname{Sat}(\mathcal{D}_t)]$. Writing $p, p_0, p_1$ for the un-fixed and bit-$0$/bit-$1$ conditional satisfaction probabilities on a single block ($\Pr[\mathrm{IP}_K = 0] = \frac{1 + \beta}{2}$, $\Pr[\mathrm{IP}_K = 1] = \frac{1 - \beta}{2}$ with $\beta := 2^{-K} \le \frac{1}{4}$ for $K \ge 2$), the discrepancy bound $|\frac{1 + \beta}{2}p_0 - \frac{1 - \beta}{2}p_1| \le \varepsilon_0$ together with $\frac{1 + \beta}{2}p_0 + \frac{1 - \beta}{2}p_1 = p$ gives $|p_b - p| \le \varepsilon_0 + \beta \le 2\varepsilon_0 \le 8\varepsilon_0$ (using $\beta = 2^{-K} \le 2^{-K/2} \le \varepsilon_0$), so each block fix or un-fix changes $p_t$ by $\le 8\varepsilon_0$; sound inferences lose~$0$, and downloads (dropping erased blocks before extending to new ones) plus erasures perform at most $2w_0 T_{\mathrm{dl}}$ fixes/un-fixes total. At $t = T$, $0 = p_T \ge 1 - 16 w_0 T_{\mathrm{dl}}\varepsilon_0$. For arbitrary-size $\mathrm{DAG}$-like $\mathrm{SP}$, following the heavier outgoing branch at each top-down query node (and continuing along the unique outgoing edge at each merge node, which leaves the accumulated sign-cell intact) reaches a leaf $\ell$ with a single sign-cell $\mathcal{R}_L$ of measure $\ge 2^{-(d_T + d_L)}$ on which every block $i^* \in \operatorname{blk}(C_\ell)$ has constant $\mathrm{IP}_K$; fixing all other blocks $j \neq i^*$ by averaging so the conditional slice of $\mathcal{R}_L$ on block $i^*$ keeps measure $\ge 2^{-(d_T + d_L)}$ and comparing with the sign-cell discrepancy bound yields $(2K + 2)^{d_T} 4^{d_L} \ge 2^{K/2}$.

(b) Every grid point $\mathbf{x} \in \mathcal{G}_{n, B}$ lies in $V_\Pi := \R^n \setminus \bigcup_{v=1}^M \{p_v(\mathbf{x}) - a_v - \frac{1}{2} = 0\}$. By continuity (extending the connected-component tree argument of Ben-Or~\cite{BenOr83} to DAG merges), every connected component $C$ of $V_\Pi$ has constant sign on every $p_v - a_v - \frac{1}{2}$, so all points of $C \cap \mathcal{G}_{n, B}$ route identically through all queries and merge nodes of $\Pi$ to one leaf $\ell(C)$ and falsify one axiom, forcing $|C \cap \mathcal{G}_{n, B}| \le L_{\max}$. Thus $V_\Pi$ has $\ge B^n / L_{\max}$ connected components, while Warren's theorem~\cite[Theorem~2]{War68} bounds them by $(\frac{4es\max(M, n)}{n})^n$.

(c) For a chosen block with all other blocks fixed, let $E(u, v) := \mathbf{1}[(u, v) \in \operatorname{Sat}(\mathcal{D}_t)]$ denote the accepting indicator on $\{0, 1\}^K \times \{0, 1\}^K$. Factoring each of the $\le T_{\mathrm{mon}}$ monomials as $M_j(u)N_j(v)$ and partitioning $\{0, 1\}^K$ by $(M_1(u), \dots, M_{T_{\mathrm{mon}}}(u), a_1^\top u \bmod q_1, \dots, a_{S_{\mathrm{lin}}}^\top u \bmod q_{S_{\mathrm{lin}}})$ into $R \le 2^{T_{\mathrm{mon}}} Q^{S_{\mathrm{lin}}}$ parts $A_\tau$ makes each part's accepting set a combinatorial rectangle $A_\tau \times B_\tau$. Lindsey's lemma~\cite{CG88} and Cauchy--Schwarz give
\[
  \bigl|\mathbb{E}_{u, v}[E(u, v)(-1)^{\mathrm{IP}_K(u, v)}]\bigr| \;\le\; \frac{2^{K/2}}{2^{2K}}\sum_{\tau=1}^R \sqrt{|A_\tau||B_\tau|} \;\le\; \sqrt{R}\,2^{-K/2} \;\le\; 2^{\frac{T_{\mathrm{mon}} + S_{\mathrm{lin}}\log_2 Q - K}{2}}.
\]
Assume for contradiction $s_{\mathrm{ax}} w_0 \le D$ and $T_{\mathrm{mon}} + S_{\mathrm{lin}}\log_2 Q + 2\log_2(4 w_0 T_{\mathrm{dl}}) \le K$. Since $D \ge w_0$ and $\bot \notin F$, any refutation downloads at least $T_{\mathrm{dl}} \ge 2$ axioms, forcing $\varepsilon_0 := \frac{1}{4 w_0 T_{\mathrm{dl}}} \le \frac{1}{8}$ and $K \ge 2\log_2(4 w_0 T_{\mathrm{dl}}) \ge 6$. Letting $p$ and $p_0, p_1$ denote the un-fixed and bit-$0$/bit-$1$ conditional satisfaction probabilities of $\mathcal{D}_t$ on the chosen block, set $\beta := 2^{-K} \le \varepsilon_0^2 \le \frac{1}{4}\varepsilon_0$ with $\alpha_0 := \frac{1 + \beta}{2}p_0$ and $\alpha_1 := \frac{1 - \beta}{2}p_1$ ($\alpha_0 + \alpha_1 = p$, $|\alpha_0 - \alpha_1| \le \varepsilon_0$). Because $\alpha_0 - \alpha_1 = (p_0 - p) + \beta p_0 = (p - p_1) + \beta p_1$, we obtain $|p_b - p| \le \varepsilon_0 + \beta \le \frac{5}{4}\varepsilon_0$ for $b \in \{0, 1\}$, so each block fix or un-fix loses at most $\frac{5}{4}\varepsilon_0$, yielding $p_T \ge 1 - 2 w_0 T_{\mathrm{dl}}\cdot\frac{5}{4}\varepsilon_0 = \frac{3}{8} > 0$ and contradicting $\bot \in \mathcal{D}_T$.
\end{proof}

\section{Discussion}\label{sec:exp-discussion}

Across Sections~\ref{sec:geom-alg}--\ref{sec:exp-hsos-space}, we have established sharp separations and lower bounds spanning geometric cutting-plane and branch-and-cut proof systems, algebraic refutation systems, real and modular linear-equation resolution, all-modulus Hermitian Sum-of-Squares, and unbounded-weight proof space. The boundaries isolated across both the core and extended sections motivate several natural conjectures and open structural problems.

\medskip
\noindent\textbf{Conjecture~7.1 (Binary versus unary geometric separations on Boolean CNFs).}
\emph{Unrestricted binary Cutting Planes ($\mathrm{CP}$) and binary Stabbing Planes ($\mathrm{SP}$) are exponentially stronger than their unary counterparts $\mathrm{CP}^*$ and $\mathrm{SP}^*$ on polynomial-size Boolean CNFs.}
Theorem~\ref{thm:eisenstein}(b) establishes a $1$-versus-$2^{\Omega(L_{\mathrm{LP}}/d)}$ binary-versus-$M$-bounded cliff on full-dimensional integer $P_{\mathrm{int}}(d, K)$, while Theorems~\ref{thm:eisenstein}(a) and~\ref{thm:bisub-fib-bin}(c) isolate both the Boolean Lebesgue-measure obstruction and the binary-fiber barrier on $[0, 1]^N$ (cf.~\cite{HK06}).

\medskip
\noindent\textbf{Conjecture~7.2 (Linear characteristic-zero semantic width lifting).}
\emph{For every fixed premise arity $r \ge 2$ and base width $w_0$, unrestricted DAG-like sound semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ on $F \circ G$ requires linear semantic width $w = \Omega(D)$, matching the $\Omega(D/r)$ bound already proved under variable-nondegeneracy.}
Theorem~\ref{thm:sx25-sx26}(a) shows that improving the $2^{\Omega(D^{2/3}/(w(\log D)^{2/3}))}$ tree-like lower bound of Theorem~\ref{thm:treelike-real}(a) on any Boolean gadget via Hall-expanded hyperplane avoidance is strictly equivalent to improving Sauermann and Xu~\cite{SX25} on $f_{\mathrm{ess}}(n)$, whereas Theorem~\ref{thm:sx25-sx26}(b) already achieves exact linear $\Omega(D/r)$ DAG width under variable-nondegeneracy; bridging this gap for general DAG-like semantic $w\text{-}\mathrm{Res}(\mathrm{lin}_{\R})$ and proving superpolynomial DAG-size lower bounds for unbounded-width $\mathrm{Res}(\mathrm{lin}_{\Q})$ on Boolean CNFs remain central frontiers.

\medskip
\noindent\textbf{Open Problem~7.3 (Plain width-$2$ unary $\mathrm{Res}(\mathrm{CP}^*)$ on $\mathrm{Tseitin}_2$).}
Does plain $2\text{-}\mathrm{NF}\text{-}\mathrm{Res}(\mathrm{CP}^*)$ without split-case elimination already refute $3$-regular expander $\mathrm{Tseitin}_2$ in polynomial size, or is width~$3$ (Theorem~\ref{thm:rescp-tseitin}(a)) strictly necessary?

\medskip
\noindent\textbf{Open Problem~7.4 (Dense unbounded-weight degree-$d$ PTF proof space).}
Theorem~\ref{thm:unbounded-space}(c) proves arbitrary-degree, arbitrary-weight space--download trade-offs for \emph{sparse} polynomial threshold functions via monomial-factoring Lindsey partitions; extending analogous trade-offs to \emph{dense} unbounded-weight degree-$d \ge 2$ PTFs remains open.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}